\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\renewcommand{\needspace}[1]{\Needspace*{#1}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\SO}{\mathrm{SO}}
\newcommand{\GSO}{\mathrm{GSO}}
\newcommand{\PGSO}{\mathrm{PGSO}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\std}{\mathrm{std}}
\newcommand{\fsl}{\mathfrak{sl}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\isosum}{\boxplus}

\theoremstyle{remark}
\newtheorem*{remark*}{Remark}
\newcommand{\acref}[1]{\cref{#1}}
\newcommand{\acrefp}[2]{\cref{#1}#2}

\newcommand{\pacref}[1]{(\cref{#1})}
\newcommand{\pacrefp}[2]{(\cref{#1}#2)}

\begin{document}

\title[The functorial transfer from $G_2$ to $\mathrm{GL}_7$ and its parameter]{The functorial transfer from $\texorpdfstring{\boldsymbol{G_2}}{G₂}$ to $\texorpdfstring{\boldsymbol{\mathrm{GL}_7}}{GL₇}$ and its parameter}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{\href{mailto:manvirjaswal@icloud.com}{manvirjaswal@icloud.com}}
\urladdr{\url{https://manvirjaswal.github.io}}
\date{January 2, 2027}
\hypersetup{pdftitle={The functorial transfer from G₂ to GL₇ and its parameter},pdfauthor={Manvir Jaswal},pdfkeywords={Functoriality, exceptional group G₂, twisted endoscopy, triality, adjoint lifting, Langlands parameters}}

\begin{abstract}
Gan, Shin and Takanashi attach to every discrete automorphic representation $\pi$ of the split group $G_2$ over a number field a weak lift to $\mathrm{GL}_8$, an isobaric automorphic representation with the Satake classes of $\pi$ in the sum of the trivial and the seven-dimensional representation of $G_2(\mathbb{C})$. We show that the trivial representation is a summand of the lift. So every discrete automorphic representation of the split group $G_2$, and then of every form of $G_2$, has a weak functorial transfer to $\mathrm{GL}_7$. The proof rests on the triality preprints of Gan, Shin and Takanashi and of Takanashi, and on the theorem of the companion paper on the image of the adjoint lifting from $\mathrm{GL}_3$ to $\mathrm{GL}_8$. The proof tells $G_2$ from $\mathrm{SL}_3$ at one point: no adjoint lift $\mathrm{Ad}\,\tau$ of a cuspidal automorphic representation $\tau$ of $\mathrm{GL}_3$ is the lift of a discrete automorphic representation of $G_2$. For $\tau$ without a self-twist by a cubic character this is a theorem of Takanashi; we prove the remaining case. For a form of $G_2$ that is not split, the Satake classes of a discrete automorphic representation are, at almost all places, those of a discrete automorphic representation of the split group, or the images in $G_2(\mathbb{C})$ of the Satake classes of a discrete automorphic representation of $\mathrm{SO}_4$ or of a character of a torus. With the correspondence for $\mathrm{GL}_n$ stated in the Lean~4 library constantterm/gln, in terms of a locally compact group $L_F$, every automorphic representation of a form of $G_2$ has a semisimple parameter on $L_F$ with values in $G_2(\mathbb{C})$, unique up to conjugation. A reductive subgroup of $\mathrm{GL}_8(\mathbb{C})$ all of whose elements have the eigenvalues of elements of $G_2(\mathbb{C})$ in the sum of its trivial and its seven-dimensional representation fixes a non-zero vector or is conjugate into the image of the adjoint representation of $\mathrm{PGL}_3(\mathbb{C})$.
\end{abstract}

\maketitle
\enlargethispage{2pt}
\contents

\section{Introduction}\label{sec:intro}

Let $F$ be a number field with ring of adeles $\A$, and let $G_2$ be the split group of type $G_2$ over $F$.
Its dual group is $G_2(\C)$, with its representation $\std$ of dimension seven, and the principle of functoriality predicts that the automorphic representations of $G_2(\A)$ transfer to $\GL_7(\A)$ along $\std$.
We write $c(\Pi_v)$ for the Satake class of an automorphic representation $\Pi$ at a place $v$ where it is unramified, a semisimple conjugacy class of the dual group.
An \emph{isobaric sum} of degree $n$ is a formal sum $\Pi=\isosum_i\tau_i|\det|^{s_i}$, where $\tau_i$ is a unitary cuspidal automorphic representation of $\GL_{n_i}(\A)$, $s_i$ is real and $\sum_in_i=n$; these are the isobaric automorphic representations of $\GL_n(\A)$.
We call the $s_i$ the \emph{exponents} of $\Pi$, and $\Pi$ a \emph{unitary sum} when every exponent is zero; a sum with a non-zero exponent can be a unitary representation and is not a unitary sum.
The Satake class of $\Pi$ at a place where all $\tau_i$ are unramified is the direct sum of the classes $q_v^{-s_i}c(\tau_{i,v})$, and $\Pi$ is determined by its Satake classes at almost all places, by strong multiplicity one \cite[Theorem~4.4]{JS81}.
An isobaric sum $\Pi_7$ of degree $7$ is a \emph{weak transfer} of an automorphic representation $\pi$ of $G_2(\A)$, or of a form of $G_2$ over $F$, if $c(\Pi_{7,v})=\std(c(\pi_v))$ for almost all places $v$. Nothing is asked at the archimedean places, nor at the finite places of a finite set, so this asks less than a weak
lift with respect to $\std$ in the sense of \cite[Definition~3.1]{GST26}, which follows \cite[Section~1.1]{Shi24} and
also matches the infinitesimal characters at the archimedean places. The transfer of \cref{thm:main} is a weak
lift in that sense (\cref{rem:infinitesimal-seven}).

Gan, Shin and Takanashi \cite{GST26} have begun a classification of the discrete spectrum of $G_2$ in terms of $\GL_7$ (see also \cite[Theorem~9.0.3]{DPW26}).
Its first step is the weak transfer.
For globally generic cuspidal representations, those in which some function has a non-zero Whittaker coefficient, it is known.
It is obtained from the theta correspondence of Ginzburg, Rallis and Soudry \cite{GRS97} between $G_2$ and
$\mathrm{PGSp}_6$.
The lift of a globally generic cuspidal representation of $G_2(\A)$ to $\mathrm{PGSp}_6(\A)$ is non-zero \cite[Theorem~B]{GRS97}, and it is
globally generic, by Savin's appendix \cite[Appendix~A, Theorem~A.9]{HKT23}.
At the places where it is unramified, the lift of an unramified generic representation is the unramified representation given by the embedding of dual groups $G_2(\C)\to\Spin_7(\C)$
\cite[Proposition~1.3]{HKT23}. The correspondence is
followed by the transfer from $\mathrm{Sp}_6$ to $\GL_7$ of \cite{CKPSS04,Art13,CFK24}, as explained in \cite[p.~4398]{HL23}.
For the globally generic cuspidal $\pi$ that are tempered at the archimedean places, Ge \cite[Proposition~2.1 and Theorem~1.4]{Ge26} finds that the partial $L$-function $L^S(s,\pi,\std)$ of a realization of $\pi$ that is strongly generic in the sense of \cite[Definition~1.1]{Ge26} has a simple pole at $s=1$ exactly when the first occurrence of $\pi$ in the theta correspondence is on $\PGL_3$; a pole at $s=1$ means that the trivial representation is a summand of the transfer of $\pi$.
In the other direction, Hundley and Liu \cite[Theorem~1.0.2]{HL23} descend the cuspidal representations of $\GL_7(\A)$ whose partial exterior cube $L$-function has a pole at $s=1$ and whose Satake classes are conjugate into $\std(G_2(\C))$ at almost all places to globally generic cuspidal representations of $G_2(\A)$, and \cite[Introduction]{GST26} announces a characterization of the image of the generic transfer by Gan and Lapid.

For the whole discrete spectrum the approach of \cite{GST26} is through triality.
Here discrete representations are the irreducible summands of the space of square-integrable automorphic forms, so residual representations are included.
Let $\theta$ be the automorphism of order three of $\PGSO_8$ preserving a pinning.
The twisted space $\PGSO_8\rtimes\theta$ has three elliptic endoscopic groups, $G_2$, $\SO_4$ and $\SL_3$, all split \cite[Proposition~3.2]{Gan26}.
On the dual side $G_2(\C)$ is the group of fixed points of $\theta$ in $\Spin_8(\C)$, and $\PGL_3(\C)$, the dual group of $\SL_3$, maps to $\Spin_8(\C)$ by the lift of its adjoint representation on $\fsl_3$.
Composed with the vector representation $\mathrm{Std}_8$ of $\Spin_8(\C)$, of dimension eight, the two embeddings are
\begin{equation}\label{eq:two-maps}
G_2(\C)\longrightarrow\GL_8(\C),\quad g\longmapsto 1\oplus\std(g),
\qquad\text{and}\qquad
\Ad\colon\PGL_3(\C)\longrightarrow\GL(\fsl_3)=\GL_8(\C).
\end{equation}
Gan, Shin and Takanashi stabilize the twisted trace formula of $\PGSO_8\rtimes\theta$, taken together with those of the inner forms $G_z$ of $\PGSO_8$ that are attached to the octonion algebras over $F$; such a form is compact at some real places and split at all other places.
From the stabilization they deduce that every discrete automorphic representation $\pi$ of $G_2(\A)$ has a \emph{weak lift} to $\GL_8$ \cite[Theorem~3.8 and Corollary~3.10]{GST26}: an isobaric automorphic representation $\Pi$ of $\GL_8(\A)$ with $c(\Pi_v)=1\oplus\std(c(\pi_v))$ at almost all places $v$, whose infinitesimal character at the archimedean places is the image of that of $\pi$, as in \cite[Definition~3.1]{GST26}.
It is unique, and we call it the lift of $\pi$.
It is obtained through an automorphic representation of one of the groups $G_z$ whose Satake classes are, at almost all places, those of $\pi$ in $\Spin_8(\C)$ (\cref{thm:GST}), and the split group $\PGSO_8$ always has one (\cref{cor:split-lift}).
In the introduction of \cite{GST26} the trivial representation of $\GL_1(\A)$ is expected to be an isobaric summand of the lift $\Pi$, so that removing it gives the transfer to $\GL_7$.

We prove this. The trivial representation is a summand of the lift of every discrete automorphic representation of $G_2(\A)$, which therefore has a weak transfer to $\GL_7$ (\cref{thm:main}), and so has every discrete automorphic representation of a form of $G_2$ over $F$ (\cref{thm:forms}).
The proof takes place in the identity of \cite{GST26} from which the lifts come.
It rests on the results on triality of \cite{GST26} and of Takanashi \cite{Tak26a}, and on the theorem of the first paper of this series on the image of the adjoint lifting \cite{Jas26a}, stated below as \cref{thm:descent}.
It does not use the Lean~4 library \cite{gln}, in which a correspondence between the isobaric sums and the representations of a Langlands group of $F$ is stated.
This correspondence enters in the last theorem only, which attaches a parameter with values in $G_2(\C)$ to every automorphic representation of a form of $G_2$ (\cref{thm:landing}).

What makes the trivial summand hard to find is that it cannot be seen place by place.
An element of $\PGL_3(\C)$ whose eigenvalues $\lambda_1,\lambda_2,\lambda_3$, taken on a lift to $\GL_3(\C)$, have successive ratios $a=\lambda_1/\lambda_2$ and $b=\lambda_2/\lambda_3$ acts on $\fsl_3$ with eigenvalues
\begin{equation}\label{eq:shape}
1,\ 1,\ a,\ a^{-1},\ b,\ b^{-1},\ ab,\ (ab)^{-1}.
\end{equation}
We say that an element of $\GL_8(\C)$ \emph{has $G_2$ shape} if its eigenvalues, with multiplicity, are those of \eqref{eq:shape} for some $a,b\in\C^\times$.
The elements of $G_2(\C)$ act on $1\oplus\std$ with such eigenvalues, so both maps of \eqref{eq:two-maps} have values of $G_2$ shape.
Through the endoscopic group $\SL_3$, every cuspidal automorphic representation $\tau$ of $\GL_3(\A)$ has an adjoint lift $\Ad\tau$ \cite[Corollary~3.11]{GST26}: an isobaric sum of degree $8$ with $c((\Ad\tau)_v)=\Ad(c(\tau_v))$ for almost all $v$, where $\Ad$ is applied to the image of $c(\tau_v)$ in $\PGL_3(\C)$.
It is a weak lift in the same sense as for $G_2$.
Its Satake classes have $G_2$ shape, as those of the lift of $\pi$ do.
In fact every $\theta$-invariant semisimple class of $\Spin_8(\C)$ meets both $G_2(\C)$ and the image of $\PGL_3(\C)$ \cite[Lemma~3.2]{Tak26a}.
So $\Ad\tau$ looks like a lift from $G_2$ at almost every place.
Yet the trivial representation is not a summand of $\Ad\tau$: the function $L^S(s,\tau\times\tau^\vee)=\zeta_F^S(s)L^S(s,\Ad\tau)$ has a simple pole at $s=1$, so $L^S(s,\Ad\tau)$ has none.
For the representation $\tau$ attached to an irreducible three-dimensional Galois representation with image $A_4$, for instance, $\Ad\tau=\omega\isosum\omega^{-1}\isosum\tau\isosum\tau$ with $\omega$ a cubic character; so the summands of an adjoint lift can repeat, and they need not be self-dual.

\subsection*{Adjoint lifts and lifts from \texorpdfstring{$G_2$}{G₂}}
The first theorem separates the two kinds of lift.
It is where the proof of the transfer tells $G_2$ from $\SL_3$.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:exclusion}
Let $\tau$ be a cuspidal automorphic representation of $\GL_3(\A)$.
Then no discrete automorphic representation of $G_2(\A)$ has lift $\Ad\tau$ to $\GL_8$.
\end{theorem}

A character $\omega$ is a summand of $\Ad\tau$ exactly when $\omega\ne1$ and $\tau\otimes\omega\cong\tau$ (\cref{sec:exclusion}); such a character is cubic, and $\tau$ is then induced from a cyclic cubic extension of $F$ \cite[Section~2.7]{Hen12}.
For $\tau$ without such a self-twist the theorem is Takanashi's \cite[Theorem~19.1]{Tak26a}.
We prove it for the $\tau$ induced from a cyclic cubic extension, in \cref{ss:cyclic-cubic}.

To recognize an adjoint lift by its Satake classes we use the main theorem of the first paper of this series \cite{Jas26a}.
It does not use \cite{gln}.

\needspace{4\baselineskip}
\begin{theorem}[{\cite[Theorem~1.2]{Jas26a}}]\label{thm:descent}
Let $\Pi$ be a cuspidal automorphic representation of $\GL_8(\A)$ such that, at almost every place $v$ of $F$, the Satake class $c(\Pi_v)$ meets the image of $\Ad\colon\PGL_3(\C)\to\GL_8(\C)$.
Then there is a cuspidal automorphic representation $\tau$ of $\GL_3(\A)$ such that $c(\Pi_v)=\Ad(c(\tau_v))$ for almost all places $v$ of $F$.
\end{theorem}

So $\Pi=\Ad\tau$, by strong multiplicity one.
We use only this statement; its proof, in \cite{Jas26a}, is a descent in the sense of Ginzburg, Rallis and Soudry through the group $E_8$.

With \cref{thm:descent}, Takanashi's case of \cref{thm:exclusion} shows that the lift to $\GL_8$ of a discrete automorphic representation of $G_2(\A)$ is never cuspidal (\cref{cor:noncuspidal-eight}): the Satake classes of a cuspidal lift have $G_2$ shape, so the lift is $\Ad\tau$ for a cuspidal $\tau$, and a cuspidal $\Ad\tau$ has no character as a summand.

\Cref{thm:exclusion} depends on six preprints, and \cref{cor:noncuspidal-eight} on these and on \cite{Jas26a}: on \cite{GST26} for the lifts to $\GL_8$ and the identity in which they are compared; on \cite{Gan26} for the endoscopic groups of the twisted space and the summands of $\Ad\tau$; on \cite{Tak26a} for Takanashi's case of \cref{thm:exclusion}, his twisted Whittaker functionals and the stable characters of $G_2$, with \cite{Tak26b} for the transfers of these characters; on \cite{HD26} for the twisted weighted fundamental lemma, with \cref{lem:sieve} for the section used in \cite[Lemma~16.25]{HD26}; and on \cite{AGIKMS} for the local steps in the classifications of Arthur and of Mok.
The precise references are in \cref{ss:sources}.
The transfer rests on the same results: \cref{thm:main}, and with it \cref{thm:forms}, rests on \cref{thm:exclusion}, on \cref{thm:descent} through \cref{cor:noncuspidal-eight}, and on the results listed in \cref{ss:sources}.
\Cref{thm:landing} uses in addition the Lean library \cite{gln}.

\subsection*{Groups of \texorpdfstring{$G_2$}{G₂} shape}
The alternative between a trivial summand and an adjoint lift has a counterpart for groups.
The next theorem is pure group theory. It describes the reductive groups all of whose elements have $G_2$ shape, and it is proved here in full.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:shape}
Let $V=\C^8$ and let $\Gamma\subset\GL(V)$ be a reductive subgroup, not necessarily connected, every element of which has $G_2$ shape.
\begin{enumerate}
\item As representations of $\Gamma$,
\[
\Lambda^3V\oplus V\cong V\otimes V
\qquad\text{and}\qquad
\Lambda^4V\oplus 1\oplus 1\cong\Sym^2V\oplus\Sym^2V .
\]
\item If $\Gamma$ fixes no non-zero vector of $V$, then $\Gamma$ is conjugate in $\GL(V)$ to a subgroup of $\Ad(\PGL_3(\C))$.
\end{enumerate}
\end{theorem}

The theorem is proved in \cref{sec:shape}, and it is not used in the proofs of the other theorems.
The group $G_2(\C)$, acting on $1\oplus\std$, fixes a non-zero vector and has dimension $14$, so the hypothesis in (b) cannot be dropped.

The hypothesis of the theorem concerns the eigenvalues of the elements of $\Gamma$ only, with no lift to $\Spin_8(\C)$ and no invariant form on $V$, and the irreducible summands of $V$ may repeat and need not carry an invariant symmetric bilinear form.
The isomorphisms of (a) are specializations of isomorphisms between the three representations of $\Spin_8(\C)$ of dimension eight, the first in \cite[Lemma~2.2 and Corollary~2.3]{Gan26} and \cite[Lemma~4.3]{Tak26a}, the second in \cite[proof of Lemma~9.8]{Tak26a}; on characters they are two of the equations by which Pullagurla describes the elements of $G_2$ shape \cite[Theorem~1(1)]{Pul26}.
Part (b) is due to Takanashi for the standard parameters of triality-invariant discrete series representations of $\PGSO_8$ over a $p$-adic field, whose summands are distinct and orthogonal \cite[Lemmas~9.2 to~9.8]{Tak26a}, and to Pullagurla when $\Gamma$ acts irreducibly \cite[Theorem~1(2)]{Pul26}; for irreducible $\Gamma$ our proof follows \cite[proof of Lemma~9.8]{Tak26a}.
The idea of drawing an invariant $3$-form from a character identity goes back to Chenevier \cite[Proposition~4.4(iv)]{Che19}.

For the image of $G_2(\C)$ under the first map of \eqref{eq:two-maps} we have $V=1\oplus\std$, and after cancelling $1\oplus\std\oplus\Lambda^2\std$ the first isomorphism of \cref{thm:shape}(a) is
\begin{equation}\label{eq:L3E}
\Lambda^3\std\cong\std\oplus\Sym^2\std
\end{equation}
as representations of $G_2(\C)$.
This is \cite[Proposition~4.4, (i)$\Rightarrow$(iv)]{Che19} for the group $\std(G_2(\C))$, and \cref{prop:identities} deduces part (a) from it.

\subsection*{The forms of \texorpdfstring{$G_2$}{G₂} that are not split}
The next theorem concerns the forms of $G_2$ over $F$.
A form $J$ that is not split is anisotropic, and it is split at every finite place, so the Satake classes of an automorphic representation of $J(\A)$ lie in $G_2(\C)$ at almost all places.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:intro-forms}
Let $J$ be a nonsplit form of $G_2$ over $F$, let $\pi'$ be a discrete
automorphic representation of $J(\A)$, and let $S$ be a finite set of
places containing the archimedean places and those where $\pi'$ is
ramified. Then the classes $c(\pi'_v)$, for all $v\notin S$, are the
Satake classes of a discrete automorphic representation of $G_2(\A)$,
or the images in $G_2(\C)$ of the Satake classes of a discrete
automorphic representation of the split group $\SO_4(\A)$, or the
images of those of a character of
$(T_E\times T_E)(F)\backslash(T_E\times T_E)(\A)$, where $T_E$ is
the torus of elements of norm one in a quadratic extension $E$ of $F$.
In each alternative the representation or character is unramified
outside $S$, as is $E/F$ in the torus case. The images are taken
under the $L$-embeddings of \cref{ss:endoscopic}.
\end{theorem}

This is \cref{prop:trichotomy}, which also matches the infinitesimal characters.
Its proof compares the stable trace formulas of $J$ and $G_2$ and
separates the Satake classes by the spherical Hecke algebras outside
$S$ (\cref{ss:endoscopic,ss:comparison}).
The elliptic endoscopic groups of $J$ and of $G_2$ are $G_2$, $\SO_4$ and $\PGL_3$, and those of $\SO_4$ are the tori $T_E\times T_E$; the list is taken from \cite[Sections~3.1.2 and~3.1.3]{GST26}.
The endoscopic group $\PGL_3$ does not contribute: at a real place where $J$ is compact every maximal torus of $J$ is
anisotropic, while every maximal torus of $\PGL_3(\mathbb{R})$ has positive split rank, so no element of
$\PGL_3(\mathbb{R})$ matches an element of $J$ and the transfer to $\PGL_3$ vanishes (\cref{lem:pgl3-term}).
Of the fundamental lemmas the proof needs the standard one only, and of the six preprints named above it uses only \cite{GST26}, for the list of endoscopic groups.
For $F=\Q$, level one and $J$ compact at the real place, Chenevier and Renard describe the discrete spectrum of $J$ by Arthur's conjectures, with the families of the second case among its endoscopic cases \cite[Section~8.4]{CR15}, and Dalal compares the trace formulas of $G_2$ and $J$, with the endoscopic group $\SO_4$, to describe the quaternionic representations of $G_2(\A)$ through those of $J(\A)$ and pairs of modular forms \cite[Proposition~8.1.1 and Corollary~8.2.1]{Dal24}.

\subsection*{The transfer}
The expectation of \cite{GST26} is the following theorem.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:main}
Let $\pi$ be a discrete automorphic representation of $G_2(\A)$, and let $\Pi$ be its weak lift to $\GL_8(\A)$.
Then
\[
\Pi=1\isosum\Pi_7
\]
for an isobaric automorphic representation $\Pi_7$ of $\GL_7(\A)$.
In particular $c(\Pi_{7,v})=\std(c(\pi_v))$ for almost all places $v$ of $F$, so $\pi$ has a weak transfer to $\GL_7$.
\end{theorem}

Here $\pi$ need not be algebraic, cuspidal or generic.
The proof has two parts: the lift is never cuspidal (\cref{cor:noncuspidal-eight}), and a lift that is not cuspidal has the trivial representation as a summand (\cref{thm:reducible}).
With \cref{thm:intro-forms}, the theorem extends to the other forms of $G_2$.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:forms}
Let $J$ be a form of $G_2$ over $F$ and let $\pi'$ be a discrete automorphic representation of $J(\A)$.
Then there is an isobaric automorphic representation $\Pi_7$ of $\GL_7(\A)$ with $c(\Pi_{7,v})=\std(c(\pi'_v))$ for almost all places $v$ of $F$.
\end{theorem}

For $J$ not split, \cref{thm:main} gives the transfer in the first case of \cref{thm:intro-forms}, and in the other two cases the transfer is written down from the representation of $\SO_4(\A)$ or from the character of the torus (\cref{ss:other-lifts}).

\subsection*{The parameter of the transfer}
The last theorem uses the following theorems of the Lean library \cite{gln}.
The library attaches to $F$ a locally compact group $L_F$ that maps onto the Galois group of $\bar{\Q}$ over $F$, with Frobenius elements at the finite places and with the Weil group as a quotient.
The unitary sums of degree $n$ correspond bijectively to isomorphism
classes of continuous unitary representations of $L_F$ of dimension $n$,
with the unitary cuspidal representations corresponding to the
irreducible ones. At almost all places the eigenvalues at geometric
Frobenius are those of the Satake class. A unitary Hecke character gives a character
of $L_F$ through the Weil quotient and inverse reciprocity.
The theorems we use, with their names in \cite{gln}, are listed in \cref{ss:release}, and their lines in \cref{sec:lean-lines}.
From them follow the compatibility of the correspondence with sums, duals, twists and tensor products, its extension to the isobaric sums that are not unitary (\cref{lem:all-sums}), and the determination of a continuous unitary representation of fixed dimension up to isomorphism by its Frobenius traces at almost all places (\cref{lem:density}).

By \cite{gln} the isobaric sum $\Pi_7$ of \cref{thm:main,thm:forms} has a parameter $\varphi_{\Pi_7}$, a semisimple representation of $L_F$ of dimension seven.
Its values at the Frobenius elements $\mathrm{Frob}_v$ of almost all finite places $v$ have the eigenvalues of elements of $\std(G_2(\C))$.
We call a continuous homomorphism $\varphi\colon L_F\to G_2(\C)$ \emph{semisimple} if the Zariski closure of its image is reductive, that is, if $\std\circ\varphi$ is semisimple (\cref{lem:std-semisimple}), and we say that an automorphic representation $\pi$ of a form of $G_2$ over $F$ \emph{has the classes of $\varphi$} if $c(\pi_v)$ is the class of the semisimple part of $\varphi(\mathrm{Frob}_v)$ for almost all places $v$.
The next theorem says that the representation itself takes its values in $G_2(\C)$, and it gives such a homomorphism for every automorphic representation of a form of $G_2$, discrete or not.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:landing}
Let $J$ be a form of $G_2$ over $F$ and $\pi$ an automorphic representation of $J(\A)$.
Then there is a semisimple continuous homomorphism $\varphi\colon L_F\to G_2(\C)$ such that at almost all places $v$ the semisimple part of $\varphi(\mathrm{Frob}_v)$ is conjugate in $G_2(\C)$ to $c(\pi_v)$.
Any two such homomorphisms are conjugate in $G_2(\C)$.
If $\pi$ is discrete and $\Pi_7$ is as in \cref{thm:main,thm:forms}, then the parameter of $\Pi_7$ is conjugate in $\GL_7(\C)$ to $\std\circ\varphi$.
If $\pi$ is not cuspidal, the image of $\varphi$ lies in a proper Levi subgroup of $G_2(\C)$.
\end{theorem}

So every $\pi$ has the classes of a semisimple $\varphi$, and we call it the parameter of $\pi$; it is unique up to conjugation by a theorem of Griess \cite[Theorem~1]{Gri95}, which makes two homomorphisms to $G_2(\C)$ conjugate in $G_2(\C)$ when their composites with $\std$ are isomorphic (\cref{prop:uniqueness}).
It is tied to $\pi$ at almost all places only: nothing is asserted at the archimedean places or at the finite places where $\pi$ is ramified, and no compatibility with a local correspondence for $G_2$ is claimed.
For a residual $\pi$ it is the homomorphism determined by the Satake classes of $\pi$ at almost all places, with the real exponents of the inducing data included, and without a factor $\SL_2(\C)$ as in the parameters of Arthur.

In the theorem $\pi$ is any automorphic representation of $J(\A)$ in the sense of \cite{Lan79}.
One that is not discrete is not cuspidal; it occurs only on the split group, as a constituent of a representation induced from a cuspidal automorphic representation of a proper Levi subgroup \cite[Proposition~2]{Lan79}, and its parameter is written down from the inducing representation (\cref{thm:noncuspidal}).
For an automorphic representation $\pi$ of $G_2(\A)$ that is not cuspidal the transfer is explicit (\cref{ss:levis}).
Let $\pi$ be a constituent of a representation induced from a cuspidal representation
$\tau$ of the Levi subgroup $M_\gamma\cong\GL_2$ of a maximal parabolic subgroup, with central character $\omega_\tau$.
When $\gamma$ is the short simple root, $\Pi_7=\tau\isosum\tau^\vee\isosum\omega_\tau\isosum\omega_\tau^{-1}\isosum1$.
When $\gamma$ is the long one, $\Pi_7=\tau\isosum\tau^\vee\isosum\Ad^0(\tau)$, with the lift $\Ad^0$ of Gelbart and Jacquet
\cite[Theorem~9.3, Section~3.7 and Remark~9.9]{GJ78}. If $\pi$ is a constituent of a representation induced from a
character $\eta_1\otimes\eta_2$ of a maximal split torus, then
$\Pi_7=\eta_1\isosum\eta_1^{-1}\isosum\eta_2\isosum\eta_2^{-1}\isosum\eta_1\eta_2\isosum(\eta_1\eta_2)^{-1}\isosum1$.
The coroot of a short root is long, and \cref{lem:two-gl2} gives $\std$ on the dual of each $M_\gamma$.
In each case $c(\Pi_{7,v})=\std(c(\pi_v))$ for almost all $v$;
in particular, for a residual $\pi$ the lift $\Pi$ of \cref{thm:GST}(b) is $1\isosum\Pi_7$ by \cite[Theorem~4.4]{JS81}.
The converse of the last assertion of \cref{thm:landing} fails: a cuspidal $\pi$ that is nearly equivalent to a
constituent of a representation induced from a proper parabolic subgroup, as are the cuspidal representations
constructed by Rallis and Schiffmann \cite[Section~1]{GS19}, has the same parameter by \cref{prop:uniqueness}(b), so
its image lies in a proper Levi subgroup as well.

The theorem says more than \cref{thm:shape} gives for the parameter of a lift to $\GL_8$ that is a unitary sum (\cref{sec:shape}): a non-zero vector fixed in dimension eight gives neither a subgroup $G_2(\C)$ of $\GL_7(\C)$ that contains the image nor the uniqueness.

\subsection*{Related results}
Takanashi \cite[Sections~4 and~5]{Tak26a} reaches the alternative between a trivial summand and an adjoint lift by comparing poles of $L$-functions, for the sums $\Pi$ attached to the discrete automorphic representations of the split group $\PGSO_8(\A)$ with $\theta$-invariant Satake classes, when the summands of $\Pi$ are unitary, pairwise distinct and of orthogonal type.
Here a self-dual unitary cuspidal automorphic representation $\mu$ of $\GL_m(\A)$ is of \emph{orthogonal type} when $L(s,\mu,\Sym^2)$ has a pole at $s=1$.
The case of a cuspidal $\Pi$ is his conjecture \cite[Conjecture~5.11]{Tak26a}, which \cref{thm:descent} proves.
In \cref{sec:reducible} this analysis decides the terms of the discrete spectrum of the split group $\PGSO_8$ in the identity of \cite{GST26}.
The sums met in the proof of \cref{thm:main} need not be of this kind: their summands can have non-zero exponents and can repeat, and those of $\Ad\tau$, for $\tau$ induced from a cyclic cubic extension, include $\omega^{\pm1}$, which are not self-dual.
For the sums that Takanashi considers, Leen bounds the order of the pole at $s=1$ of the partial exterior cube $L$-function by the number of summands and finds the degrees for which equality occurs \cite[Theorems~A and~B]{Lee26c}.

Pullagurla \cite{Pul26} studies the lift $\Pi$ of a discrete automorphic representation $\pi$ of $G_2(\A)$ under the assumptions of \cite[Section~2]{Pul26}.
These include a Langlands
correspondence compatible with the local correspondence at every
place and a joint Sato--Tate equidistribution.
For $L$-algebraic $\pi$, under the same assumptions, Pullagurla proves that $\Pi$ is not cuspidal \cite[Theorem~3(b)]{Pul26}, which is the statement of \cref{cor:noncuspidal-eight}, and, using results of Takanashi, that the trivial representation is a summand of $\Pi$ except possibly when $\Pi$ is tempered and not cuspidal and either two of its summands coincide or one of them is not of orthogonal type \cite[Theorem~3(b) and Remark~1]{Pul26}.
In \cref{cor:noncuspidal-eight} and \cref{thm:main} the representation $\pi$ need not be algebraic, the cases excepted above are included, and neither these assumptions nor \cite{gln} are used.
For the parameter, in \cref{thm:landing}, we use from \cite[\texttt{Param.Bijection}]{gln} the agreement of Frobenius eigenvalues at almost all places.

\Cref{thm:main,thm:forms} were proved in the first version \cite{Jas26v1} using \cite{gln}.
Washburn then proved \cref{thm:main} without it \cite[Corollary~2]{Was26}.
The proof given here extends the argument of \cite[Section~11]{Jas26v1}, and \cref{sec:reducible} gives a proof of a theorem of Washburn \cite[Theorem~1]{Was26}.
\Cref{thm:main,thm:forms} are also contained in a general transfer theorem of OpenAI \cite[Theorem~1.1]{OAI26}, proved by a different method.

\subsection*{Why the proof works}
The proofs of \cref{thm:exclusion,thm:main} are in the identity \cite[(3.10)]{GST26} that produces the lifts, which we call the stable identity: on one side stands the discrete part of the twisted trace formula of the groups $G_z$, on the other the stable terms of the endoscopic groups $G_2$, $\SO_4$ and $\SL_3$.
We take it at the Satake classes and the infinitesimal character of a discrete automorphic representation $\pi$ of $G_2(\A)$, with lift $\Pi$.
If the trivial representation is not a summand of $\Pi$, the term of $\SO_4$ vanishes, and the term of $G_2$ is a sum of characters with non-negative coefficients in which $\pi$ occurs (\cref{lem:corrections}).
We have to show that nothing balances it.

Suppose also that $\Pi$ is not cuspidal.
Then every term on the split form of $\PGSO_8$, and the term of $\SL_3$, is zero unless $\Pi=\Ad\tau$ for a cuspidal $\tau$.
For $\SL_3$ this holds because the families of its discrete spectrum, of its proper Levi subgroups and of its endoscopic tori, taken to $\GL_8$, are those of adjoint lifts or have a trivial summand.
For a discrete automorphic representation of the split group $\PGSO_8(\A)$, the shape \eqref{eq:shape} and the bound of Jacquet and Shalika for the Satake classes of unitary cuspidal representations give a trivial summand as soon as an exponent of $\Pi$ is not zero (\cref{lem:exponent-forces}), and otherwise the analysis of Takanashi \cite[Sections~4 and~5]{Tak26a} applies.
There remain the proper Levi subgroups of $\PGSO_8$, of which four classes are preserved by $\theta$.
For those of types $A_1$ and $A_1^3$, a regular element of the twisted Weyl set that fixes a representation forces a trivial summand.
For those of type $A_2$ and for the maximal torus it forces $\Pi=\Ad\tau$ with $\tau$ induced from a cyclic cubic extension (\cref{lem:levi-count}).
So, unless $\Pi$ is an adjoint lift, the term of $G_2$ vanishes on the transfers from the split form.
The forms $G_z$ that are compact at a real place are left, and we do not describe their terms.
But a stable character of $G_2$ at an archimedean place is determined by its transfer to the split form \cite[Proposition~19.2]{Tak26a}, so the term of $G_2$ vanishes on the transfers from all forms, and then it is zero by the global vanishing theorem \cite[Theorem~2.17]{GST26}, although $\pi$ occurs in it (\cref{ss:compact-removal}).
Hence $\Pi=\Ad\tau$ for a cuspidal $\tau$, which \cref{thm:exclusion} excludes.
For a cuspidal $\Pi$ the analysis of \cite[Sections~4 and~5]{Tak26a} ends in his Conjecture~5.11; these lifts are excluded beforehand, by \cref{cor:noncuspidal-eight}, through \cref{thm:descent}.

For $\Pi=\Ad\tau$ the term of $\SL_3$ is present, and \cref{thm:exclusion} says that the term of $G_2$ vanishes all the same; here the groups $G_z$ that are compact at a real place do not contribute (\cref{lem:compact-forms}).
The terms are compared by the product $w$ of Takanashi's twisted Whittaker functionals, which take the value $1$ on the transfer of the stable character of a packet that
has a generic member \cite[Proposition~16.3]{Tak26a}; we write $w(I)$ for its value on the twisted side $I$ of the identity.
If $\tau$ has no cubic self-twist, the vanishing is Takanashi's theorem, quoted as \cref{thm:takanashi}: $w(I)$ is at most the integer $m_\Pi$ of Arthur's multiplicity formula for $\SO_8$, which is $1$ or $2$, the term of $\SL_3$ contributes at least $m_\Pi$, and the term of $G_2$ contributes a non-negative integer.
No bound on the twisted side alone would do here: when $\Pi=\Ad\tau$ is a sum of four cuspidal representations of $\GL_2(\A)$ \cite[Section~5.1]{Tak26a}, $w(I)=m_\Pi=2$, and the term of $\SL_3$ accounts for all of it.
This is why the adjoint lifts are separated from the other sums and decided by \cref{thm:exclusion}.

If $\tau$ is induced from a cyclic cubic extension, the summands $\omega^{\pm1}$ of $\Ad\tau$ put it outside \cref{thm:takanashi}.
The twisted side then consists of the terms of the Levi subgroups of type $A_2$ or of the maximal torus found above, and the cubic tori of $\SL_3$ can contribute unstable terms, which we remove by averaging the test functions on $\SL_3$ over conjugation.
If the local parameter of $\tau_v$ is irreducible at some place $v$, the term of $G_2$ vanishes by a comparison at $v$.
Otherwise, in the notation of \cref{ss:cyclic-cubic}, it is $bP$ for one product $P$ of stable characters and a non-negative integer $b$, the coefficient in it of the product of the generic members.
Then $w(I)=b+\gamma$ for a real number $\gamma\ge0$ coming from the term of $\SL_3$, and the count of the Levi terms gives $|w(I)|<1$, so $b=0$ (\cref{ss:quoted,ss:cyclic-cubic}).
The forms that are not split are treated in \cref{sec:forms}, and the parameter in \cref{sec:landing}.

\subsection*{The third paper of the series}
The image of the transfer is the subject of the third paper of this series \cite{Jas26d}.
With \cite{gln}, it is shown there that every semisimple homomorphism $L_F\to G_2(\C)$ is the parameter of an automorphic representation of $G_2(\A)$, that the $L$-algebraic discrete automorphic representations of the forms of $G_2$ have Galois representations with values in $G_2(\bar{\Q}_\ell)$, and that the partial exterior cube $L$-function detects the transfers among the cuspidal automorphic representations of $\GL_7(\A)$.
The cuspidal representations of $G_2(\A)$ that this requires come in part from the theta lifts from $\PGL_3$ and $\mathrm{PU}_3$ to $G_2$, whose properties are proved there without using \cite{gln}.

\subsection*{The plan}
\Cref{sec:assumed} recalls the correspondence of \cite{gln}, on which only \cref{sec:landing} and a remark at the head of \cref{sec:shape} depend, and the lift to $\GL_8$ with the results behind it.
\Cref{ss:identity} states the stable identity, \cref{sec:exclusion,ss:cyclic-cubic} prove \cref{thm:exclusion}, and \cref{sec:reducible,sec:proof} prove \cref{thm:main}.
\Cref{sec:forms} treats the forms that are not split; its first two subsections can be read independently of the sections before it.
\Cref{sec:landing} gives the parameter, and \cref{sec:shape} proves \cref{thm:shape} and can be read on its own.
The three appendices serve \cref{sec:assumed}: \cref{sec:complements} writes out, for large residue fields, the Bertini--Poonen sieve of \cite[Section~16.6.3]{HD26}, which the proof of \cite[Lemma~16.25]{HD26} outlines; \cref{sec:taibi} gives the weak transfer for the definite forms of $\SO_8$ used in \cref{lem:SO8-parameter}; and \cref{sec:lean-lines} gives the lines of the theorems of \cite{gln} listed in \cref{ss:release}.
\section{The correspondence for \texorpdfstring{$\GL_n$}{GLₙ} and the lift to \texorpdfstring{$\GL_8$}{GL₈}}\label{sec:assumed}
This section recalls the correspondence for $\GL_n$ of \cite{gln} and the lift to $\GL_8$ of Gan, Shin and Takanashi. In \cref{ss:release} we state the theorems of \cite{gln} that we use and deduce a correspondence $\Pi\mapsto\varphi_\Pi$ between all isobaric sums and the semisimple representations of $L_F$, and for a unitary sum $\Pi$ we read its trivial summands, and the poles at $s=1$ of the $L$-functions of a cuspidal $\Pi$, off the image of $\varphi_\Pi$. In \cref{ss:sources} we say on which results the stable trace formulas behind the lift rest, and which of them are published. In \cref{ss:lift} we recall the lift and show that, in the cases we need, it is the isobaric sum of a discrete Arthur parameter of $\SO_8$, and we give the transfers to $\GL_7$ from the split group $\SO_4$ and from the tori $T_E\times T_E$.

\subsection{The correspondence for \texorpdfstring{$\GL_n$}{GLₙ}}\label{ss:release}
Fix an embedding $F\subset\bar{\Q}$. We use the following theorems of \cite{gln}. Names refer to \texttt{Challenge.lean}, and the declarations behind each item, with their lines, are in \cref{sec:lean-lines}.
The file describes one topological group in two ways, each with a continuous map onto the Galois group of $\bar{\Q}$ over $\Q$ and with maps from the local Weil groups: in the first the local Weil--Deligne groups are given abstractly and parameters are matched with Satake classes at arithmetic Frobenius elements, and in the second the local Weil groups are taken inside the Galois group, at a fixed place above each prime, and parameters are matched with Satake classes at geometric Frobenius elements.
Choose $\mathcal L$ with the two descriptions \texttt{Langlands} and \texttt{LocalLanglandsTheory.Datum} and the topological isomorphism between them given by \cite[\texttt{Param.OneGroup} and \texttt{LanglandsGroupDefinitionsAgree}]{gln}. We use the parameters of the second description, with geometric Frobenius. The subgroup $L_F$ defined below is an extension of the Weil group of $F$ by a compact group.

\needspace{8\baselineskip}
\begingroup\emergencystretch=14em
\begin{itemize}
\item \emph{The group} \cite{gln}. The group $\mathcal{L}$ is a Hausdorff topological group, the product of $\mathbb{R}$ and a compact group, with a continuous surjection $\mathrm{pr}$ onto the Galois group $\Gamma_{\Q}$ of $\bar{\Q}$ over $\Q$ whose kernel is the identity component of $\mathcal{L}$. For a number field $E\subset\bar{\Q}$ let $\Gamma_E$ be the Galois group of $\bar{\Q}$ over $E$ and $L_E=\mathrm{pr}^{-1}(\Gamma_E)$. Since the factor $\mathbb{R}$ and the identity component of $\mathcal{L}$ lie in $L_E$, the group $L_E$ is the product of $\mathbb{R}$ and a compact group, and $\mathrm{pr}$ maps it onto $\Gamma_E$ with kernel its identity component.
\item \emph{Frobenius elements} \cite{gln}. Let $v$ be a finite place of $E$ and $p$ the prime below it. Let $P_p$ be the place of $\bar{\Q}$ above $p$ fixed in \cite[\texttt{Datum.P}]{gln}, let the \emph{Weil group} at $P_p$ be the group of the $\tau\in\Gamma_{\Q}$ that act on the residue field of $P_p$ as an integral power of $y\mapsto y^p$, and let $w_p$ be the homomorphism from the Weil group at $P_p$ to $\mathcal{L}$ whose composite with $\mathrm{pr}$ is the inclusion of that Weil group in $\Gamma_{\Q}$ \cite[\texttt{Datum.w\_mul}, \texttt{Datum.w\_gal}]{gln}. A \emph{Frobenius element} of $L_E$ at $v$ is an element $x^{-1}w_p(\mathrm{pr}(x)\sigma\mathrm{pr}(x)^{-1})x$ of $L_E$, where $x\in\mathcal{L}$ is such that the place $\mathrm{pr}(x)^{-1}(P_p)$ of $\bar{\Q}$ lies above $v$, and $\sigma\in\Gamma_E$ is a \emph{geometric Frobenius element} at that place, that is, an element of degree $-1$ in the sense of \cite[\texttt{Deg}]{gln}: it maps the place to itself and acts on its residue field as the inverse of $y\mapsto y^{q_v}$, where $q_v$ is the number of elements of the residue field of $v$. The \emph{image of inertia} at $v$ is the set of the elements $x^{-1}w_p(\mathrm{pr}(x)\sigma\mathrm{pr}(x)^{-1})x$ with $x$ as above and $\sigma\in\Gamma_E$ acting trivially on the residue field of $\mathrm{pr}(x)^{-1}(P_p)$. We say that the Frobenius element above is \emph{taken at} $P=\mathrm{pr}(x)^{-1}(P_p)$. For each $P$ above $v$ choose any such $x$. Write $W_{E,P}$ for the subgroup of $\Gamma_E$ stabilizing $P$ and acting on its residue field by integral powers of $y\mapsto y^{q_v}$, with the exponent called the degree. For each such $x$ the map
\[
 (\sigma,c)\longmapsto \mathrm{loc}(p,x,\sigma,c)
 =x^{-1}w_p(\mathrm{pr}(x)\sigma\mathrm{pr}(x)^{-1})s_p(c)x
\]
is a homomorphism $W_{E,P}\times\mathrm{SU}(2)\to L_E$ projecting to $\sigma$, where $s_p$ is the homomorphism of \cite[\texttt{Datum.s}]{gln}. The existence of $x$ and the assertion about this map are \cite[\texttt{Param.LocalMaps}]{gln}, with \cite[\texttt{WeilDeligneTheory.T.Weil}]{gln}.
\item \emph{The unitary correspondence} \cite{gln}. The unitary sums of degree $n$ correspond bijectively to the isomorphism classes of continuous unitary representations $\varphi\colon L_F\to\GL_n(\C)$. We write $\varphi_\Pi$ for the representation attached to $\Pi$ and call it the \emph{parameter} of $\Pi$. It is irreducible exactly when $\Pi$ is cuspidal. For almost all $v$, for every $x$ with $P=\mathrm{pr}(x)^{-1}(P_p)$ above $v$, the trace of $\varphi_\Pi(\mathrm{loc}(p,x,\sigma,c))$, for $c\in\mathrm{SU}(2)$ and $\sigma\in W_{F,P}$ of degree $-m$ with $m\ge0$, is the sum of the $m$-th powers of the eigenvalues of $c(\Pi_v)$.
\item \emph{The Weil group} \cite{gln}. There are a Hausdorff topological group $W$ with a continuous surjection onto $\Gamma_{\Q}$ and, for each number field $E\subset\bar{\Q}$, a map $\mathrm{artin}_E$ from $W$ to $C_E=E^\times\backslash\A_E^\times$, with the following properties, where $W_E$ is the inverse image of $\Gamma_E$ in $W$. The restriction of $\mathrm{artin}_E$ to $W_E$ is a proper homomorphism onto $C_E$ whose kernel is the closure of the commutator subgroup of $W_E$. If $N$ is a finite abelian extension of $E$, $Q$ a place of $N$ above a finite place $u$ of $E$, and $w\in W_E$ is such that $\mathrm{artin}_E(w)$ is the class of a uniformizer of $E_u$, then $w$ acts on the residue field of $Q$ as $y\mapsto y^{q_u}$. The maps $\mathrm{artin}_E$ are compatible with conjugation by elements of $W$ \cite[\texttt{Abelianises}]{gln} and with transfer \cite[\texttt{Weil2.Candidate.IsWeil}]{gln}, and $1$ is the only element of $W$ that lies in every $W_E$ and in the kernel of every $\mathrm{artin}_E$. There is a continuous proper surjection $q\colon\mathcal{L}\to W$ compatible with the maps to $\Gamma_{\Q}$, whose kernel is the intersection, over the number fields $E$, of the closures of the commutator subgroups of the groups $L_E$, and which maps $L_E$ onto $W_E$ for every $E$. For a finite place $v$ of $E$ and $\mathrm{loc}(p,x,\sigma,c)$ as in the item on Frobenius elements, $\mathrm{artin}_E(q(\mathrm{loc}(p,x,\sigma,c)))^{-1}$ is the class of $\mathrm{rec}_v(\sigma)\in E_v^\times$, where $\mathrm{rec}_v\colon W_{E,P}\to E_v^\times$ is the surjective reciprocity homomorphism of local class field theory that sends elements of degree $-1$ to uniformizers. The parameter $\varphi_\chi$ of a unitary Hecke character $\chi$ of $C_E$ is a character of $L_E$, and $\varphi_\chi(\mathrm{loc}(p,x,\sigma,c))=\chi_v(\mathrm{rec}_v(\sigma))$ for every finite place $v$ of $E$.\end{itemize}
\endgroup

\needspace{4\baselineskip}
\begin{lemma}\label{lem:release}
Let $E\subset\bar{\Q}$ be a number field and $v$ a finite place of $E$.
\begin{enumerate}
\item If $u$ and $u'$ are Frobenius elements of $L_E$ at $v$, then $u'=i\,b\,u\,b^{-1}$ for some $b\in L_E$ and some $i$ in the image of inertia at $v$. So if a continuous homomorphism $\varphi$ of $L_E$ is trivial on the image of inertia at $v$, the conjugacy class of $\varphi(\mathrm{Frob}_v)$ under the image of $\varphi$ does not depend on the Frobenius element $\mathrm{Frob}_v$ at $v$.
\item Let $\Pi$ be a unitary sum of degree $n$. For almost all places $v$ of $F$, $\varphi_\Pi$ is trivial on the image of inertia at $v$, its eigenvalues at a Frobenius element at $v$ are those of $c(\Pi_v)$, and so its eigenvalues at the $k$-th power of a Frobenius element at $v$ are their $k$-th powers.
\item The group $W_E$, with its map onto $\Gamma_E$ and, for each finite extension $E'$ of $E$, the isomorphism $r_{E'}\colon C_{E'}\to W_{E'}^{\mathrm{ab}}$ inverse to the isomorphism induced by $w\mapsto\mathrm{artin}_{E'}(w)^{-1}$, is a Weil group of $E$ in the sense of Tate \cite[(1.1)]{Tat79}, with the normalization of \cite[(1.4.1)]{Tat79}. Thus $r_E^{-1}([w])=\mathrm{artin}_E(w)^{-1}$ for $w\in W_E$.
\item The parameter of a unitary Hecke character $\chi$ of $C_E$ is $z\mapsto\chi(r_E^{-1}([q(z)]))$ on $L_E$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $u=\mathrm{loc}(p,x,\sigma,1)$ and $u'=\mathrm{loc}(p,y,\sigma',1)$ be taken at $P=\mathrm{pr}(x)^{-1}(P_p)$ and $P'=\mathrm{pr}(y)^{-1}(P_p)$. The group $\Gamma_E$ acts transitively on the places of $\bar{\Q}$ above $v$, so $P'=h(P)$ for some $h\in\Gamma_E$, and $g=\mathrm{pr}(y)h\,\mathrm{pr}(x)^{-1}$ fixes $P_p$. By \cite[\texttt{WeilDeligneTheory.T.Weil.dense}]{gln} there is $d\in W_{\Q,P_p}$ such that $d^{-1}g$ fixes the field $\mathrm{pr}(x)(E)$. Put $b=y^{-1}w_p(d)\,x$. By \cite[\texttt{Datum.w\_gal}]{gln}, $\mathrm{pr}(b)=\mathrm{pr}(y)^{-1}d\,\mathrm{pr}(x)=h\cdot\mathrm{pr}(x)^{-1}(g^{-1}d)\,\mathrm{pr}(x)$, which lies in $\Gamma_E$, so $b\in L_E$. The elements $d$ and $\tau=\mathrm{pr}(x)\sigma\mathrm{pr}(x)^{-1}$ act on the residue field of $P_p$ as integral powers of $y\mapsto y^p$, so $w_p$ is multiplicative on the group they generate \cite[\texttt{Datum.w\_mul}]{gln}, and
\[
b\,u\,b^{-1}=y^{-1}w_p(d\tau d^{-1})\,y=\mathrm{loc}(p,y,\sigma'',1),\qquad \sigma''=\mathrm{pr}(b)\,\sigma\,\mathrm{pr}(b)^{-1}.
\]
The element $\sigma''$ lies in $\Gamma_E$ and acts on the residue field of $\mathrm{pr}(b)(P)=\mathrm{pr}(y)^{-1}d(P_p)=P'$ as $\sigma$ acts on that of $P$, so it is a geometric Frobenius element at $P'$. Then $\sigma'\sigma''^{-1}$ has degree $0$, and $u'=\mathrm{loc}(p,y,\sigma'\sigma''^{-1},1)\,b\,u\,b^{-1}$, because $\mathrm{loc}(p,y,\cdot,1)$ is a homomorphism on $W_{E,P'}$. For $\varphi$ as stated, $\varphi(u')=\varphi(b)\varphi(u)\varphi(b)^{-1}$.

(b) Let $v$ be a place as in the item on the unitary correspondence. An element $\mathrm{loc}(p,x,\sigma,c)$ with $\sigma$ of degree $0$ has trace $n$ under $\varphi_\Pi$, and a unitary matrix of size $n$ with trace $n$ is the identity. If $u=\mathrm{loc}(p,x,\sigma,1)$ is a Frobenius element at $v$, then $u^m=\mathrm{loc}(p,x,\sigma^m,1)$ with $\sigma^m$ of degree $-m$, so for every $m\ge1$ the trace of $\varphi_\Pi(u)^m$ is the sum of the $m$-th powers of the eigenvalues of $c(\Pi_v)$. These power sums determine the eigenvalues, by Newton's identities.

(c) The restriction of $\mathrm{artin}_E$ to $W_E$ is proper, hence continuous and closed, and it is a surjective homomorphism with kernel the closure $W_E^c$ of the commutator subgroup. So it induces an isomorphism of topological groups $W_E/W_E^c\to C_E$, and so does $w\mapsto\mathrm{artin}_E(w)^{-1}$. The map $W_E\to\Gamma_E$ is continuous and surjective. We check the conditions (W1)--(W4) of \cite[(1.1)]{Tat79}. Let $E'$ be a finite extension of $E$.
(W1) Let $N$ be a finite abelian extension of $E'$. If $\varpi$ is a uniformizer at a finite place $u$ of $E'$ and $\mathrm{artin}_{E'}(w)=[\varpi]$, then $r_{E'}([\varpi])$ is the class of $w^{-1}$, and $w$ acts on the residue fields of the places above $u$ as $y\mapsto y^{q_u}$, by the item on the Weil group. So at the places unramified in $N$, the composite of $r_{E'}$ with the map to $\mathrm{Gal}(N/E')$ sends uniformizers to geometric Frobenius elements, as the reciprocity homomorphism does in the normalization of \cite[(1.4.1)]{Tat79}. Two continuous homomorphisms from $C_{E'}$ that agree on the classes of the groups $E'^\times_u$ for $u$ outside a finite set $S$ agree everywhere: the ideles with finitely many components different from $1$, all outside $S$, are dense in the ideles with components $1$ in $S$, and $E'^\times$ is dense in $\prod_{u\in S}E'_u$.
(W2) Conjugation by $y\in W_E$ is compatible with $\mathrm{artin}$ by \cite[\texttt{Abelianises}]{gln}, which compares the maps $\mathrm{artin}$ of $E'$ for its embeddings $t$ and $\mathrm{pr}(y)\circ t$. The map $\mathrm{artin}$ for the embedding $\mathrm{pr}(y)\circ t$, followed by the isomorphism $C_{E'}\to C_{\mathrm{pr}(y)(E')}$ induced by $\mathrm{pr}(y)$, is $\mathrm{artin}_{\mathrm{pr}(y)(E')}$. This is \cite[\texttt{Weil2.Candidate.IsWeil}]{gln} for that isomorphism of fields, which has one embedding over the given one.
(W3) For $E'\subset E''$, \cite[\texttt{Weil2.Candidate.IsWeil}]{gln} says that $\mathrm{artin}_{E''}$ of the transfer of $w\in W_{E'}$ to $W_{E''}$, computed with coset representatives indexed by the embeddings of $E''$ over $E'$, is the image of $\mathrm{artin}_{E'}(w)$ under the map induced by the inclusion $\A_{E'}\to\A_{E''}$. Inversion commutes with both maps.
(W4) For finite Galois extensions $E'$ of $E$ the subgroups $W_{E'}^c$ decrease as $E'$ grows. They lie in the compact group $W_E^c$, the kernel of the proper map $\mathrm{artin}_E$ on $W_E$. Their intersection is $\{1\}$ by \cite[\texttt{Weil2.Candidate.IsWeil}]{gln}: every number field lies in such an $E'$, and $W_{E'}^c$ lies in the kernel of $\mathrm{artin}_{E''}$ for every $E''\subset E'$. By compactness, each compatible family of cosets of the $W_{E'}^c$ has exactly one common point, and each neighborhood of $1$ contains some $W_{E'}^c$. So $W_E$ is the inverse limit of the groups $W_E/W_{E'}^c$ as a topological group.
The last assertion is the definition of $r_E$.

(d) The map $z\mapsto\chi(r_E^{-1}([q(z)]))=\chi(\mathrm{artin}_E(q(z)))^{-1}$ is a continuous unitary character of $L_E$, since $q$ maps $L_E$ continuously to $W_E$. By the item on the Weil group, at $\mathrm{loc}(p,x,\sigma,c)$ it takes the value $\chi$ of the class of $\mathrm{rec}_v(\sigma)$, which is $\chi_v(\mathrm{rec}_v(\sigma))$, the value of $\varphi_\chi$ there. So the two characters satisfy the same identities of \cite[\texttt{Datum.Unr}]{gln} at every finite place, and they are equal by \cite[\texttt{Datum.Laws.unique}]{gln}.
\end{proof}

Sums, duals, twists and tensor products follow, with the correspondence for the isobaric sums that are not unitary (\cref{lem:all-sums}); they are also stated in \cite[\texttt{AllSums.Bijection}, \texttt{AllSums.Operations} and \texttt{AllSums.Characters}]{gln}. In particular the tensor product of the parameters of two unitary sums is the parameter of a unitary sum.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:all-sums}
Let $\|\cdot\|$ be the character of $L_F$ obtained from the Hecke character $|\cdot|$ of $F^\times\backslash\A^\times$ through the quotient $q\colon L_F\to W_F$ and the inverse of the reciprocity isomorphism $r_F$.
\begin{enumerate}
\item The character $\|\cdot\|$ is positive, and for almost all finite places $v$ it is trivial on inertia at $v$ and $\|\mathrm{Frob}_v\|=q_v^{-1}$. Every positive character of $L_F$ is $\|\cdot\|^s$ for exactly one real $s$, and every irreducible continuous representation of $L_F$ of finite dimension is $\varphi\otimes\|\cdot\|^s$ for a unitary $\varphi$ and a real $s$, both unique.
\item For an isobaric sum $\Pi=\isosum_i\tau_i|\det|^{s_i}$ of degree $n$ put
\begin{equation}\label{eq:parameter}
\varphi_\Pi=\bigoplus_i\varphi_{\tau_i}\otimes\|\cdot\|^{s_i}.
\end{equation}
For a unitary sum this is the parameter of the unitary correspondence. The map $\Pi\mapsto\varphi_\Pi$ is a bijection from the isobaric sums of degree $n$ onto the isomorphism classes of semisimple continuous representations of $L_F$ of dimension $n$, which are those of the form $\bigoplus_i\varphi_i\otimes\xi_i$ with $\varphi_i$ unitary and $\xi_i$ a positive character, and $\varphi_\Pi$ is the sum of as many irreducible representations as $\Pi$ has summands. A semisimple continuous representation $\varphi$ of dimension $n$ is isomorphic to $\varphi_\Pi$ exactly when it has the Frobenius eigenvalues of $\Pi$ at almost all places: for almost all $v$ it is trivial on inertia at $v$, and its eigenvalues at the $k$-th power of a Frobenius element at $v$ are the $k$-th powers of those of $c(\Pi_v)$, for every $k\ge1$.
\item Let $\Pi$ and $\Pi'$ be isobaric sums and $\chi$ a Hecke character of $F^\times\backslash\A^\times$. Then $\varphi_{\Pi\isosum\Pi'}=\varphi_\Pi\oplus\varphi_{\Pi'}$ and $\varphi_{\Pi^\vee}\cong\varphi_\Pi^\vee$; the parameter $\varphi_\chi$ is the character obtained from $\chi$ through the quotient $q\colon L_F\to W_F$ and the inverse of the reciprocity isomorphism $r_F$, and $\varphi_{\Pi\otimes\chi}\cong\varphi_\Pi\otimes\varphi_\chi$. If $\Pi$ and $\Pi'$ are unitary sums, there is a unitary sum with parameter $\varphi_\Pi\otimes\varphi_{\Pi'}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The character $\|\cdot\|$ is positive since $|\cdot|$ is. For real $t$ the Hecke character $|\cdot|^{it}$ is unitary, by \cref{lem:release}\textup{(d)} its parameter is $\|\cdot\|^{it}$, and its Satake class at a finite place $v$ is $q_v^{-it}$. By \cite[\texttt{Param.Bijection}]{gln}, applied with $t=1$ and $t=\sqrt2$, for almost all $v$ both characters are trivial on inertia at $v$ and take the values $q_v^{-i}$ and $q_v^{-i\sqrt2}$ at $\mathrm{Frob}_v$. For such $v$ put $y=\log\|g\|$ for $g$ in inertia at $v$, and $y=\log(q_v\|\mathrm{Frob}_v\|)$. Then $e^{iy}=e^{i\sqrt2y}=1$, so $y$ and $\sqrt2y$ lie in $2\pi\Z$, and $y=0$ since $\sqrt2$ is irrational. This is the first assertion. By the item on the group above, $L_F=\mathbb{R}\times C$ with $C$ compact. A positive character is trivial on $C$, whose image is a compact subgroup of $\mathbb{R}_{>0}$, and it is $x\mapsto e^{cx}$ on $\mathbb{R}$ for a real $c$. As $\|\mathrm{Frob}_v\|\ne1$, the character $\|\cdot\|$ is not trivial, so every positive character is $\|\cdot\|^s$ for exactly one real $s$. Let $\rho$ be irreducible. The central factor $\mathbb{R}$ acts by scalars $e^{zx}$, by Schur's lemma, so the restriction of $\rho$ to $C$ is irreducible, hence unitary for some inner product, and for the real $s$ with $\|(x,1)\|^s=e^{\operatorname{Re}(z)x}$ the representation $\rho\otimes\|\cdot\|^{-s}$ is unitary. If $\varphi\otimes\|\cdot\|^s\cong\varphi'\otimes\|\cdot\|^{s'}$ with $\varphi$ and $\varphi'$ unitary, the absolute values of the scalars by which $\mathbb{R}$ acts give $s=s'$, and then $\varphi\cong\varphi'$.

Both (b) and (c) come down to Frobenius eigenvalues at almost all places, by two facts: every irreducible continuous representation of $L_F$ of finite dimension is $\varphi_\tau\otimes\|\cdot\|^s$ for a unitary cuspidal $\tau$ and a real $s$, both unique, by (a) and the unitary correspondence \cite[\texttt{Param.Bijection}]{gln}; and an isobaric sum is determined, with its summands, by its Satake classes at almost all places \cite[Theorem~4.4]{JS81}.

(b) By these facts $\varphi_\Pi$ is well defined, its irreducible summands correspond to the summands of $\Pi$, and $\Pi\mapsto\varphi_\Pi$ is a bijection onto the isomorphism classes of sums of irreducible continuous representations, which are the semisimple ones and, by (a), those of the form stated. For almost all $v$ the $\varphi_{\tau_i}$ and $\|\cdot\|$ are trivial on inertia at $v$, by the unitary correspondence and (a), and the eigenvalues of $\varphi_\Pi$ at the $k$-th power of $\mathrm{Frob}_v$ are the $k$-th powers of those of $\bigoplus_iq_v^{-s_i}c(\tau_{i,v})=c(\Pi_v)$. Conversely, if a semisimple $\varphi\cong\varphi_{\Pi'}$ has the Frobenius eigenvalues of $\Pi$ at almost all places, then $c(\Pi'_v)$ and $c(\Pi_v)$ have the same eigenvalues, hence are equal, for almost all $v$, and $\Pi'=\Pi$. The parameter that the unitary correspondence attaches to a unitary sum $\Pi$ has the Frobenius eigenvalues of $\Pi$, so it is $\varphi_\Pi$.

(c) The first equality is the definition; for unitary sums it says that the unitary correspondence \cite[\texttt{Param.Bijection}]{gln} takes isobaric sums to direct sums. Write $\chi=\chi_0|\cdot|^t$ with $\chi_0$ unitary and $t$ real. Then $\varphi_\chi=\varphi_{\chi_0}\otimes\|\cdot\|^t$ is obtained from $\chi$ through $q$ and the inverse of $r_F$, by \cref{lem:release}\textup{(d)} for $\chi_0$ and by definition for $|\cdot|^t$. By (b) for $\Pi$ and for $\chi$, the semisimple representations $\varphi_\Pi^\vee$ and $\varphi_\Pi\otimes\varphi_\chi$ have at almost all places the Frobenius eigenvalues of $c(\Pi_v)^{-1}=c(\Pi^\vee_v)$ and of $c(\chi_v)c(\Pi_v)=c((\Pi\otimes\chi)_v)$, so the last assertion of (b) gives $\varphi_{\Pi^\vee}\cong\varphi_\Pi^\vee$ and $\varphi_{\Pi\otimes\chi}\cong\varphi_\Pi\otimes\varphi_\chi$. Finally, if $\Pi$ and $\Pi'$ are unitary sums, then $\varphi_\Pi\otimes\varphi_{\Pi'}$ is continuous and unitary, so it is the parameter of a unitary sum by the unitary correspondence.
\end{proof}

By \cref{lem:all-sums}(b) every isobaric sum $\Pi$ has a parameter, the representation $\varphi_\Pi$ of \eqref{eq:parameter}. The determinant of the parameter of a cuspidal representation $\tau$ is the parameter of its central character. Indeed it is the product of a unitary character and a positive one, so by \cref{lem:all-sums}(b) for $n=1$ it is the parameter of a Hecke character, which has the values of the central character of $\tau$ at almost all places, and a Hecke character is determined by its components at almost all places.

The following statement follows from the unitary correspondence.
Its proof is the argument with the $L$-functions $L(s,\tau^\vee\times\sigma)$ of the pairs of cuspidal summands \cite{JS81}, and the lemma is used in the form of \cref{lem:closure-basic}(c).

\needspace{4\baselineskip}
\begin{lemma}\label{lem:density}
Two continuous unitary
representations of $L_F$ of the same dimension whose traces agree at
the Frobenius elements of almost all places are isomorphic.
\end{lemma}

\begin{proof}
Let $n$ be their common dimension. We may take $n>0$.
By the unitary correspondence \cite[\texttt{Param.Bijection}]{gln} the representations are the parameters of unitary
sums $\Pi$ and $\Pi'$ of degree $n$. Choose a finite set $S$ containing
the archimedean places such that outside $S$ all their summands are
unramified, the eigenvalues of the two representations at a Frobenius element
are those of $c(\Pi_v)$ and of $c(\Pi'_v)$, and the two traces agree. For $v\notin S$ the
eigenvalues of $c(\Pi_v)$ and $c(\Pi'_v)$ have absolute value $1$, since the
representations are unitary, and the eigenvalues of $c(\tau_v)$, for each
cuspidal summand $\tau$ of $\Pi$ or $\Pi'$, are among them. Put
\[
 t_{v,k}=\tr(c(\Pi_v)^k)-\tr(c(\Pi'_v)^k).
\]
Then $t_{v,1}=0$ and $|t_{v,k}|\le 2n$.

Let $d_\tau$ be the multiplicity of a unitary cuspidal representation $\tau$ in $\Pi$ minus
its multiplicity in $\Pi'$; the summands of degree $1$ are Hecke characters. For real $s>1$ the
unramified Euler factors give
\[
 D(s)=\prod_{\tau,\sigma}
 L^S(s,\tau^\vee\times\sigma)^{d_\tau d_\sigma}
 =\exp\Bigl(\sum_{v\notin S}\sum_{k\ge2}
 \frac{|t_{v,k}|^2}{kq_v^{ks}}\Bigr).
\]
Indeed the dual inverts the eigenvalues, which here conjugates them, the logarithmic
series of the factors converge absolutely for $s>1$, and the exponent lies between
$0$ and $4n^2\sum_{v\notin S}q_v^{-2}<\infty$, since $1/k\le1/2$ for $k\ge2$ and $q_v\ge2$.
By \cite[(4.5.7)--(4.5.11), pp.~810--811]{JS81}, applied to the
formal difference $\sum_\tau d_\tau\tau$ paired with itself,
$(s-1)^{\sum_\tau d_\tau^2}D(s)$ has a finite non-zero limit as
$s\to1$ through real $s>1$. Since $D(s)$ stays bounded, every $d_\tau$ is zero.
Hence $\Pi=\Pi'$, and the unitary correspondence gives the isomorphism.
\end{proof}

We pass between a representation and the Zariski closure of its image by the following standard fact.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:std-semisimple}\label{lem:semisimple}
Let $\Gamma$ be a group, $G$ a linear algebraic group over $\C$ with a faithful algebraic representation $r$, and $\varphi\colon\Gamma\to G(\C)$ a homomorphism. The Zariski closure of the image of $\varphi$ is reductive if and only if $r\circ\varphi$ is semisimple. In particular, the Zariski closure of the image of a semisimple representation of $\Gamma$ on a complex vector space of finite dimension is reductive, and for a homomorphism $\varphi\colon\Gamma\to G_2(\C)$ the Zariski closure of the image is reductive if and only if $\std\circ\varphi$ is semisimple.
\end{lemma}

\begin{proof}
The representation $r$ is faithful, so it maps the Zariski closure of the image of $\varphi$ isomorphically onto that of the image of $r\circ\varphi$, and a subspace is stable under a subgroup of $\GL_n(\C)$ exactly when it is stable under its Zariski closure. A linear algebraic group over $\C$ is reductive exactly when it acts semisimply on a faithful representation. The two cases named are $G=\GL_n$ with $r$ the identity, and $G=G_2$ with $r=\std$.
\end{proof}

We also use the following consequence of the statements above. It reads the trivial summands of a unitary sum, and the identities between the traces of its Satake classes, off the image of its parameter. Part (c) is the form in which \cref{lem:density} is used: applied to the pairs $A$, $B$ of \cref{lem:shape-closed}, whose traces agree on the elements of $G_2$ shape, it shows that every element of $H$ has $G_2$ shape when the classes $c(\Pi_v)$ do.

\needspace{5\baselineskip}
\begin{lemma}\label{lem:closure-basic}
Let $\Pi$ be a unitary sum of degree $n$ and let $H\subset\GL_n(\C)$ be the Zariski closure of $\varphi_\Pi(L_F)$.
\begin{enumerate}
\item The group $H$ is reductive.
\item The multiplicity of the trivial representation of $\GL_1(\A)$ among the summands of $\Pi$ is the dimension of the space of vectors fixed by $H$.
\item Let $A$ and $B$ be algebraic representations of $\GL_n(\C)$ of the same dimension such that $\tr A(c(\Pi_v))=\tr B(c(\Pi_v))$ for almost all $v$. Then $\tr A=\tr B$ on $H$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The representation $\varphi_\Pi$ is unitary, hence semisimple, and \cref{lem:semisimple} applies.

(b) By \cref{lem:all-sums}(b), the summands of $\Pi$ correspond to the irreducible summands of $\varphi_\Pi$, and the trivial representation of $\GL_1(\A)$ corresponds to the trivial character of $L_F$ by the unitary correspondence \cite[\texttt{Param.Bijection}]{gln} and \cref{lem:density}, both being unitary characters with the Frobenius eigenvalue $1$ at almost all places.

(c) By the unitary correspondence \cite[\texttt{Param.Bijection}]{gln}, for almost all $v$ and every Frobenius element $u$ at $v$ the semisimple part of $\varphi_\Pi(u)$ lies in the class $c(\Pi_v)$, since its powers have the traces of the powers of that class. So the continuous unitary representations $A\circ\varphi_\Pi$ and $B\circ\varphi_\Pi$, formed after making $A$ and $B$ unitary on the unitary group, have the same dimension and the same traces at these elements. By \cref{lem:density} they are isomorphic, so $\tr A=\tr B$ on $\varphi_\Pi(L_F)$ and on its Zariski closure.
\end{proof}

The last lemma of this subsection turns a pole of an $L$-function at $s=1$ into a fixed vector. Part (a) uses nothing from \cite{gln}; it is used in \cref{sec:exclusion}. Part (b) is used in the proof of \cref{lem:type}, with $r=\Lambda^2$.

\needspace{5\baselineskip}
\begin{lemma}\label{lem:pole-order}
Let $S$ be a finite set of places containing the archimedean ones.
\begin{enumerate}
\item Let $Y$ be a unitary sum whose summands are unramified outside $S$. Then $L^S(s,Y)$ extends to a meromorphic function on $\C$, and the order of its pole at $s=1$ is the multiplicity of the trivial representation of $\GL_1(\A)$ in $Y$.
\item Let $\Pi$ be a unitary cuspidal automorphic representation of $\GL_n(\A)$ and let $r$ be an algebraic representation of $\GL_n(\C)$ on a space $W$. There is a finite set $S_0=S_0(\Pi,r)$ containing the archimedean places and those where $\Pi$ is ramified such that for every finite set $S\supset S_0$ the product
\[
L^S(s,\Pi,r)=\prod_{v\notin S}\det\bigl(1-r(c(\Pi_v))q_v^{-s}\bigr)^{-1}
\]
converges for $\Re s>1$ and extends to a meromorphic function on $\C$, and the order of its pole at $s=1$ is the dimension of the space of vectors of $W$ fixed by $\varphi_\Pi(L_F)$. This is also the dimension of the space of fixed vectors in $W^\vee$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function $L^S(s,Y)$ is the product of $\zeta_F^S(s)^m$, where $m$ is the multiplicity of the trivial representation, and of the functions $L^S(s,\tau)$ for the other summands $\tau$ of $Y$, which are meromorphic on $\C$ \cite[Theorem~13.8 and Corollary~13.8]{GJ72}, and holomorphic and non-zero at $s=1$ \cite[Propositions~(3.3) and~(3.6) and Theorem~(3.7)]{JS81}.

(b) The representation $r\circ\varphi_\Pi$ is unitary for a suitable inner product. By the unitary correspondence \cite[\texttt{Param.Bijection}]{gln} it is the parameter of a unitary sum $Y$ with $c(Y_v)=r(c(\Pi_v))$ for almost all $v$, and by \cref{lem:closure-basic}(b) the multiplicity of the trivial representation of $\GL_1(\A)$ in $Y$ is the dimension of the space of fixed vectors in $W$. Let $S_0$ be a finite set of places, containing the archimedean places and those where $\Pi$ is ramified, outside which the summands of $Y$ are unramified, $c(Y_v)=r(c(\Pi_v))$, and $\varphi_\Pi$ is trivial on inertia and has the eigenvalues of $c(\Pi_v)$ at a Frobenius element. If $S\supset S_0$, then $L^S(s,\Pi,r)=L^S(s,Y)$, and (a) applies. For $v\notin S$ the eigenvalues of $c(\Pi_v)$ are those of the unitary matrix $\varphi_\Pi(\mathrm{Frob}_v)$, so they have absolute value $1$, and so do those of $r(c(\Pi_v))$; hence the product converges for $\Re s>1$. The last assertion holds because $r\circ\varphi_\Pi$ is semisimple.
\end{proof}

\subsection{The stabilization, the two classifications and the lift}\label{ss:sources}
The lift to $\GL_8$ and the identity of \cref{ss:identity} come from the twisted trace formula, and we use three things: the stabilization of the twisted trace formula by M{\oe}glin and Waldspurger \cite{MW16}; the classification of Arthur \cite{Art13} and that of Mok \cite{Mok15} over number fields, as in \cite[p.~4]{GST26}, of which Arthur's is also used directly, in \cref{lem:SO8-parameter} and in \cref{sec:taibi}; and the lift itself, with the results on triality and on the adjoint lifting of \cite{Gan26,GST26,Tak26a,Tak26b}, which are quoted where they are used.
The stabilization and the two classifications rest on published work together with the preprints \cite{HD26} and \cite{AGIKMS} and the list of corrections \cite{WalErr09}, which is on its author's web page, and \cite{Gan26,GST26,Tak26a,Tak26b} are preprints. The places in these sources are the following.
\begin{itemize}
\item \emph{The twisted fundamental lemma for the full spherical Hecke algebra.} It is \cite[X.5.5--X.5.7]{MW16}. Lemaire, M{\oe}glin and Waldspurger reduce it to the unit case for unramified elliptic endoscopic data whose group is a torus \cite[Sections~1.3, 1.7 and~2.8]{LMW18}, and Lemaire and Waldspurger prove this case over $p$-adic fields for every $p$ \cite[Section~2.2]{LW17}.
\item \emph{The twisted weighted fundamental lemma.} It is assumed in \cite[p.~2, before Theorem~0.1]{Tak26b}. It suffices to have it outside a finite set of places \cite[II.4.4, VII.2.1 and X.8.1]{MW16}, and we take this set large enough for \cref{lem:sieve}. Outside it, by the comparison of \cite[Sections~7.3, 8.6 and~8.7]{Wal09} and the reduction of \cite[Th\'eor\`eme~3.8]{Wal09b}, with the constant of Section~3.7 as corrected in \cite[Section~1]{WalErr09}, it follows from the weighted fundamental lemma for Lie algebras and its nonstandard variant; compare \cite[p.~4]{Tak26a} and \cite[Section~1.14]{HD26}.
\item \emph{The weighted fundamental lemma for Lie algebras.} Chaudouard and Laumon proved it by means of the truncated Hitchin fibration \cite[Th\'eor\`emes~6.2.2 and~11.1.1]{CL10}, in equal characteristic prime to the order of the Weyl group, when $G$ and the elliptic endoscopic group $M'$ of a Levi subgroup $M$ are split \cite[Th\'eor\`eme~19.1.1]{CL12}. For unramified data in good characteristic, and for the nonstandard variant, we use it as stated in \cite[Theorems~16.6 and~17.9]{HD26}. There the local parameter is globalized by a section with prescribed jets that is transverse to the reduced discriminant away from the prescribed divisor \cite[Lemma~16.25]{HD26}, and the proof outlines how the Bertini--Poonen sieve of \cite[Section~16.6.3]{HD26} gives it. \Cref{lem:sieve} writes this sieve out when the residue field has more than $N_G$ elements, where $N_G$ is the number of positive roots of the group.
\item \emph{The classifications.} The results above supply the stabilization in \cite[Hypothesis~3.2.1]{Art13} and \cite[Hypothesis~4.2.1]{Mok15}. For the local steps we use \cite[Theorems~1.8.1, 1.9.1 and~1.10.5, the last under the induction hypothesis~1.10.4]{AGIKMS}. That hypothesis, the local theorems for the tempered parameters of the group and for all parameters of the classical groups of smaller standard dimension, holds where Theorem~1.10.5 is used, at the start of \cite[Chapter~7]{Art13} and at the corresponding step of \cite{Mok15}, since the induction there is on this dimension and the tempered local theorems are proved before that step \cite[Sections~0.1 and~0.2.3, and p.~32]{AGIKMS}. The classifications include the criterion of \cite[Theorem~1.5.3(a)]{Art13} for the type.
\item \emph{The adjoint lifting.} The application of \cite[Theorem~1.3]{Gan26} in \cref{lem:adjoint-type}(b) uses the construction of \cite[(1.1)]{Gan26}, supplied by \cite[Theorem~3.8, Proposition~3.9 and Corollary~3.11]{GST26} and \cref{lem:adjoint-type}(a).
\end{itemize}

\subsection{The lift to \texorpdfstring{$\GL_8$}{GL₈}}\label{ss:lift}
The proof of \cref{thm:main} starts from the lift of \cite{GST26}. A \emph{family} is a collection $c=(c_v)$ of semisimple conjugacy classes in a complex dual group, one for each place $v$ outside a finite set, two families being identified when they agree at almost all places; the family of an automorphic representation is that of its Satake classes. Let $\varsigma\colon G_2(\C)\to\Spin_8(\C)$ be the inclusion of the group of fixed points of the triality automorphism $\theta$, and let $\mathrm{Std}_8\colon\Spin_8(\C)\to\SO_8(\C)\subset\GL_8(\C)$ be the vector representation. The composite is the first map of \eqref{eq:two-maps}. The group $\Spin_8(\C)$ is the dual group of $\PGSO_8$ and of its inner forms.

\needspace{4\baselineskip}
\begin{theorem}[Gan, Shin and Takanashi {\cite[Theorem~3.8, Proposition~3.9, Corollary~3.10]{GST26}}]\label{thm:GST}
Let $\pi$ be a discrete automorphic representation of $G_2(\A)$.
\begin{enumerate}
\item There are an inner form $G_z$ of $\PGSO_8$ over $F$, attached to an octonion algebra, and an automorphic representation $\Sigma$ of $G_z(\A)$ such that $c(\Sigma_v)=\varsigma(c(\pi_v))$ in $\Spin_8(\C)$ for almost all $v$.
\item There is an isobaric sum $\Pi$ of degree $8$ such that $c(\Pi_v)=1\oplus\std(c(\pi_v))$ for almost all $v$.
\end{enumerate}
\end{theorem}

The lift of \cite{GST26} also matches infinitesimal characters at the archimedean places. The sum $\Pi$ is unique; it is the lift of $\pi$ to $\GL_8$. Its Satake classes have $G_2$ shape at almost all places, by \eqref{eq:shape}. Its exponents need not vanish: for the trivial representation of $G_2(\A)$ the lift is $1\isosum1\isosum|\cdot|^{\pm1}\isosum|\cdot|^{\pm2}\isosum|\cdot|^{\pm3}$. In the same way every cuspidal automorphic representation $\tau$ of $\GL_3(\A)$ has a lift $\Ad\tau$, an isobaric sum of degree $8$ with $c((\Ad\tau)_v)=\Ad(c(\tau_v))$ for almost all $v$, and its exponents vanish, so that $\Ad\tau$ is a unitary sum \cite[Definition~3.1 and Corollary~3.11]{GST26}. At an archimedean place $v$ the infinitesimal character of $(\Ad\tau)_v$ is the image under $\Ad$ of that of $\tau_v$, since the lifts of \cite[Theorem~3.8 and Proposition~3.9]{GST26}, through which $\Ad\tau$ is obtained, match infinitesimal characters, and $\Ad\tau$ is unique as $\Pi$ is.

The groups $G_z$ of \cref{thm:GST}(a) are the groups $\PGSO(N_z)$, where $N_z$ is the norm form of an octonion algebra over $F$; they are the forms of $\PGSO_8$ with a triality automorphism $\theta$ whose fixed group is a form of $G_2$. At a real place the group $G_z$ is split or compact, and it is split at all other places; if it is compact at no real place, it is split over $F$ \cite[Lemma~2.15 and Section~3]{GST26}. In the cases we need, the lift is the isobaric sum $\Pi_\psi$ of a discrete Arthur parameter $\psi$ of $\SO_8$ (\cref{lem:SO8-parameter}). A discrete Arthur parameter of the split group $\SO_8$ is a formal sum $\psi=\isosum_i\pi_i[d_i]$, where $d_i\ge1$, $\pi_i$ is a self-dual unitary cuspidal automorphic representation of $\GL_{m_i}(\A)$, the pairs $(\pi_i,d_i)$ are pairwise distinct, $\sum_im_id_i=8$, the representation $\pi_i$ is of orthogonal type if $d_i$ is odd and of symplectic type if $d_i$ is even, and $\prod_i\omega_{\pi_i}^{d_i}=1$ for the central characters \cite[Section~1.4]{Art13}. Here $\pi_i$ is of \emph{symplectic type} when $L(s,\pi_i,\Lambda^2)$ has a pole at $s=1$, and it has exactly one of the two types \cite[Theorem~1.5.3(a)]{Art13}. The isobaric sum of $\psi$ is
\[
\Pi_\psi=\isosum_i\isosum_{j=1}^{d_i}\pi_i|\det|^{(d_i+1-2j)/2}.
\]

\needspace{4\baselineskip}
\begin{lemma}\label{lem:SO8-parameter}
Let $G_z=\PGSO(N_z)$ be as above, let $\Sigma$ be an automorphic representation of $G_z(\A)$, and let $\Pi$ be an isobaric sum of degree $8$ with $c(\Pi_v)=\mathrm{Std}_8(c(\Sigma_v))$ for almost all $v$. Suppose that $G_z$ is split and $\Sigma$ is cuspidal, or that $G_z$ is not split. Then $\Pi=\Pi_\psi$ for a discrete Arthur parameter $\psi$ of $\SO_8$.
\end{lemma}

\begin{proof}
If $G_z$ is not split, it is compact at a real place and anisotropic over $F$, so $\Sigma$ is cuspidal in this case also. The restriction of $\Sigma$ to $\SO(N_z)$ contains a discrete automorphic representation $\sigma$, whose Satake classes at almost all places are the images of those of $\Sigma$ under $\Spin_8(\C)\to\SO_8(\C)$, as in the proof of \cite[Proposition~3.9]{GST26}. It is enough to find a discrete Arthur parameter $\psi$ of $\SO_8$ such that, for almost all $v$, the class $c(\Pi_{\psi,v})$ is the image of $c(\sigma_v)$ in $\GL_8(\C)$: then $\Pi_\psi$ has the Satake classes of $\Pi$ at almost all places, and $\Pi_\psi=\Pi$.

Let $G_z$ be split. Then $\sigma$ lies in the part of the discrete spectrum of $\SO_8$ that has the Satake classes of a self-dual parameter $\psi$ of $\GL_8$ at almost all places \cite[Corollary~3.4.3]{Art13}, and $\psi$ is a discrete Arthur parameter of $\SO_8$ by the decomposition of \cite[Theorem~1.5.2]{Art13}. Let $G_z$ not be split. Then $\SO(N_z)$ is quasi-split at all places except the real places where $N_z$ is definite, and there is such a place. For these groups the multiplicity formula of Ta\"ibi \cite[Theorem~4.0.1]{Tai19} is stated over a totally real field \cite[Section~3.1]{Tai19}, and $F$ may have complex places. \Cref{lem:taibi} proves by his method, over every number field, the consequence that we need: each discrete automorphic representation of $\SO(N_z)$ has, at almost all places, the Satake classes in $\GL_8(\C)$ of a discrete Arthur parameter of $\SO_8$. Applied to $\sigma$ it gives $\psi$. In each case the classes of $\sigma$ are determined at almost all finite places only up to the outer automorphism of $\SO_8$ at each such place, since \cite[Sections~1.5 and~3.4]{Art13} and the proof of \cref{lem:taibi} work with Hecke functions invariant under it; the outer automorphism leaves their images in $\GL_8(\C)$ unchanged, and these images are all that the lemma uses.
\end{proof}

The lift $\Ad\tau$ comes from the split form, and this gives its orthogonal type when no character is a summand of it. Part (a) of the next lemma is used in \cref{sec:exclusion}, in \cref{lem:compact-forms} and in \cref{ss:noncyclic}.
Part (b) is used in \cref{ss:noncyclic}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:adjoint-type}
Let $\tau$ be a unitary cuspidal automorphic representation of $\GL_3(\A)$.
\begin{enumerate}
\item Let $\Sigma$ be an automorphic representation of $G_z(\A)$ such that $c((\Ad\tau)_v)=\mathrm{Std}_8(c(\Sigma_v))$ for almost all $v$ and such that, at every real place $v$, the infinitesimal character of $(\Ad\tau)_v$ is the image of that of $\Sigma_v$. Then $G_z$ is split.
\item If no character is a summand of $\Ad\tau$, in particular if $\Ad\tau$ is cuspidal, then $\Ad\tau$ is an isobaric sum of pairwise distinct self-dual cuspidal representations of orthogonal type, and the product of their central characters is trivial.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Suppose that $G_z$ is compact at a real place $v_0$. Let $\{\lambda_1,\lambda_2,\lambda_3\}$ be the infinitesimal character of $\tau_{v_0}$. Since $\tau_{v_0}$ is unitary, this set is stable under $\lambda\mapsto-\bar\lambda$. The infinitesimal character of $\Sigma_{v_0}$ is $(\lambda_1-\lambda_2,\lambda_2-\lambda_3,\lambda_1-\lambda_3,0)$ in the usual coordinates of $D_4$, up to the Weyl group. Since $G_z(F_{v_0})$ is compact, $\Sigma_{v_0}$ has finite dimension, and its infinitesimal character has real coordinates with pairwise distinct absolute values. So the three differences are real, the $\lambda_i$ have the same imaginary part, their real parts are $a$, $0$, $-a$, and the coordinates have the absolute values $|a|$, $|a|$, $2|a|$ and $0$, two of which are equal. This is a contradiction. So $G_z$ is compact at no real place, and it is split.

(b) Let $\sigma$ be a cuspidal constituent of the restriction of $\tau$ to $\SL_3(\A)$. As in the proof of \cite[Corollary~3.11]{GST26}, \cite[Theorem~3.8]{GST26} applied to $\sigma$ gives a group $G_z$ and an automorphic representation $\Sigma$ of $G_z(\A)$ whose lift to $\GL_8$ is $\Ad\tau$ \cite[Proposition~3.9]{GST26}, and $G_z$ is split by (a). So the construction of $\Ad\tau$ realizes the composite \cite[(1.1)]{Gan26}: restriction from $\GL_3$ to $\SL_3$ and choice of the constituent $\sigma$, the twisted endoscopic lift to $\PGSO_8$, the pull-back to $\SO_8$ and the standard lift to $\GL_8$, which on dual groups is $\GL_3(\C)\to\PGL_3(\C)\to\Spin_8(\C)\to\SO_8(\C)\to\GL_8(\C)$. As no character is a summand of $\Ad\tau$, we are not in case (i) of \cite[Theorem~1.3]{Gan26}, and the last paragraph of that theorem shows that $\Ad\tau$ is an isobaric sum of pairwise distinct self-dual cuspidal representations of orthogonal type. The product of their central characters is trivial, since $c((\Ad\tau)_v)=\Ad(c(\tau_v))$ has determinant $1$ for almost all $v$. A cuspidal $\Ad\tau$ is its own only summand \cite[Theorem~4.4]{JS81}, so it has no character as a summand.
\end{proof}

The next lemma is used in \cref{lem:corrections} and in \cref{ss:other-lifts}. It transfers to $\GL_7$ the discrete automorphic representations of the split group $\SO_4$, an elliptic endoscopic group of $G_2$, and the characters of the tori $T_E\times T_E$, the proper elliptic endoscopic groups of $\SO_4$ \cite[Sections~3.1.2 and~3.1.3]{GST26}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:GL7-transfers}
Let $\SO_4(\C)=(\SL_2(\C)\times\SL_2(\C))/\mu_2$ be the centralizer in $G_2(\C)$ of an element of order $2$, whose two factors belong to a long and to a short root, and let $\hat T$ be its diagonal torus. In both parts, $\Pi_7$ is an isobaric automorphic representation of $\GL_7(\A)$, whose exponents may be non-zero.
\begin{enumerate}
\item Let $\sigma$ be a discrete automorphic representation of the split group $\SO_4(\A)$. There is a $\Pi_7$ with $c(\Pi_{7,v})=\std(c(\sigma_v))$ for almost all $v$.
\item Let $E$ be a quadratic extension of $F$, let $T_E$ be its torus of elements of norm one, so that $T_E\times T_E$ has dual torus $\hat T$, and let $\xi$ be a character of $(T_E\times T_E)(F)\backslash(T_E\times T_E)(\A)$. Let $n$ be the image of $(j,j)$ for an element $j$ of $\SL_2(\C)$ that inverts the diagonal torus; since $j^2=-1$, $n^2=1$. Embed the $L$-group of $T_E\times T_E$ in $\SO_4(\C)\times W_F$ by the inclusion on $\hat T$, by $w\mapsto(1,w)$ for $w\in W_E$ and by $w\mapsto(n,w)$ for the other elements $w$ of $W_F$. There is a $\Pi_7$ with $c(\Pi_{7,v})=\std(c_v)$ for almost all $v$, where $c_v$ is the image of the Satake parameter of $\xi_v$ under this embedding.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\GSO_4$ be the split group $(\GL_2\times\GL_2)/\{(z,z^{-1})\}$. The map $(g_1,g_2)\mapsto\det g_1\det g_2$ on $\GSO_4$ has kernel $\SO_4$ and image the torus $\mathbb{G}_m$, which is the setting of \cite[Section~5.1]{GT19}. By the restriction theorem of Hiraga and Saito \cite[Theorem~5.1.2]{GT19}, $\sigma$ occurs in the restriction of a discrete automorphic representation of $\GSO_4(\A)$, and the Satake classes of the latter map to those of $\sigma$ at almost all places \cite[Lemma~5.1.1]{GT19}. The map $\GL_2\times\GL_2\to\GSO_4$ is surjective on rational and adelic points, with compact fibers on the automorphic quotients once these are taken modulo the identity components of the real points of the split centers, so the representation of $\GSO_4(\A)$ pulls back to a representation $\tau_1\otimes\tau_2$ of $\GL_2(\A)\times\GL_2(\A)$, for two discrete automorphic representations $\tau_1$, $\tau_2$ of $\GL_2(\A)$ with the same central character $\omega$. We number them so that $\tau_2$ belongs to the factor of $\SO_4(\C)$ attached to a short root. On dual groups, a pair $(A,B)$ in $\GL_2(\C)^2$ with $\det A=\det B$ maps to its class $p(A,B)$ in $\SO_4(\C)$. Here we write $\GL_2(\C)^{(2)}$ for the group of these pairs, which is the group $\mathrm{GSpin}_4(\C)$ of \cite[Section~3.1.2]{GST26}, and
\[
p\colon\GL_2(\C)^{(2)}\to\SO_4(\C),\qquad p(A,B)=\text{the class of }(A/\delta,B/\delta),\quad\delta^2=\det A ,
\]
the class being taken in the quotient $\SO_4(\C)$ of $\SL_2(\C)\times\SL_2(\C)$. The two choices of $\delta$ give the same class, and $p$ is a surjective homomorphism of algebraic groups. The representation $\std$ of $G_2(\C)$ restricts to $\SO_4(\C)$ as the sum of the tensor product of the two standard representations and of the symmetric square of the second. So $\std(p(A,B))$ is $(A\otimes B)/d\oplus\Sym^2(B)/d$ with $d=\det A$, and
\[
\Pi_7=\bigl((\tau_1\boxtimes\tau_2)\otimes\omega^{-1}\bigr)\isosum\Ad^0(\tau_2),
\]
where $\boxtimes$ is the tensor product of Ramakrishnan \cite[Theorem~M]{Ram00}, an isobaric automorphic representation of $\GL_4(\A)$, and $\Ad^0$ is the lift of Gelbart and Jacquet \cite[Theorem~9.3, Section~3.7 and Remark~9.9]{GJ78}. When $\tau_i$ is not cuspidal it is $\chi\circ\det$ for a character $\chi$, with Satake classes those of $\chi|\cdot|^{1/2}\isosum\chi|\cdot|^{-1/2}$. The product $\boxtimes$ is extended to such sums by additivity, and $\Ad^0(\tau_2)$, if $\tau_2$ is not cuspidal, is $1\isosum|\cdot|\isosum|\cdot|^{-1}$, which has the Satake classes of the symmetric square divided by the determinant.

(b) Let $t_1$ and $t_2$ be the coordinates of the diagonal torus of $\SL_2(\C)\times\SL_2(\C)$. The non-zero weights of $\std$ are $x=t_1t_2$, $y=t_1/t_2$, $x/y=t_2^2$ and their inverses. The characters $x$ and $y$ are a basis of the characters of $\hat T$, and through them the two factors of $T_E\times T_E$ correspond to $x$ and to $y$; we write $\xi$ accordingly as $\xi=(\xi_x,\xi_y)$, with characters $\xi_x$ and $\xi_y$ of $T_E(F)\backslash T_E(\A)$. The embedding of the statement sends the non-trivial element of the Galois group of $E$ over $F$ to an element that inverts $t_1$ and $t_2$ and acts by $-1$ on the weight space of weight zero. For an idele $z$ of $E$, with conjugate $\bar z$, the idele $z/\bar z$ has norm one. Let $\nu$ and $\nu'$ be the characters of $E^\times\backslash\A_E^\times$ given by
\[
\nu(z)=\xi_x(z/\bar z),\qquad\nu'(z)=\xi_y(z/\bar z).
\]
Then
\[
\Pi_7=\mathrm{AI}(\nu)\isosum\mathrm{AI}(\nu')\isosum\mathrm{AI}(\nu/\nu')\isosum\eta,
\]
where $\eta$ is the quadratic character of $E/F$ and $\mathrm{AI}$ is automorphic induction from $E$ to $F$ \cite[Proposition~12.1]{JL70}, with $\mathrm{AI}(\gamma\circ N_{E/F})=\gamma\isosum\gamma\eta$.
\end{proof}
\section{The stable identity at a family}\label{ss:identity}
\Cref{sec:exclusion,ss:cyclic-cubic,sec:reducible} rest on one identity, which we recall in the setting of \cite[Section~3]{GST26}, for the groups $G_z$ of \cref{ss:lift}. Let $S$ be a finite set of places containing the archimedean ones and the finite set $V_{\mathrm{ram}}$ of \cite[Section~2.6]{GST26}, which is that of \cite[VI.1.1]{MW16} together with the finite places at which a fixed additive character of $F\backslash\A$ does not have the ring of integers as conductor. Let $\zeta$ be a $\theta$-invariant infinitesimal character at infinity, and let $c$ be a family of $\theta$-invariant semisimple classes of $\Spin_8(\C)$, in the sense of \cref{ss:lift}. For a test function $f=\otimes_{v\in S}f_v$ on the twisted spaces $G_z\theta$, completed by the unit of the spherical Hecke algebra at each place outside $S$, the identity \cite[(3.10)]{GST26}, which we call the \emph{stable identity}, reads
\begin{equation}\label{eq:stable-identity}
I_{\zeta,c}(f)=S^{G_2}_{\zeta,c}(f^{G_2})+\tfrac12\,S^{\SO_4}_{\zeta,c}(f^{\SO_4})+S^{\SL_3}_{\zeta,c}(f^{\SL_3}).
\end{equation}
Here $I_{\zeta,c}$ is the part of the discrete part of the twisted trace formula, summed over the forms $G_z$, that belongs to $\zeta$ and $c$, the sum over the $\theta$-invariant quasi-automorphic characters of the spherical Hecke algebra outside $S$ that represent $c$ \cite[Section~3.2]{GST26}. On the right $f^H$ is a transfer of $f$ to the twisted endoscopic group $H$, and $S^H_{\zeta,c}$ is the part of the stable discrete part of the trace formula of $H$ that belongs to the infinitesimal characters and families of $H$ with image $(\zeta,c)$.

Let $\Pi$ be an isobaric sum of degree $8$. We say that a family $c$ as above \emph{lies over the family of $\Pi$} if its image in $\GL_8(\C)$ under $\mathrm{Std}_8$ is the family of $\Pi$, that is, the family of its Satake classes $c(\Pi_v)$. In \cref{sec:exclusion,ss:cyclic-cubic}, $\Pi$ is the adjoint lift $\Ad\tau$ of a cuspidal automorphic representation $\tau$ of $\GL_3(\A)$, and in \cref{sec:reducible} it is the lift of a discrete automorphic representation of $G_2(\A)$.

\needspace{4\baselineskip}
\begin{lemma}[{\cite[Lemma~18.1]{Tak26a}}, second assertion]\label{lem:compact-forms}
Let $\tau$ be a cuspidal automorphic representation of $\GL_3(\A)$, let $\zeta$ be a $\theta$-invariant infinitesimal character at infinity, let $c$ lie over the family of $\Pi=\Ad\tau$, and let $G_z$ be compact at a real place $v_0$. No automorphic representation of $G_z(\A)$ contributes to $I_{\zeta,c}$.
\end{lemma}

\begin{proof}
This is the second assertion of \cite[Lemma~18.1]{Tak26a}, since a form $G_z$ that is not split is compact at a real place \cite[Lemma~2.15 and Section~3]{GST26}; we give the proof in our notation. The form $N_z$ is anisotropic over $F$, so $G_z$ has no proper parabolic subgroup over $F$ and only discrete automorphic representations $\Sigma$ of $G_z(\A)$ occur. Such a $\Sigma$ has a lift to $\GL_8$ with the same infinitesimal characters at the real places \cite[Proposition~3.9]{GST26}, and this lift is $\Ad\tau$ by strong multiplicity one. A twist of $\tau$ by a power of $|\det|$ does not change $\Ad\tau$, so we may take $\tau$ unitary, and by \cref{lem:adjoint-type}(a) there is no such $\Sigma$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:corrections}
Let $\Pi$ be an isobaric sum of degree $8$ of which the trivial representation of $\GL_1(\A)$ is not a summand, and let $c$ lie over the family of $\Pi$. Then the term $S^{\SO_4}_{\zeta,c}$ vanishes, and
\[
S^{G_2}_{\zeta,c}=\sum_\sigma m(\sigma)\,\tr\sigma_S ,
\]
the sum over the discrete automorphic representations $\sigma$ of $G_2(\A)$ that are unramified outside $S$ and whose family and infinitesimal character have the images $c$ and $\zeta$, with their multiplicities $m(\sigma)$; here $\sigma_S=\otimes_{v\in S}\sigma_v$.
\end{lemma}

\begin{proof}
The stable discrete part of $G_2$ is its discrete part minus terms attached to its elliptic endoscopic groups $\SO_4$ and $\PGL_3$, and the discrete part contains, besides the trace on the discrete spectrum, terms from the Levi subgroups $\GL_2$ and from the maximal torus. The same holds for $\SO_4$ with its Levi subgroups, and the stable discrete part of $\SO_4$ is its discrete part minus terms attached to its own elliptic endoscopic groups, the tori $T_E\times T_E$, where $T_E$ is the torus of the elements of norm one of a quadratic extension $E$ of $F$ \cite[Section~3.1.3]{GST26}. Every family in the support of one of these terms is the family of an automorphic representation of a Levi subgroup of $G_2$, of $\SO_4$ or of $\PGL_3$, the groups $\SO_4$ and $\PGL_3$ included, or of a character of one of these tori. The dual groups of all of these lie in $G_2(\C)$, the $L$-group of $T_E\times T_E$ maps to $\SO_4(\C)$, and the embedding of the dual group of the twisted endoscopic group $\SO_4$ in $\Spin_8(\C)$ factors through $G_2(\C)$ \cite[Section~3.1]{GST26}, which fixes a non-zero vector of $\C^8$. In each case the image of the family in $\GL_8$ is the family of an isobaric representation of which the trivial representation is a summand. For $\SO_4$ and for a torus $T_E\times T_E$ it is $1\isosum\Pi_7$, where $\Pi_7$ is the isobaric automorphic representation of $\GL_7(\A)$ of \cref{lem:GL7-transfers} (for $\SO_4$ see also the proof of \cite[Proposition~6.2]{Tak26a}). For $\PGL_3$ it is the sum of two copies of the trivial representation, of the automorphic representation of $\GL_3(\A)$ in question and of its contragredient, and for the Levi subgroups it is obtained from these by replacing the representations of the groups $\GL_2$ and $\GL_3$ by isobaric sums. By strong multiplicity one, none of these families has the image of $c$ in $\GL_8$, which is the family of $\Pi$. So $S^{\SO_4}_{\zeta,c}=0$, and of $S^{G_2}_{\zeta,c}$ there remains the trace on the discrete spectrum of $G_2$ at $\zeta$ and $c$.
\end{proof}

Let $\Pi=\Ad\tau$. The trivial representation is not a summand of it, by \eqref{eq:no-trivial} below, so by the two lemmas the stable identity \eqref{eq:stable-identity} becomes
\begin{equation}\label{eq:three-terms}
I_{\zeta,c}(f)=S^{G_2}_{\zeta,c}(f^{G_2})+S^{\SL_3}_{\zeta,c}(f^{\SL_3}),
\end{equation}
where only the split form of $\PGSO_8$ contributes on the left, and the first term on the right is a sum of characters with non-negative integral coefficients. \Cref{thm:exclusion} follows once this term is known to vanish, as a distribution on $\prod_{v\in S}G_2(F_v)$, for all $\zeta$, all $c$ over the family of $\Ad\tau$ and, for each finite set of places, some $S$ that contains it. Indeed, by \cref{lem:corrections}, a discrete automorphic representation $\sigma$ of $G_2(\A)$ with lift $\Ad\tau$ contributes $m(\sigma)\tr\sigma_S$, with $m(\sigma)>0$, to the term at the images $\zeta$ and $c$ of its infinitesimal character and of its family, for every $S$ outside which it is unramified. This term is not zero, as we now show. A \emph{Hecke type} at $S$ is, as in \cite[Definition~1.10]{GST26}, a choice of a compact open subgroup at each finite place of $S$ and of a finite set of types of the maximal compact subgroup at each archimedean place. A representation of the product over $v\in S$ is \emph{detected} at this Hecke type if its components at the finite places have non-zero vectors fixed by these subgroups and each of its archimedean components contains one of these types. Choose a test function $h$ of finite Hecke type on $\prod_{v\in S}G_2(F_v)$ with $\sigma_S(h)\ne0$. Such functions act by finite-rank operators by admissibility, and at fixed $\zeta$ only finitely many summands are detected at this Hecke type \cite[Lemma~4.1]{Art88}. Put
$h^*(g)=\overline{h(g^{-1})}$. The representations in the sum of \cref{lem:corrections} are unitary, so at $h^**h$ each of
their traces is $\tr\sigma'_S(h)^*\sigma'_S(h)\ge0$, and that of $\sigma_S$ is positive.

\section{Adjoint lifts from \texorpdfstring{$\GL_3$}{GL₃} are not lifts from \texorpdfstring{$G_2$}{G₂}}\label{sec:exclusion}

This section and the next prove that no lift is the adjoint lift $\Ad\tau$ of a cuspidal automorphic representation $\tau$ of $\GL_3(\A)$, which is \cref{thm:exclusion}. With \cref{thm:descent} this excludes a cuspidal lift (\cref{cor:noncuspidal-eight}), and \cref{sec:reducible} uses it for the lifts that are not cuspidal.

Let $\tau$ be a cuspidal automorphic representation of $\GL_3(\A)$. Twisting $\tau$ by a power of $|\det|$, we may take it unitary without changing its adjoint, and by \cite[Corollary~3.11]{GST26} all the exponents of $\Pi=\Ad\tau$ vanish. Since $L^S(s,\tau\times\tau^\vee)=\zeta_F^S(s)L^S(s,\Pi)$ has a simple pole at $s=1$, the function $L^S(s,\Pi)$ is finite there. Its pole order is the multiplicity of the trivial summand by \cref{lem:pole-order}(a), so
\begin{equation}\label{eq:no-trivial}
\text{the trivial representation of $\GL_1(\A)$ is not a summand of $\Ad\tau$.}
\end{equation}
A character $\omega$ is a summand of $\Ad\tau$ exactly when $\omega\ne1$ and $\tau\otimes\omega\cong\tau$, and then with multiplicity one. Indeed, either condition makes $\omega$ unitary: the summands of $\Pi$ are unitary, and $\tau\otimes\omega\cong\tau$ gives $\omega^3=1$ on central characters. For a unitary $\omega$, and $S$ containing also the places where $\omega$ ramifies, the class $c(\tau_v)\otimes c(\tau_v)^{-1}$ has the eigenvalues of $1\oplus\Ad(c(\tau_v))$ for $v\notin S$, so that
\[
L^S\bigl(s,\tau\times(\tau\otimes\omega)^\vee\bigr)=L^S(s,\omega^{-1})\,L^S(s,\Pi\otimes\omega^{-1}).
\]
If $\omega\ne1$, then by \cref{lem:pole-order}(a) the first factor on the right is holomorphic and non-zero at $s=1$, and the pole order of the second is the multiplicity of $\omega$ in $\Pi$. The left side has a simple pole at $s=1$ if $\tau\otimes\omega\cong\tau$, and is finite there otherwise \cite[Proposition~(3.6)]{JS81}. With \eqref{eq:no-trivial} this gives the assertion. Such a character is cubic, and $\tau$ is then induced from a Hecke character of the cyclic cubic extension of $F$ attached to $\omega$ \cite[Section~2.7]{Hen12}. So there are two cases. If no character is a summand of $\Ad\tau$, the statement is a theorem of Takanashi, which we quote as \cref{thm:takanashi}; \cref{ss:noncyclic} checks its hypotheses. If a character is a summand of $\Ad\tau$, then $\tau$ is induced from a cyclic cubic extension, and \cref{ss:cyclic-cubic} gives the proof, on the lines of \cite[Sections~16 to~19]{Tak26a}.

Both cases rest on the identity \eqref{eq:three-terms} of \cref{ss:identity}. It has a twisted term for $\PGSO_8$ on the left and, on the right, a term of $G_2$, which is a sum of characters with non-negative integral coefficients, and a term of $\SL_3$. The claim is that the term of $G_2$ vanishes. In Takanashi's proof the twisted Whittaker functionals of \cite[Section~16]{Tak26a} are applied to \eqref{eq:three-terms}: the left side is at most the integer $m_\Pi$ of \cite[Proposition~18.3]{Tak26a}, the term of $\SL_3$ is at least $m_\Pi$ \cite[Lemmas~5.6 and~18.4]{Tak26a}, and the term of $G_2$ is not negative, so it is zero. Here $m_\Pi$ is the multiplicity attached to $\Pi$ in Arthur's multiplicity formula for $\SO_8$; it is $2$ if every summand of $\Pi$ has even degree and $1$ otherwise \cite[proof of Proposition~18.3]{Tak26a}. Let $\Sigma$ be a discrete automorphic representation of the split group $\PGSO_8(\A)$ that contributes to the twisted trace at the family of an adjoint lift $\Pi$ with no character as a summand, and is generic at every place of $S$. The operator by which $\theta$ acts on the multiplicity space $\mathrm{Hom}(\Sigma,L^2_{\mathrm{disc}})$ is normalized by Whittaker functionals at the places of $S$ and by spherical vectors elsewhere, and \cite[Proposition~18.3]{Tak26a} bounds the absolute value of its trace: summed over all such $\Sigma$, it is at most $m_\Pi$. The argument of \cref{ss:cyclic-cubic} has the same form, with a different bound on the left and a different treatment of $\SL_3$.

\subsection{Statements of Takanashi that we quote}\label{ss:quoted}
We state the two results of \cite{Tak26a} that the proofs below apply, and the terms they need. Let $v$ be a place of $F$.

\emph{Local parameters and stable characters.} A \emph{local parameter} of a split group $H$ over $F_v$ is an $L$-parameter in the usual sense. The local parameter of an irreducible representation of $\GL_n(F_v)$ is the one given by the local Langlands correspondence. For $G_2(F_v)$ and $\SL_3(F_v)$ we use the local parameters and their packets as in \cite[Section~14.2]{Tak26a}. These objects are local. They do not use \cite{gln}, and they are not the parameters of \cite[\texttt{Param.Bijection}]{gln}. For a local parameter $\phi$ of $G_2(F_v)$ or of $\SL_3(F_v)$ we write $\Theta_\phi$ for the \emph{stable character} attached to $\phi$ in \cite[Section~14.2]{Tak26a}: the stable character of the packet of $\phi$ if $\phi$ is tempered, and the character of a full standard module otherwise \cite[(14.1)]{Tak26a}.

\emph{Transfers.} Let $H$ be $G_2$ or $\SL_3$. A function $f_v$ on the twisted space $\PGSO_8(F_v)\theta$ of the split form has a transfer $f_v^H$ to $H(F_v)$, determined up to functions whose stable orbital integrals vanish; at a real place $f_v$ is extended by zero to the other components of the $K$-space. The \emph{transfer} of a stable distribution $\Theta$ on $H(F_v)$ is the distribution $f_v\mapsto\Theta(f_v^H)$ on this twisted space. We use the same word for stable distributions on $\prod_{v\in S}H(F_v)$ and functions $f=\otimes_{v\in S}f_v$. So \eqref{eq:three-terms}, for functions on the split form, says that $I_{\zeta,c}$ is the sum of the transfers of $S^{G_2}_{\zeta,c}$ and of $S^{\SL_3}_{\zeta,c}$.

\emph{Standard parameters.} For a $\theta$-invariant Langlands datum of $\PGSO_8(F_v)$, the standard module extends to the group generated by $\PGSO_8(F_v)$ and $\theta$, and the twisted character of the extension is a \emph{twisted standard character}. After one extension is chosen for each such datum, up to isomorphism, the resulting twisted standard characters form a basis of the finite combinations of twisted characters of $\theta$-invariant irreducible representations \cite[Section~19, before Proposition~19.2]{Tak26a}. A twisted standard character has a \emph{standard parameter}, of dimension $8$, in the sense of \cite[Lemma~13.1 and Proposition~19.2]{Tak26a}: the local parameter of the inducing representation of the Levi subgroup, composed with the embedding of the dual Levi subgroup in $\Spin_8(\C)$ and with $\mathrm{Std}_8$. A tempered $\theta$-invariant irreducible representation is its own standard module, so its twisted character is a twisted standard character up to a cube root of unity. We say that a finite combination of twisted characters \emph{involves} a standard parameter if a twisted standard character with this standard parameter has a non-zero coefficient in it. For the product over $v\in S$ we take products of twisted standard characters, which have tuples of standard parameters, and a combination involves a standard parameter at $v$ if it involves a tuple with this entry at $v$.

\needspace{4\baselineskip}
\begin{proposition}[Takanashi {\cite[Proposition~19.2]{Tak26a}}]\label{lem:disjoint}
\begin{enumerate}
\item Let $\phi$ be a local parameter of $G_2(F_v)$. The transfer of $\Theta_\phi$ is not zero, and the only standard parameter that it involves is $1\oplus(\std\circ\phi)$, which determines $\phi$.
\item The products over $v\in S$ of the stable characters of the groups $G_2(F_v)$ have non-zero transfers. The transfers of distinct products involve disjoint sets of tuples of standard parameters, and every entry of such a tuple fixes a non-zero vector. In particular these transfers are linearly independent.
\end{enumerate}
\end{proposition}

Part (a) is the first two assertions of \cite[Proposition~19.2]{Tak26a}; the transfers are given there by the twisted character identity \cite[Theorem~31.1(2)]{Tak26b}, with \cite[Lemma~12.1]{Tak26b} for the induced characters of \cite[(14.1)]{Tak26a}. Part (b) follows from (a), since the products of twisted standard characters with different tuples of standard parameters are linearly independent.

The case without a cubic self-twist is the theorem cited after \cref{thm:exclusion}; we state it in the notation of \cref{ss:identity}.

\needspace{4\baselineskip}
\begin{theorem}[Takanashi {\cite[Section~19 and Theorem~19.1]{Tak26a}}]\label{thm:takanashi}
Let $\tau$ be a unitary cuspidal automorphic representation of $\GL_3(\A)$, and let $\Pi=\Ad\tau$ be its lift \cite[Corollary~3.11]{GST26}. Suppose that
\begin{enumerate}
\item $\Pi=\isosum_i\Pi_i$, where the $\Pi_i$ are pairwise distinct cuspidal automorphic representations of groups $\GL_{n_i}(\A)$ of orthogonal type and the product of their central characters is trivial;
\item no $\Pi_i$ is a character;
\item the family of $\Pi$ is the image under $\mathrm{Std}_8$ of a family $c$ of $\theta$-invariant semisimple classes of $\Spin_8(\C)$.
\end{enumerate}
Then the sum of the terms $S^{G_2}_{\zeta,c}$ of \eqref{eq:stable-identity}, over all $\theta$-invariant infinitesimal characters $\zeta$ and all families $c$ as in \textup{(c)}, vanishes.
\end{theorem}

Takanashi calls a sum as in (a) a generic elliptic standard parameter \cite[Section~4]{Tak26a}. The set $S$ in the theorem is that of \cite[Section~17]{Tak26a}, a finite set of places containing the archimedean places and those where the data are ramified; we apply the theorem to the sets $S$ as in \cref{ss:identity} that also contain the places where $\tau$ ramifies. The vanishing is that of the stable distribution on $\prod_{v\in S}G_2(F_v)$, not only of its values at transfers \cite[proof of Theorem~19.1, with Lemma~17.1 and Proposition~19.2]{Tak26a}.

\subsection{The case without a cubic self-twist}\label{ss:noncyclic}
Suppose that $\tau\otimes\omega\not\cong\tau$ for every non-trivial character $\omega$. We check the hypotheses of \cref{thm:takanashi}; the representation $\tau$ is unitary. No character is a summand of $\Ad\tau$, by the criterion at the head of this section, which is hypothesis (b). Hence, by \cref{lem:adjoint-type}(b), $\Pi=\Ad\tau$ is an isobaric sum of pairwise distinct self-dual cuspidal representations of orthogonal type, and the product of their central characters is trivial. This is hypothesis (a). At each unramified place, if $a_1,a_2,a_3$ are the eigenvalues of $c(\tau_v)$, the image of $\operatorname{diag}(a_1/a_2,a_2/a_3,a_3/a_1)$ under $\SL_3(\C)\subset G_2(\C)\xrightarrow{\varsigma}\Spin_8(\C)$ is fixed by triality, and its image under $\mathrm{Std}_8$ is $\Ad(c(\tau_v))$. This is hypothesis (c). Thus \cref{thm:takanashi} applies: for every $S$ as in \cref{ss:identity} that contains the places where $\tau$ ramifies, the sum of the $S^{G_2}_{\zeta,c}$ over all $\zeta$ and all $c$ over the family of $\Pi$ vanishes. By \cref{lem:corrections} this sum is $\sum_\sigma m(\sigma)\tr\sigma_S$, over the discrete automorphic representations $\sigma$ of $G_2(\A)$ unramified outside $S$ whose family lies over that of $\Pi$, with $m(\sigma)\ge0$, and every $m(\sigma)$ vanishes by the positivity argument after \eqref{eq:three-terms}. By the remark there, this gives \cref{thm:exclusion} for $\tau$.

\section{Adjoint lifts with a cubic self-twist}\label{ss:cyclic-cubic}
In this section $\tau$ is as in \cref{sec:exclusion}, and a character is a summand of $\Ad\tau$. We fix $\zeta$ and a family $c$ over the family of $\Pi=\Ad\tau$ and, for a set $S$ chosen below, we write $I=I_{\zeta,c}$, $Z=S^{G_2}_{\zeta,c}$ and $Y=S^{\SL_3}_{\zeta,c}$, so that \eqref{eq:three-terms} reads $I(f)=Z(f^{G_2})+Y(f^{\SL_3})$. The aim is to show that $Z=0$. As $S$ will contain any given finite set of places, this gives \cref{thm:exclusion} for $\tau$, by the remark after \eqref{eq:three-terms}.

\subsection*{The representation \texorpdfstring{$\tau$}{τ} and the set \texorpdfstring{$S$}{S}}
By \cref{sec:exclusion}, $\tau$ is of the following form. Let $E$ be a cyclic cubic extension of $F$ with Galois group generated by $\delta$, let $\omega$ be a character of $F^\times\backslash\A^\times$ with kernel the norms from $E$, and let $\lambda$ be a unitary Hecke character of $E$ with $\lambda^\delta\ne\lambda$. Let $\tau$ be the cuspidal representation of $\GL_3(\A)$ induced from $\lambda$ \cite[Chapter~3]{AC89}. Put $\mu=\lambda^\delta/\lambda$ and let $\mathrm{AI}(\mu)$ be the automorphic representation of $\GL_3(\A)$ induced from $\mu$. Then \cite[(8.1)]{Gan26}
\[
\Pi=\Ad\tau=\omega\isosum\omega^{-1}\isosum\mathrm{AI}(\mu)\isosum\mathrm{AI}(\mu)^\vee .
\]
There are two cases.
\begin{enumerate}
\item[(a)] $\mu^\delta\ne\mu$. Then $\mathrm{AI}(\mu)$ is cuspidal. Its determinant is the restriction of $\mu$ to $\A^\times$, which is trivial.
\item[(b)] $\mu^\delta=\mu$. Then $\mu=\epsilon\circ N_{E/F}$ for a character $\epsilon$ of $F^\times\backslash\A^\times$. It is cubic, because $\epsilon(\beta)^3=\mu(\beta)=1$ for $\beta\in\A^\times$, the restriction of $\mu$ to $\A^\times$ being trivial as in (a). So $\mathrm{AI}(\mu)=\epsilon\isosum\epsilon\omega\isosum\epsilon\omega^2$. The summands of $\Pi$ are the eight non-trivial elements of the group $X$ of order $9$ generated by $\omega$ and $\epsilon$.
\end{enumerate}
Induction from $E$ is compatible with local induction at every place \cite[Sections~1.14 and~3.7]{Hen12}. So $\Pi_v$ is tempered at every $v$, and its local parameter is the adjoint of the local parameter of $\tau_v$. The local parameter of $\tau_v$ is irreducible or a sum of three characters, and its adjoint fixes a non-zero vector exactly in the second case. This is the case at every archimedean place and at every place that splits in $E$. If $\tau'$ is a cuspidal representation of $\GL_3(\A)$ with $\Ad\tau'=\Pi$, then $\tau'\otimes\omega\cong\tau'$, so $\tau'$ is also induced from $E$ and the same holds for it.

The cases (a) and (b) decide which Levi subgroups contribute to $I$ and which tori contribute to $Y$. The end of the proof follows a second division:
\begin{enumerate}
\item[(i)] the local parameter of $\tau_v$ is irreducible at some place $v$;
\item[(ii)] the local parameter of $\tau_v$ is a sum of three characters at every place.
\end{enumerate}
If (ii) holds for $\tau$, it holds for every $\tau'$ as above, the adjoint of the local parameter of $\tau'_v$ being the local parameter of $\Pi_v$ also.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:twist-classes}
Up to twists by characters of $F^\times\backslash\A^\times$ there are finitely many cuspidal automorphic representations $\tau'$ of $\GL_3(\A)$ with $\Ad\tau'=\Pi$.
\end{lemma}

\begin{proof}
Such a $\tau'$ is induced from a character $\lambda'$ of $E$, and $\Ad\tau'=\omega\isosum\omega^{-1}\isosum\mathrm{AI}(\mu')\isosum\mathrm{AI}(\mu')^\vee$ with $\mu'=\lambda'^\delta/\lambda'$. By strong multiplicity one, $\mathrm{AI}(\mu')$ is $\mathrm{AI}(\mu)$ or $\mathrm{AI}(\mu)^\vee$. The base change of $\mathrm{AI}(\mu')$ to $E$ is the sum of the three conjugates of $\mu'$, so $\mu'$ is one of the at most six characters conjugate to $\mu$ or to $\mu^{-1}$. If two characters $\lambda_1$ and $\lambda_2$ of $E$ give the same $\mu'$, then $\lambda_2/\lambda_1$ is invariant under $\delta$. Since $E$ is cyclic over $F$, the elements of norm $1$ in the idele class group of $E$ are the quotients $\beta^\delta/\beta$, so $\lambda_2/\lambda_1=\nu\circ N_{E/F}$ for a character $\nu$ of $F^\times\backslash\A^\times$, and the induced representations differ by the twist by $\nu$.
\end{proof}

We now choose $S$, once. It is a set as in \cref{ss:identity} that contains a given finite set of places and also
\begin{itemize}
\item for each cyclic cubic extension $E'$ of $F$ whose two cubic characters are summands of $\Pi$, a finite place that is inert and unramified in $E'$, which exists since $E'$ is cyclic over $F$; these fields are $E$ alone in case (a), and in case (b) the four fields attached to the subgroups of order $3$ of $X$;
\item in case (i), a place $v$ at which the local parameter of $\tau_v$ is irreducible.
\end{itemize}
The inert places serve in \cref{lem:average}, where they remove from $Y$ the terms of the tori of $\SL_3$, and the place of case (i) serves in the conclusion. The identity \eqref{eq:three-terms} holds for every $S$ as in \cref{ss:identity}, so nothing is lost by this choice.

\subsection*{The plan}
We fix a pinning of $\PGSO_8$ preserved by $\theta$; it gives Whittaker data for $\PGSO_8$, $G_2$ and $\SL_3$ at every place. Let $w$ be the product over $v\in S$ of the twisted Whittaker functionals of \cite[Definition~16.2]{Tak26a}. It is a linear form on the finite combinations of twisted characters of irreducible representations of $\prod_{v\in S}\PGSO_8(F_v)$ preserved by $\theta$: its value on the twisted character of an extension $\tilde\pi$ of such a representation $\pi$ to the twisted space is the trace of the map that $\tilde\pi(\theta)$ induces on the space of Whittaker functionals of $\pi$, which has dimension at most $1$. It takes the value $1$ on the transfer of a product of stable characters of local parameters of $G_2$ or of $\SL_3$ whose packets have generic members \cite[Proposition~16.3]{Tak26a}; this holds at every place, and at the finite places it rests on a theorem of Varma \cite{Var17}. \Cref{lem:levi-bound} shows that $I$ is such a finite combination, and $w(I)$ is the value of $w$ on it.

The end of the proof is the comparison outlined in the introduction. When the local parameter of $\tau_v$ is a sum of three characters at every place, the number $\gamma\ge0$ there comes from the non-negative coefficients of $Y$ on products of stable characters of packets (\cref{lem:average}), and the bound $|w(I)|<1$ is \cref{lem:levi-bound}. When the local parameter of $\tau_v$ is irreducible at some place $v$, the terms of $I$ and the transfer of $Y$ involve no standard parameter that fixes a non-zero vector at $v$, and $Z=0$ follows without the bound.

\subsection*{The twisted side}
The outcome of the next two paragraphs is that the terms of $I$ come from the Levi subgroups of type $A_2$ in case (a) and from the maximal torus in case (b).

No discrete automorphic representation of the split group $\PGSO_8$ contributes to $I$. Indeed its restriction to $\SO_8$ contains a discrete automorphic representation \cite[proof of Proposition~3.9]{GST26}, whose Arthur parameter $\isosum_i\pi_i[d_i]$ has self-dual cuspidal $\pi_i$ \cite[Theorem~1.5.2 and Corollary~3.4.3]{Art13}. Its family in $\GL_8$ is that of $\Pi$, whose exponents vanish, so every $d_i$ is $1$ and $\isosum_i\pi_i=\Pi$ by strong multiplicity one. But $\omega$ is not self-dual.

The remaining terms of the discrete part \cite[Section~3.1, (3.1.1) and pp.~125--127]{Art13}, written out for $\PGSO_8$ with triality in \cite[Section~25]{Tak26b}, are indexed by three things. The first is a proper Levi subgroup $M$ whose class is preserved by $\theta$; we write $W(M)$ for the normalizer of $M$ in the Weyl group $W$ of $D_4$ modulo the Weyl group of $M$, and $\mathfrak{a}_M$ for the Lie algebra of the split center of $M$. The second is a discrete automorphic representation of $M(\A)$ that is trivial on $A_{M,\infty}$, the split central subgroup of \cite[VI.1.3]{MW16}: the identity component of the group of real points of the largest $\Q$-split torus in the center of the restriction of scalars of $M$ from $F$ to $\Q$. The third is an element of the twisted Weyl set, the set of elements of $W\theta$ that normalize $M$, modulo the Weyl group of $M$, which is $W(M)\theta_M$ for any one of its elements $\theta_M$; we write its elements $r\theta$ with $r\in W$, and we need one that fixes the representation and is \emph{regular}, that is, has no non-zero fixed vector on $\mathfrak{a}_M$. Write $G=\PGSO_8$ and let $P$ be a parabolic subgroup with Levi subgroup $M$. Such a term is
\[
|W(M)|^{-1}\,|\det(1-r\theta)_{\mathfrak a_M}|^{-1}\,\tr\Bigl(\int_{G(\A)}f(x\theta)\,I_P(\sigma)(x)\,dx\circ A\Bigr),
\]
where $I_P(\sigma)$ is the representation of $G(\A)$ induced from the representation $\sigma$ of $M(\A)$, and $A$ is the composite of the translation by a representative of $r\theta$ with the global intertwining operator at $0$; $A$ is unitary and $A\,I_P(\sigma)(x)=I_P(\sigma)(\theta(x))\,A$ \cite[Section~3.1, pp.~124--127]{Art13}. The class of $M$ has $|W_0^G|/(|W(M)|\,|W_0^M|)$ members containing $T_0$, giving equal terms, so that Arthur's weight $|W_0^M|/|W_0^G|$, for the Weyl groups of $M$ and of $D_4$, becomes the factor $|W(M)|^{-1}$; and $\mathfrak a_M^G=\mathfrak a_M$, since $\PGSO_8$ is semisimple. In $D_4$ the Levi subgroups of semisimple type $A_3$ form three classes permuted by $\theta$, and so do those of type $A_1\times A_1$. The classes preserved by $\theta$ are those of the maximal torus $T_0$ and of the Levi subgroups of types $A_1$, $A_1^3$ and $A_2$. Let $e_1,\dots,e_4$ be the weights of $\mathrm{Std}_8$, up to sign. For type $A_1^3$ the representation $\mathrm{Std}_8$ restricts to the dual Levi subgroup as $\rho_1\oplus\rho_1^\vee\oplus(\rho_2\otimes\rho_3^\vee)$, where the $\rho_i$ have dimension $2$ and the same determinant. A discrete automorphic representation of $\GL_2(\A)$ is cuspidal or a character composed with the determinant, and the tensor product of two cuspidal representations of $\GL_2(\A)$ is an isobaric sum \cite[Theorem~M]{Ram00}, so the family of such a term in $\GL_8$ is that of an isobaric sum with a cuspidal summand of degree $2$ or with two exponents that differ by $1$. The same holds for type $A_1$. Neither occurs in $\Pi$. For type $A_2$ the restriction is $B\oplus B^\vee\oplus t\oplus t^{-1}$ with $B$ of dimension $3$, and a discrete automorphic representation of $\GL_3(\A)$ is cuspidal or a character composed with the determinant \cite{MW89}. So by strong multiplicity one only $A_2$ occurs in case (a) and only $T_0$ in case (b).

\needspace{4\baselineskip}
\begin{lemma}\label{lem:levi-bound}
The term $I$ is a finite combination of products over $v\in S$ of twisted standard characters, and at each $v\in S$ the standard parameter of each of them is the local parameter of $\Pi_v$. Moreover $|w(I)|<1$: one has $|w(I)|\le2/3$ in case \textup{(a)} and $|w(I)|\le2/9$ in case \textup{(b)}.
\end{lemma}

\begin{proof}
The counts below show that the terms above are finite in number: at most four in case (a) and at most $384$ in case (b). Fix one of them, with $M$, $\sigma$, $r\theta$ and $A$ as above. The representation $\sigma$ is tempered at every place, and by the restrictions of $\mathrm{Std}_8$ given above its local parameter at $v$, composed with the embedding of the dual Levi subgroup and with $\mathrm{Std}_8$, is the local parameter of $\Pi_v$. The Levi subgroup of type $A_2$ is isomorphic to $\GL_3\times\mathbb{G}_m$, and $T_0$ is a torus, so $\sigma$ occurs with multiplicity one in the discrete spectrum of $M$, and the term is the trace on $I_P(\sigma)$ displayed above. Outside $S$ the test function is the unit of the spherical Hecke algebra of the twisted space, and $\theta$ preserves the hyperspecial subgroups there, so $A$ preserves the space of vectors that they fix. This space is $0$ unless $\sigma$ is unramified outside $S$, and is then identified with $V=\bigotimes_{v\in S}I_P(\sigma_v)$; so the term is its coefficient times $\tr\bigl(V(f^\flat_S)\,A_V\bigr)$, where $f^\flat_S(x)=f_S(x\theta)$ and $A_V$ is the restriction of $A$. The representation $V$ of $\prod_{v\in S}G(F_v)$ is unitary and of finite length, so it is a finite direct sum of irreducible tempered representations, and $A_V$ carries the $\pi$-isotypic component $V_\pi\simeq\pi\otimes\mathrm{Hom}(\pi,V)$ onto the $\pi\circ\theta^{-1}$-isotypic one. Only the $\pi$ with $\pi\circ\theta^{-1}\simeq\pi$ contribute to the trace, and for each of them, choosing an extension $\tilde\pi$ of $\pi$ to the twisted space, Schur's lemma gives $A_V=\tilde\pi(\theta)\otimes B_\pi$ on $V_\pi$ for an operator $B_\pi$ on $\mathrm{Hom}(\pi,V)$. So the term is its coefficient times $\sum_\pi\tr(B_\pi)\,\tr\bigl(\pi(f^\flat_S)\tilde\pi(\theta)\bigr)$: a finite combination of twisted characters of tempered constituents of $V$, with the extensions chosen as in the definition of twisted standard characters, another choice multiplying $B_\pi$ by a cube root of unity. A tempered irreducible representation is its own standard module, so these are twisted standard characters, products over $v\in S$ of local ones. At each $v\in S$ all of them have the local parameter of $\Pi_v$ as standard parameter. Indeed, induce in stages from a discrete series representation modulo the center $\sigma_1$ of a Levi subgroup $M_1$ of $M$; each of these constituents has the pair $(M_1,\sigma_1)$ up to Weyl conjugacy \cite[Section~3.5, after (3.5.4)]{Art13}, and we compute its standard parameter from this pair, as for the triplets of \cite[Lemma~13.1]{Tak26a}, with $M$ and $T_0$ as the representatives of their classes. In case (b), $M=M_1=T_0$. In case (a), $M\simeq\GL_3\times\mathbb{G}_m$, the $\mathbb{G}_m$ having cocharacter $\tfrac12(e_1+e_2+e_3+e_4)$, and the component at $v$ of the $\GL_3$-factor is that of $\mathrm{AI}(\mu)$ or of its contragredient, whose local parameter is a sum of three unitary characters if $v$ splits in $E$, and otherwise is induced from a unitary character of $W_{E_v}$, where $E_v=E\otimes_FF_v$ is a field \cite[Sections~1.14 and~3.7]{Hen12}. In the latter case the three conjugates of the character are distinct, giving an irreducible induction, or the character extends across the cyclic quotient of order three, giving a sum of three characters. Thus $M_1=M$, or $M_1=T_0$ and $\sigma_1$ is a unitary character. As the local Langlands correspondences for general linear groups and for tori are compatible with normalized induction, the parameter of $\sigma_1$, composed with the embedding of the dual Levi subgroup of $M_1$ in that of $M$, is that of the representation of $M(F_v)$, and its composite with $\mathrm{Std}_8$ is the local parameter of $\Pi_v$. This does not depend on $\sigma_1$ in its Weyl orbit. For $T_0$ the correspondence, given by local class field theory, commutes with every automorphism of the cocharacter lattice. For $M$, an even signed permutation of $e_1,\dots,e_4$ that preserves the roots of $M$ permutes $e_1,e_2,e_3$ with one sign, which is also that of $e_4$, so modulo the Weyl group of $M$ it is $\pm1$; and $-1$ replaces the parameter $(\rho,\nu)$ of $\GL_3(\C)\times\C^\times$ by $(\rho^\vee,\nu^{-1})$, whose composite with $\mathrm{Std}_8$ is again $\rho\oplus\rho^\vee\oplus\kappa\oplus\kappa^{-1}$, $\kappa=\nu^2/\det\rho$. This is the first assertion, and $w(I)$ is the sum of the values of $w$ on the terms.

Consider one of the terms, with $V$ and $A_V$ as above; if $\sigma$ is ramified outside $S$ it is $0$. We bound it as \cite[Proposition~18.3]{Tak26a} bounds the term of a discrete automorphic representation, with the operators normalized on Whittaker functionals. The generic character of the unipotent radical of the Borel subgroup given by the pinning is preserved by $\theta$. At $v\in S$ the representation $\sigma_v$ is tempered and generic, so $I_P(\sigma_v)$ has a Whittaker functional, unique up to a scalar, by Rodier's heredity \cite{Rod73} and its archimedean analogue \cite[Theorem~40]{Wal17}. As $V$ is a direct sum of irreducible representations, its Whittaker functional $\lambda$ is carried by one irreducible constituent $\pi^0$, which occurs once. The representation $\pi^0\circ\theta^{-1}$ is generic, as $\theta$ preserves the generic character, and it is a constituent of $V$, as $A_V$ carries the $\pi^0$-isotypic component onto the $\pi^0\circ\theta^{-1}$-isotypic one; so $\pi^0\circ\theta^{-1}\simeq\pi^0$, and $A_V$ preserves the copy of $\pi^0$ in $V$. Let $\tilde\pi^0(\theta)$ be the normalized action of $\theta$ on it, the extension with $\lambda\circ\tilde\pi^0(\theta)=\lambda$. By Schur's lemma $A_V=b\,\tilde\pi^0(\theta)$ there, for a scalar $b$. Both operators are unitary: $A_V$ as a restriction of $A$, and $\tilde\pi^0(\theta)$ because $\tilde\pi^0(\theta)^*\tilde\pi^0(\theta)$ commutes with $\pi^0$, hence is a positive scalar $c$, while $\tilde\pi^0(\theta)^3$ commutes with $\pi^0$ and fixes $\lambda$, hence is $1$, so that $c=1$. So $|b|=1$. The functional $w$ vanishes on the twisted characters of the other constituents, which have no Whittaker functional, and takes the value $1$ on that of $\pi^0$ with its normalized extension. So the term contributes to $w(I)$ its coefficient times $b$, a number of absolute value at most its coefficient.

In case (a), a representation of the Levi subgroup $M$ of type $A_2$ is given by $(B,t,\xi)$, where $\xi$ is the character of weight $\tfrac12(e_1+e_2+e_3+e_4)$ and $\xi^2=t\det B$. By strong multiplicity one, $B$ is $\mathrm{AI}(\mu)$ or $\mathrm{AI}(\mu)^\vee$ and $t$ is $\omega$ or $\omega^{-1}$, so $\xi^2=t$. The group $W(M)$ has order $2$. One half-spin representation restricts to the dual of $M$ as $Bt\xi^{-1}\oplus(Bt\xi^{-1})^\vee\oplus\xi\oplus\xi^{-1}$, and $\theta$ carries $\mathrm{Std}_8$ to a half-spin representation, so the two elements of the twisted Weyl set act by
\[
(B,t,\xi)\mapsto(Bt\xi^{-1},\xi^{-1},t\xi^{-1}),\qquad(B,t,\xi)\mapsto(B^\vee\xi t^{-1},\xi,\xi t^{-1}),
\]
up to the permutations of $e_1,e_2,e_3$. These permutations form the Weyl group of $M$ itself; they act on $B$ by conjugation and do not change the class of a representation. Here $\theta$ does not normalize $M$, so the twisted Weyl set is $W(M)\theta_M$ for an element $\theta_M=r_0\theta$ with $r_0$ in the Weyl group of $D_4$ carrying $\theta(M)$ to $M$. Choosing the spin labels so that $\theta^*e_1=\tfrac12(e_1+e_2+e_3+e_4)$, we may take $\theta_M=d\theta d^{-1}$ with $d=\operatorname{diag}(-1,1,1,-1)$ on the weights. The first map is then $\theta_M$, whose cube is $1$, and the second is $-\theta_M$, where $-1$ is the non-trivial element of $W(M)$ and acts by $(B,t,\xi)\mapsto(B^\vee,t^{-1},\xi^{-1})$.  A representation fixed by the second element has $\xi=t$ and $t=1$, which is impossible since $t=\omega^{\pm1}$; so the second element fixes no representation. One fixed by the first has $\xi=t^{-1}$ and $B\otimes t^{-1}\cong B$, which holds because $\mathrm{AI}(\mu)\otimes\omega\cong\mathrm{AI}(\mu)$. So at most four representations are fixed, one for each choice of $B$ and $t$, each by the first element only. That element has order $3$, since its cube is the identity on the data $(B,t,\xi)$, and it has no fixed vector on the plane $\mathfrak{a}_M$, so its eigenvalues there are the two primitive cube roots of unity and $|\det(1-r\theta)|=3$. Hence $|w(I)|\le4/(2\cdot3)$.

In case (b), a character of $T_0(\A)$ in the support is given by its components $\psi_1,\dots,\psi_4$ along $e_1,\dots,e_4$, with $\{\psi_i^{\pm1}\}$ the eight non-trivial elements of $X$, and by $\xi$ with $\xi^2=\psi_1\psi_2\psi_3\psi_4$. The family $c$ is $\theta$-invariant, so the half-spin representations have the same family as $\mathrm{Std}_8$, and the components along their weights are elements of $X$ by strong multiplicity one. So $\xi$ is cubic, and it is determined by the $\psi_i$. There are at most $4!\cdot2^4=384$ such characters. The stabilizer of one of them in the Weyl group $W=W(T_0)$ of $D_4$, of order $192$, is trivial, because the $\psi_i^{\pm1}$ are distinct. So at most one element $r\theta$ of $W\theta$ fixes it. Then $(r\theta)^3$ lies in $W$ and fixes it, so $(r\theta)^3=1$, and since $r\theta$ is regular on $\mathfrak{a}_{T_0}$, of dimension $4$, its eigenvalues are the two primitive cube roots of unity, each twice, and $\det(1-r\theta)=9$. Hence $|w(I)|\le384/(192\cdot9)$.
\end{proof}

\subsection*{The side of \texorpdfstring{$\SL_3$}{SL₃}}
We use the stable trace formula of $\SL_3$ on its own test functions \cite{Art02,Art05}, with the fundamental lemma \cite{Ngo10,Wal06}. Its stable discrete part $Y$ at $\zeta$ and $c$ is the discrete part minus the terms of the elliptic endoscopic groups, which are the tori of norm-one elements of the cyclic cubic extensions $E'$ of $F$. The terms of the discrete part from proper Levi subgroups and the residual spectrum do not occur, since their adjoint lifts to $\GL_8$ have the trivial representation as a summand \cite[Section~3.1]{GST26}, against \eqref{eq:no-trivial}. A torus that contributes at $c$ gives a representation of $\GL_3(\A)$ induced from $E'$ with adjoint lift $\Pi$ \cite[Proposition~3.6]{GST26}. It is cuspidal by \eqref{eq:no-trivial}, and the two cubic characters attached to $E'$ are summands of $\Pi$. So $E'$ is one of the fields for which $S$ contains a finite place that is inert and unramified in it.

\needspace{8\baselineskip}
\begin{lemma}\label{lem:average}
For a test function $g=\otimes_{v\in S}g_v$ on $\SL_3$, let $\bar g$ be its average over the conjugations by the elements $\operatorname{diag}(u_v,1,1)$, where $u_v$ runs over a set of representatives of $F_v^\times/F_v^{\times3}$ for each finite $v\in S$. Then $Y(g)=Y(\bar g)$, and $Y(\bar g)$ is a finite linear combination with non-negative coefficients of the values at $g$ of products over $v\in S$ of stable characters of the packets of $\SL_3(F_v)$ that are the restrictions of the $\tau'_v$, for $\tau'$ cuspidal with $\Ad\tau'=\Pi$.
\end{lemma}

\begin{proof}
Nothing is needed at the archimedean places: there $F_v^\times=F_v^{\times3}$, so $\GL_3(F_v)=F_v^\times\SL_3(F_v)$ and the restriction of $\tau'_v$ to $\SL_3(F_v)$ is irreducible, and the terms of the tori are removed at the finite places chosen above.

Conjugation by an element of $\GL_3(F_v)$ preserves the stable conjugacy classes of regular semisimple elements of $\SL_3(F_v)$, so $g$ and $\bar g$ have the same stable orbital integrals and $Y(g)=Y(\bar g)$. The average is finite. Another choice of representatives changes the terms of $\bar g$ by inner automorphisms, since $\operatorname{diag}(u^3,1,1)$ is the product of a scalar and an element of $\SL_3(F_v)$, and this changes neither orbital integrals nor traces. The average changes nothing outside $S$ or at the archimedean places, so the terms at $\zeta$ and $c$ are still those of $\bar g$.

Consider the terms of a torus $T'$ attached to $E'$, one for each of the two endoscopic data with this group, which differ by the inversion of $\delta$, and its chosen inert place $v$. The centralizer in $\GL_3(F_v)$ of a regular element of $T'(F_v)$ is $E_v'^\times$, so the conjugacy classes in its stable conjugacy class are a principal homogeneous space under $F_v^\times/N(E_v'^\times)$, a group of order $3$ on which the conjugations by $\operatorname{diag}(u,1,1)$ act through the determinant, transitively. The transfer factor for each datum is, on these three classes, a common scalar times a non-trivial character $\kappa$ of this group \cite[Section~3.4]{LS87}. So the transfer of a function to $T'(F_v)$ is, at this element and up to that scalar, its $\kappa$-orbital integral: the sum of its orbital integrals over the three classes, each multiplied by the value of $\kappa$. The three orbital integrals of $\bar g_v$ are equal, and $\kappa$ is not trivial, so the $\kappa$-orbital integral of $\bar g_v$ vanishes. So the transfer of $\bar g_v$ to $T'(F_v)$ vanishes on the regular elements, hence identically, and both terms of $T'$ vanish at $\bar g$.

So $Y(\bar g)$ is the trace of $\bar g$ on the part of the cuspidal spectrum of $\SL_3$ at $\zeta$ and $c$. Each cuspidal representation there has its local components in the restrictions of the components of a cuspidal $\tau'$ \cite[Sections~6.1 and~6.4]{Gan26}, and $\Ad\tau'=\Pi$ by the description of the Satake classes in \cite[Section~6.1]{Gan26} and by \cite[Theorem~4.4]{JS81}. The conjugations by $\operatorname{diag}(u,1,1)$ permute the constituents of the restriction of $\tau'_v$ transitively. So the average of the character of one tensor product over $S$ is the product of the sums of the characters over these packets, divided by the size of an orbit. These sums are the stable characters of \cite[Section~14.2]{Tak26a}. The multiplicities are non-negative. Twisting $\tau'$ by a character does not change the restrictions of the $\tau'_v$ to $\SL_3(F_v)$. By the finiteness of twist classes in \cref{lem:twist-classes}, independent of $\zeta$, only finitely many products of packets occur.
The constituents of these products are finite in number. Choose one $\tau'$ per twist class. Outside $S$ and the finitely many places where any of these representatives ramifies, the restriction of $\tau'_v$ is an unramified principal series of $\SL_3(F_v)$ with a line of $\SL_3(\mathcal O_v)$-fixed vectors. Thus only one constituent there can contribute for each $\tau'$, and at the remaining places the packets are finite. Hence only finitely many cuspidal representations occur, each with finite multiplicity \cite[Lemma~4.1]{Art88}, and each coefficient is finite.
\end{proof}

The transfer $f\mapsto f^{\SL_3}$ is only determined up to functions with vanishing stable orbital integrals, on which $Y$ vanishes. So in \eqref{eq:three-terms} we may use the description of $Y$ in \cref{lem:average}: the term $Y(f^{\SL_3})$ is the value at $f^{\SL_3}$ of a combination with non-negative coefficients of products of stable characters of packets. In the words of \cref{ss:quoted}, the transfer of $Y$ is a combination with non-negative coefficients of transfers of such products.

\subsection*{The term of \texorpdfstring{$G_2$}{G₂} at the places of \texorpdfstring{$S$}{S}}
An infinitesimal character of $\PGSO_8$ whose image in $\GL_8$ has a coordinate $0$ is determined by that image, since the image determines it up to sign changes of the coordinates, and with a coordinate $0$ an odd sign change has the effect of an even one. So all terms of $I$ and of $Y$ have the infinitesimal character $\zeta_0$ that is the image of the infinitesimal character of $\tau$, and this holds for every $S$ as in \cref{ss:identity}. For $\zeta\ne\zeta_0$, \eqref{eq:three-terms} says that the transfer of $Z$ vanishes, and $Z=0$ by the global vanishing theorem \cite[Theorem~2.17]{GST26}. Let $\zeta=\zeta_0$.

The term $Z$ is a sum of characters with non-negative coefficients, a priori infinite, since nothing bounds the ramification of the representations $\sigma$ of \cref{lem:corrections} at the finite places of $S$, while $I$ and the transfer of $Y$ are finite combinations (\cref{lem:levi-bound,lem:average}). We cut $Z$ into the finite pieces on which the invariants defined below are constant, and \cref{lem:GST-fixed-S} isolates each piece in \eqref{eq:three-terms}: a piece whose invariants do not occur in $I$ or in $Y$ has transfer zero, and vanishes by positivity. The lemma follows the proof of the global vanishing theorem \cite[Theorem~2.17]{GST26}, at the fixed set $S$.

The lemma concerns the following local objects of \cite{GST26}, for the split group $\PGSO_8$ with triality, its twisted space $\PGSO_8\theta$ and the trivial character; we keep the names pair, compatible family and invariant. At a real place the test functions are on all the components of the $K$-space. Let $v\in S$. A \emph{pair} at $v$ is an equivalence class $x=(\tilde L,\mathbf{L}')$, where $\tilde L$ is a Levi subspace of the twisted space over $F_v$ and $\mathbf{L}'$ is a relevant elliptic endoscopic datum of $\tilde L$, with group $L'$ \cite[Definition~1.6]{GST26}. The pairs of the whole space are those of \eqref{eq:stable-identity}, and we denote them by $G_2$, $\SO_4$ and $\SL_3$. Each pair carries auxiliary data, an extension $L'_1\to L'$ by a central torus and a character of the points of that torus \cite[Construction~1.4]{GST26}; for the three pairs of the whole space the extension is the identity. We write $\Pi(\mathbf{L}')$ for the set of the irreducible representations of $L'_1(F_v)$ on which the central torus acts by this character. A finite group $A_x$ acts on them, by the equivalences of the pair and by adjoint conjugation \cite[Definition~1.14]{GST26}. A \emph{compatible family} at $v$ is a collection $h_v=(h_{v,x})_x$, indexed by the pairs and zero at almost all of them. Its member $h_{v,x}$ is a class of test functions for $\mathbf{L}'$ modulo the functions whose strongly regular semisimple orbital integrals vanish; it is represented by a function of finite Hecke type, that is, a function invariant on both sides under a compact open subgroup at a finite place and finite on both sides under a maximal compact subgroup at an archimedean place, and it is fixed by $A_x$. The members are bound by one condition: for every relevant Levi subgroup $M'\subset L'$ the normalized constant term of $h_{v,x}$ is $h_{v,y}$, where $y=\mathcal{L}_{L',+}(M')$ is the pair that $M'$ defines \cite[Definition~2.11 and Construction~1.7]{GST26}.

A representation $\pi\in\Pi(\mathbf{L}')$ has an \emph{invariant} $s(x,\pi)$ \cite[Definition~2.13]{GST26}, constant on the orbits of $A_x$. At a finite place it is determined by the Bernstein inertial class of $\pi$, its supercuspidal support up to conjugacy and unramified twist, and for the prescribed central character each fiber is the intersection of $\Pi(\mathbf{L}')$ with a finite union of Bernstein components \cite[proof of Lemma~2.14(1), pp.~20--22]{GST26}; at an archimedean place it is the image of the infinitesimal character of $\pi$ under a map, given by the auxiliary data, that is an affine injection before passage to the infinitesimal characters of $\PGSO_8$ modulo the Weyl group \cite[Definition~2.13(2) and proof of Lemma~2.14(1)]{GST26}. Normalized parabolic induction preserves the invariant \cite[proof of Lemma~2.14(2), pp.~20--22]{GST26}, so the constituents of a representation induced from a Levi pair have the invariant of the inducing representation on that pair.

In the proof of \cref{lem:finite-expansion}(a), part (b) of the following lemma gives the finiteness of each piece of $Z$, parts (a) and (c) give the test functions that isolate a piece, and part (d) shows that an isolated piece vanishes.

\needspace{4\baselineskip}
\begin{lemma}[Separation at the places of $S$]\label{lem:GST-fixed-S}
\begin{enumerate}
\item Let $h_v$ be a compatible family at each $v\in S$. There is a test function $f=\otimes_{v\in S}f_v$ on the twisted spaces such that, for every $v\in S$ and every pair $x=(\tilde L,\mathbf{L}')$, the parabolic descent of $f_v$ to $\tilde L$ has as transfer the image of $h_{v,x}$ in the stable quotient.
\item Fix a pair $x$ and a value of the invariant. At a finite place the representations in $\Pi(\mathbf{L}')$ with this invariant all have non-zero vectors fixed by one compact open subgroup. At an archimedean place they are finitely many, so each contains a type of the maximal compact subgroup from one finite list.
\item Let $v\in S$ be finite, let $s$ be a value of the invariant and let $h_v$ be a compatible family. There is a compatible family $h_v^{(s)}$ such that, for every pair $x$ and every $\pi\in\Pi(\mathbf{L}')$,
\[
\tr\pi\bigl(h^{(s)}_{v,x}\bigr)=\begin{cases}\tr\pi(h_{v,x})&\text{if }s(x,\pi)=s,\\ 0&\text{otherwise.}\end{cases}
\]
\item Let $\sum_\pi\alpha(\pi)\tr\pi$ be a finite sum, with coefficients $\alpha(\pi)\ge0$, over irreducible representations $\pi=\otimes_{v\in S}\pi_v$ of $\prod_{v\in S}G_2(F_v)$. If $\sum_\pi\alpha(\pi)\prod_{v\in S}\tr\pi_v(h_{v,G_2})=0$ for all compatible families $h_v$, $v\in S$, then every $\alpha(\pi)$ is zero.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) follows from \cite[Proposition~2.1 and Lemma~2.12]{GST26}, with \cite[Lemma~2.15]{GST26} for the components at a real place. For (b) at a finite place, the proof of \cite[Lemma~2.14(1), pp.~20--22]{GST26} gives finitely many inertial classes with the given invariant and, for each of them, a compact open subgroup that fixes a non-zero vector of every irreducible representation in the class; we take the intersection of these subgroups. At an archimedean place, for the prescribed central character the map on infinitesimal characters is an affine injection before passage to Weyl orbits, so finitely many infinitesimal characters have the given image, and finitely many representations have one of them \cite[Lemma~2.8(1)]{GST26}. For (c) we take the family $h_v^{(s)}$ of the proof of \cite[Lemma~2.14(3), pp.~20--22]{GST26}: it is obtained from $h_v$ by Bernstein projectors, which act on the trace of every irreducible representation by the indicator of its invariant, and which commute with constant terms, since normalized induction preserves the invariant, and with the groups $A_x$, since the invariant is constant on their orbits.

For (d) we give the argument of \cite[proofs of Theorems~2.10 and~2.17]{GST26} for the single pair $G_2$, from the statements of \cite[Sections~1.5--2.5]{GST26}. Let $v\in S$. For an irreducible representation $\pi$ of $G_2(F_v)$, let $\rho_\pi$ be its standard module, induced from an essentially discrete series representation $\sigma_\pi$ of a Levi subgroup $M_\pi$ and cut out by a representation $\xi_\pi$ of the $R$-group $R(\sigma_\pi)$; let $\Lambda_\pi$ be the dominant representative of the real exponent of $\sigma_\pi$, and put $\eta_\pi=(M_\pi,\sigma_\pi,1)$. Norms of exponents are taken as in \cite[Construction~1.1]{GST26}, for a norm invariant under the Weyl group of $\Spin_8(\C)$, so that the finite groups $A_y$ of \cite[Definition~1.14]{GST26} preserve them. For a compatible family $h_v$ one has the finite expansion \cite[(2.8)]{GST26}
\[
\tr\pi(h_{v,G_2})=\sum_{\ell}\sum_{\eta}\gamma(\eta)\,n(\pi,\ell_*\eta)\,I_\eta(h_{v,y(\ell)}),
\]
where $\ell$ runs over the classes of Levi subgroups $M'_\ell$ of $G_2$, $y(\ell)$ is the pair that $\ell$ defines, $\eta$ runs over the elliptic triples of $M'_\ell$ with elliptic characters $I_\eta$, the weights $\gamma(\eta)$ are positive, and $n(\pi,\ell_*\eta)$ is the coefficient of the induced triple in the expansion of $\tr\pi$ in characters of triples; this is \cite[Corollary~2.5]{GST26} rewritten by \cite[Proposition~2.6(1) and Definitions~1.15--1.16]{GST26}, since $I_{\ell_*\eta}(h_{v,G_2})=I_\eta\bigl((h_{v,G_2})_{M'_\ell}\bigr)$ and $(h_{v,G_2})_{M'_\ell}=h_{v,y(\ell)}$. All Levi classes here are relevant by \cite[Lemma~2.9]{GST26}. The fixed space of the Weyl element recovers the inducing Levi subgroup up to conjugacy. For a fixed representative the remaining identifications are by its relative Weyl group, so that the weights of \cite[Definition~1.16]{GST26} sum to one on each orbit. In comparing exponents we write $\Lambda_\eta$ for $\Lambda_{\ell_*\eta}$, the representative dominant for $G_2$. Since $\eta$ is elliptic on $M'_\ell$, the Levi subgroup attached to $\ell_*\eta$ in \cite[Definition~1.13]{GST26} is $M'_\ell$. By \cite[Propositions~2.3 and~2.6(2)]{GST26}, if $n(\pi,\ell_*\eta)\ne0$, then $\Lambda_\pi-\Lambda_\eta$ is a non-negative combination of simple roots, so $\|\Lambda_\pi\|^2\ge\|\Lambda_\eta\|^2+\|\Lambda_\pi-\Lambda_\eta\|^2$, $\Lambda_\eta$ being dominant; if moreover $\Lambda_\eta=\Lambda_\pi$, then $M_\pi$ is contained in $M'_\ell$ up to conjugacy; if also $\dim M_\pi=\dim M'_\ell$, then $\ell_*\eta=\eta_\pi$; and $n(\pi,\eta_\pi)=\dim\xi_\pi/|R(\sigma_\pi)|>0$, by \cite[(2.5) and (2.3)]{GST26}.

Let $\alpha'$ be the average of $\alpha$ over the product $A$ of the groups $A_{G_2}$ at the places of $S$. The classes $h_{v,G_2}$ are invariant, so the hypothesis holds for $\alpha'$, and $0\le\alpha\le|A|\,\alpha'$. Substitute the expansion at each $v\in S$ and group the terms at $v$ by the pair $y_v$ and by the orbit $[\eta_v]$ of the line $\C I_{\eta_v}$ under $A_{y_v}$: as $h_{v,y_v}$ is $A_{y_v}$-invariant, the members of an orbit, normalized as in \cite[Definition~1.17]{GST26}, take one value $I_{[\eta_v]}(h_{v,y_v})$, and only orbits with non-zero $A_{y_v}$-average remain. The hypothesis becomes $\sum C_{(y_v,[\eta_v])_v}\prod_{v\in S}I_{[\eta_v]}(h_{v,y_v})=0$ for all compatible families, a finite sum, where $C_{(y_v,[\eta_v])_v}$ is the sum of the numbers $\alpha'(\pi)\prod_{v\in S}\gamma(\eta'_v)\,n(\pi_v,\ell_{v*}\eta'_v)$ over the $\pi$, the classes $\ell_v$ with $y(\ell_v)=y_v$ and the triples $\eta'_v$ with $\C I_{\eta'_v}\in[\eta_v]$; for these we write $\Lambda_{\eta'_v}$ for $\Lambda_{\ell_{v*}\eta'_v}$, as for $\eta$. For a pair $y=(\tilde L,\mathbf{L}')$ let $a_y=\dim\mathfrak a_{\tilde L}$, the dimension of the real span of the cocharacters of the largest split torus in the center of $L$ fixed by $\tilde L$ \cite[Section~1.4 and Definition~1.14]{GST26}; for the twisted space itself it is $0$, as $\PGSO_8$ is semisimple. Every $C$ vanishes. Indeed, at one place the functions $h_v\mapsto I_{[\eta]}(h_{v,y})$ for distinct $(y,[\eta])$ are linearly independent: if a combination vanishes and its coefficients vanish for $a_y<n$, take $h_v$ with $h_{v,z}=0$ whenever $a_z>n$; then the classes $h_{v,y}$ with $a_y=n$ are cuspidal and can be chosen independently \cite[Lemma~2.12]{GST26}, and \cite[Proposition~2.7(2)]{GST26} gives the vanishing for $a_y=n$. Products over $S$ of linearly independent functions of the $h_v$ are linearly independent.

Suppose that $\alpha'\ne0$. We show that no other term cancels the term of a maximal representation. Order $S$ as $v_1,\dots,v_m$ and choose $\pi^0$ with $\alpha'(\pi^0)>0$ for which $\bigl(\|\Lambda_{\pi^0_{v_i}}\|,-\dim M_{\pi^0_{v_i}}\bigr)_{1\le i\le m}$ is lexicographically maximal. At $v\in S$ let $y_v=y(M_{\pi^0_v})$ and $\eta_v=\eta_{\pi^0_v}$, elliptic on $M_{\pi^0_v}$, with $I_{\eta_v}=\tr\sigma_{\pi^0_v}$; its $A_{y_v}$-average is not zero \cite[Proposition~2.7(3)]{GST26}. Consider a non-zero summand of $C=C_{(y_v,[\eta_v])_v}$, given by $\pi$ with $\alpha'(\pi)>0$ and by $(\ell_v,\eta'_v)_{v\in S}$. Let $v=v_1$. The line of $\eta'_v$ is an $A_{y_v}$-translate of that of $\eta_v$, so $\eta'_v$ is elliptic on all of $M'_{\ell_v}$, $\dim M'_{\ell_v}=\dim M_{\pi^0_v}$ and $\|\Lambda_{\eta'_v}\|=\|\Lambda_{\pi^0_v}\|$. As $n(\pi_v,\ell_{v*}\eta'_v)\ne0$, $\|\Lambda_{\pi_v}\|\ge\|\Lambda_{\pi^0_v}\|$, and the maximality of $\pi^0$ makes this an equality. So $\Lambda_{\eta'_v}=\Lambda_{\pi_v}$, and $M_{\pi_v}$ lies in $M'_{\ell_v}$, whence $\dim M_{\pi_v}\le\dim M_{\pi^0_v}$; the maximality of $\pi^0$ in the second entry makes this an equality. Hence $\ell_{v*}\eta'_v=\eta_{\pi_v}$, the factor $n(\pi_v,\ell_{v*}\eta'_v)$ is positive, and $\pi$ and $\pi^0$ have the same entries at $v_1$. The same argument applies at $v_2$, where the maximality is now among representations with the entries of $\pi^0$ at $v_1$, and so on up to $v_m$. So every non-zero summand of $C$ is a product of positive numbers, while the summand of $\pi^0$, with $\ell_v$ the class of $M_{\pi^0_v}$ and $\eta'_v=\eta_v$, is $\alpha'(\pi^0)\prod_{v\in S}\gamma(\eta_v)\dim\xi_{\pi^0_v}/|R(\sigma_{\pi^0_v})|>0$. Thus $C>0$, against $C=0$. So $\alpha'=0$, and then $\alpha=0$.
\end{proof}

The next lemma gives the finiteness of $Z$ and two local statements on the transfer from $\SL_3$. When no character is a summand of $\Pi$, part (a) is \cite[Lemma~17.1]{Tak26a}; part (b) is \cite[Proposition~19.3]{Tak26a}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:finite-expansion}
Let $\zeta=\zeta_0$.
\begin{enumerate}
\item $Z$ is a finite linear combination of products over $v\in S$ of the stable characters of the groups $G_2(F_v)$ of \cite[Section~14.2]{Tak26a}.
\item Let $v\in S$ and let $\tau'$ be a cuspidal automorphic representation of $\GL_3(\A)$ with $\Ad\tau'=\Pi$. If the local parameter of $\tau'_v$ is the sum of three characters $\chi_1,\chi_2,\chi_3$ of $F_v^\times$, then the stable character of the packet of $\SL_3(F_v)$ that is the restriction of $\tau'_v$ has the same transfer as the character of the representation of $G_2(F_v)$ induced from the restriction of $\chi_1\otimes\chi_2\otimes\chi_3$ to the diagonal torus of $\SL_3$, which is identified with the maximal torus of $G_2$ as in \cite[Section~3.3]{Gan26}. If the local parameter of $\tau'_v$ is irreducible, then the transfer of this stable character involves no standard parameter that fixes a non-zero vector.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) \emph{The pieces of $Z$.} By \cref{lem:corrections}, $Z$ is a sum of characters of irreducible representations of $\prod_{v\in S}G_2(F_v)$ with non-negative integral coefficients, and finitely many of them occur for each Hecke type \cite[Lemma~4.1]{Art88}. We attach to each of them the tuple over $v\in S$ of the invariants $s(G_2,\pi_v)$ of its components. By \cref{lem:GST-fixed-S}(b), applied at all places of $S$, and the finiteness for each Hecke type, finitely many terms of $Z$ have a given tuple.

\emph{The tuples of $I$ and of $Y$.} The term $I$ is a finite combination of twisted characters, by \cref{lem:levi-bound}. As in the proof of \cite[Lemma~17.1]{Tak26a}, we write these twisted characters, at the finite places of $S$, as finite combinations of inductions of transfers of stable elliptic characters. By \cref{lem:average} the term $Y$ is a finite combination of products of stable characters. At a finite place of $S$ we attach to $I$ and to $Y$ the invariants of all the irreducible representations in these stable characters, on the pair of the corresponding transfer, and at an archimedean place $v$ the invariant of $\zeta_v$, since all terms of \eqref{eq:three-terms} have the infinitesimal character $\zeta$. This gives finitely many tuples for $I$ and for $Y$.

\emph{The other pieces vanish.} Let $\mathbf{s}=(s_v)_{v\in S}$ be a tuple that occurs in $Z$ and is not among them, and let $Z_{\mathbf{s}}$ be the sum of the terms of $Z$ with this tuple. Its archimedean entries are also those of $\zeta$, so each tuple of $I$ or of $Y$ differs from $\mathbf{s}$ at a finite place of $S$. Let $h_v$, for $v\in S$, be compatible families. We apply \cref{lem:GST-fixed-S}(a) to the families $h_v^{(s_v)}$ of \cref{lem:GST-fixed-S}(c) at the finite places of $S$ and to the families $h_v$ at the archimedean places. It gives a test function $f$. In \eqref{eq:three-terms} for $f$, each induced transfer in $I$ is evaluated on the transfer of the corresponding parabolic descent of $f$, and, $Z$ and $Y$ being stable, the stable characters in $I$ and the distributions $Z$ and $Y$ are evaluated on representatives of the classes of these families, before they are expanded in traces of irreducible representations. In this identity the terms $I$ and $Y$ vanish, since each of their terms has, at some finite place $v$ of $S$, an invariant other than $s_v$, and the term $Z$ is the sum of the traces of $Z_{\mathbf{s}}$ on the classes $h_{v,G_2}$. This sum is therefore zero for all compatible families $h_v$. The coefficients of $Z_{\mathbf{s}}$ are non-negative, so $Z_{\mathbf{s}}=0$ by \cref{lem:GST-fixed-S}(d).

Hence $Z$ is a finite sum of characters. It is a stable distribution. It vanishes on $f_v\otimes g$ whenever the stable orbital integrals of the function $f_v$ at one place $v\in S$ vanish, whatever the function $g$ at the other places. So $Z$ lies in the tensor product over $v\in S$ of the spaces of stable virtual characters of the groups $G_2(F_v)$, and the stable characters of \cite[Section~14.2]{Tak26a} are a basis of each of these spaces: this is stated in \cite[Section~14.2, after (14.1)]{Tak26a} for $G_2$ over any local field of characteristic~$0$, the archimedean ones included, with \cite[Sections~9--10]{She08} for the discrete parameters of $G_2(\mathbb{R})$; over $\C$ there are no discrete parameters. This gives (a).

(b) We give the local argument of \cite[Proposition~19.3]{Tak26a}, which is stated there for $\Pi$ without a character as a summand. Twisting $\tau'$ by a character changes neither its restriction to $\SL_3$ nor the assertions, so we may take $\tau'$ induced from a unitary Hecke character of $E$ (see the head of this subsection). Suppose first that the local parameter of $\tau'_v$ is $\chi_1\oplus\chi_2\oplus\chi_3$. The $\chi_i$ are then unitary \cite[Sections~1.14 and~3.7]{Hen12}, so $\tau'_v$ is the representation induced from $\chi_1\otimes\chi_2\otimes\chi_3$ on the upper triangular Borel subgroup $B$ of $\GL_3$. As $\GL_3(F_v)=B(F_v)\SL_3(F_v)$ and $B$ and $B\cap\SL_3$ have the same unipotent radical, the restriction of $\tau'_v$ to $\SL_3(F_v)$ is the representation $I^{\SL_3}(\chi_T)$ induced from the restriction $\chi_T$ of $\chi_1\otimes\chi_2\otimes\chi_3$ to the diagonal torus $T$, and the stable character of the packet is the character of $I^{\SL_3}(\chi_T)$ \cite[Section~14.2]{Tak26a}. The torus $T$ and the maximal torus of $G_2$ are identified with the endoscopic group of the twisted maximal torus of $\PGSO_8$, and the transfers $f^{\SL_3}$ and $f^{G_2}$ of a function $f$ on the twisted space have the same constant term along it \cite[Section~3.3 and Proposition~4.6(ii)]{Gan26}. So $\tr I^{\SL_3}(\chi_T)(f^{\SL_3})=\chi_T\bigl((f^{\SL_3})_T\bigr)=\chi_T\bigl((f^{G_2})_T\bigr)=\tr I^{G_2}(\chi_T)(f^{G_2})$. Suppose now that the local parameter of $\tau'_v$ is irreducible. Then $v$ is finite, since $E$ splits at the archimedean places, and the image of this parameter in $\PGL_3(\C)$ is a discrete parameter of $\SL_3(F_v)$. The transfer of the stable character of its packet is a combination of the twisted characters $I_\eta$ of the elliptic triplets $\eta=(M,\sigma,\tilde r)$ of the twisted space \cite[XI.4]{MW16}, which are orthogonal for the elliptic inner product \cite[before Proposition~19.3]{Tak26a}, and by \cite[Lemma~13.1]{Tak26a} the coefficient of $I_\eta$ vanishes when $\mathrm{Std}_8\circ\iota_M\circ\phi_\sigma$ fixes a non-zero vector. Each $I_\eta$ is a combination of twisted characters of constituents of the representation induced from $\sigma$, whose standard parameter is $\mathrm{Std}_8\circ\iota_M\circ\phi_\sigma$.
\end{proof}

\subsection*{The conclusion}
Suppose first that we are in case (i), and let $v\in S$ be the place chosen there, at which the local parameter of $\tau_v$ is irreducible. Then the local parameter of $\Pi_v$ fixes no non-zero vector, and by \cref{lem:levi-bound} it is the standard parameter at $v$ of all terms of $I$. The packets at $v$ that occur in $Y$ have irreducible local parameters, their adjoint being that of $\Pi_v$, and their transfers involve no standard parameter that fixes a non-zero vector, by \cref{lem:finite-expansion}(b). By \eqref{eq:three-terms} the transfer of $Z$ is the difference of $I$ and of the transfer of $Y$, so it involves no standard parameter that fixes a non-zero vector at $v$. By \cref{lem:finite-expansion}(a) it is also a finite combination of transfers of products of stable characters of the groups $G_2(F_v)$, and by \cref{lem:disjoint} these are linearly independent and each involves only standard parameters that fix a non-zero vector. So every coefficient in $Z$ is zero, and $Z=0$.

Suppose now that we are in case (ii): the local parameter of $\tau_v$, and of $\tau'_v$ for every $\tau'$ as above, is a sum of three characters at every place. At $v\in S$ the stable character of the packet of $\tau'_v$ has the same transfer as the character of a tempered principal series of $G_2(F_v)$, by \cref{lem:finite-expansion}(b). This character is the stable character $\Theta_{\phi_v}$ of a tempered local parameter $\phi_v$ of $G_2(F_v)$ for which $1\oplus(\std\circ\phi_v)$ is the local parameter of $\Pi_v$, and $\phi_v$ does not depend on $\tau'$ \cite[Proposition~19.2 and~(19.1)]{Tak26a}. Let $P$ be the product over $v\in S$ of the $\Theta_{\phi_v}$. By \cref{lem:average}, $Y$ has the same transfer as $\gamma P$ for a real number $\gamma\ge0$.

We claim that $Z+\gamma P=aP$ for a scalar $a$. First, by \cref{lem:finite-expansion}(a), $Z$ is a finite combination $\sum_jk_jP_j$ of distinct products $P_j$ of stable characters of the groups $G_2(F_v)$. Second, by \cref{lem:disjoint}, the transfers of distinct products are not zero and involve disjoint sets of tuples of standard parameters; the transfer of $P$ involves only the tuple of the local parameters of the $\Pi_v$. Third, by \eqref{eq:three-terms} the transfer of $Z+\gamma P$ is $I$, and by \cref{lem:levi-bound} every term of $I$ has this same tuple. Fourth, the twisted standard characters being linearly independent, the transfer of $k_jP_j$ vanishes for every $P_j\ne P$, so $k_j=0$. This is the claim, and $a=w(I)$ because the transfer of $aP$ is $I$ and $w$ takes the value $1$ on the transfer of $P$, by \cite[Proposition~16.3]{Tak26a}: the packets of the $\phi_v$ have generic members, by the heredity quoted in the proof of \cref{lem:levi-bound}.

Let $b$ be the coefficient in $Z$ of the tensor product of the members of these packets that are generic for the pinning. It is a non-negative integer by \cref{lem:corrections}, and $b=a-\gamma$ since this tensor product occurs once in $P$. So $a$ is real, and by \cref{lem:levi-bound}
\begin{equation}\label{eq:decisive}
0\le b\le a<1 .
\end{equation}
Hence $b=0$ and $Z=bP=0$.

In both cases $Z=0$, for every $\zeta$, every $c$ over the family of $\Pi$ and every $S$ chosen as above. Such sets $S$ contain any given finite set of places, so \cref{thm:exclusion} follows, by the remark after \eqref{eq:three-terms}.
\section{Lifts that are not cuspidal have a trivial summand}\label{sec:reducible}

\needspace{4\baselineskip}
\begin{theorem}[Washburn {\cite[Theorem~1]{Was26}}]\label{thm:reducible}
Let $\pi$ be a discrete automorphic representation of $G_2(\A)$ whose lift $\Pi$ to $\GL_8$ is not cuspidal. Then the trivial representation of $\GL_1(\A)$ is a summand of $\Pi$.
\end{theorem}

Our proof is in the stable identity \eqref{eq:stable-identity} at the images $\zeta$ and $c$ of the infinitesimal character and of the family of $\pi$ under $\varsigma$; the family $c$ lies over the family of $\Pi$ (\cref{thm:GST}), and the term of $G_2$ contains the character of $\pi$. Suppose that the trivial representation is not a summand of $\Pi$. \Cref{ss:shape-sums} proves three lemmas on isobaric sums of $G_2$ shape, \cref{ss:levi-count} treats the terms of the proper Levi subgroups of $\PGSO_8$, and \cref{ss:split-terms} shows, with \cref{thm:exclusion}, that nothing but the term of $G_2$ is left on the split form of $\PGSO_8$. \Cref{ss:compact-removal} removes the forms that are compact at a real place and ends the proof with the global vanishing theorem of \cite{GST26}. \Cref{ss:split-lift} draws from the same argument a lift of $\pi$ to the split form.

\subsection{Three lemmas on isobaric sums}\label{ss:shape-sums}
The first lemma is the argument of \cite[Lemma~4.1 and Corollary~4.2]{Tak26a}, which needs only the shape \eqref{eq:shape}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:quadratic-summand}
Let $\Pi$ be an isobaric sum of degree $8$ whose Satake classes have $G_2$ shape at almost all places. If a character $\eta$ of $F^\times\backslash\A^\times$ with $\eta^2=1$ is a summand of $\Pi$, then the trivial representation of $\GL_1(\A)$ is a summand of $\Pi$.
\end{lemma}

\begin{proof}
Let $\eta\ne1$, and let $v$ be a finite place at which $\Pi$ and $\eta$ are unramified and $c(\Pi_v)$ has $G_2$ shape. If $\eta_v$ is not trivial, then $-1$ is an eigenvalue of $c(\Pi_v)$. The eigenvalues \eqref{eq:shape} are $1$, $1$ and $x^{\pm1}$, $y^{\pm1}$, $z^{\pm1}$ with $xyz=1$, and if, say, $x=-1$, then $z=-y^{-1}$ and they are $1,1,-1,-1,y^{\pm1},-y^{\pm1}$, a set stable under multiplication by $-1$. So $c((\Pi\otimes\eta)_v)=c(\Pi_v)$ for almost all $v$, and $\Pi\otimes\eta=\Pi$ by strong multiplicity one. Hence $\eta\cdot\eta=1$ is a summand of $\Pi$.
\end{proof}

We use the following bound. Let $D$ be a unitary cuspidal automorphic representation of $\GL_m(\A)$ and $v$ a finite place at which it is unramified. Every eigenvalue $\alpha$ of $c(D_v)$ satisfies
\begin{equation}\label{eq:strict-bound}
q_v^{-1/2}<|\alpha|<q_v^{1/2}.
\end{equation}
Indeed, for a finite set $S'$ of places containing the archimedean places and those where $D$ is ramified, the function $L^{S'}(s,D\times D^\vee)$ is finite and non-zero at every real $s>1$ and has a simple pole at $s=1$ \cite[Propositions~(3.3) and~(3.6) and Theorem~(3.7)]{JS81}. Its Euler factor at $v\notin S'$ is the quotient of two such functions, so it has no pole at a real $s\ge1$. As $D$ is unitary, this factor is $\prod_{j,k}(1-\alpha_j\bar\alpha_kq_v^{-s})^{-1}$ for the eigenvalues $\alpha_j$ of $c(D_v)$, and its terms with $j=k$ give $|\alpha_j|^2<q_v$. The lower bound is the upper bound for $D^\vee$. This is the bound used in \cite[proof of Proposition~19.2]{Tak26a}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:exponent-forces}
Let $\psi=\isosum_i\pi_i[d_i]$ be a discrete Arthur parameter of $\SO_8$ such that the Satake classes of $\Pi_\psi$ have $G_2$ shape at almost all places. If $d_i\ge2$ for some $i$, then the trivial representation of $\GL_1(\A)$ is a summand of $\Pi_\psi$.
\end{lemma}

\begin{proof}
Suppose that the trivial representation is not a summand of $\Pi_\psi$. Then every $\pi_i$ has degree $m_i\ge2$. Indeed, a self-dual character $\pi_i$ has $\pi_i^2=1$ and is of orthogonal type, so $d_i$ is odd and $\pi_i$ is a summand of $\Pi_\psi$, against \cref{lem:quadratic-summand}.

Let $U$ be the sum of the $\pi_i$ with $d_i$ odd, which are the summands of $\Pi_\psi$ with exponent $0$. The other summands are $\pi_i|\det|^s$ with $|s|\ge\tfrac12$, and by \eqref{eq:strict-bound} none of their eigenvalues at a finite place $v$ where $\psi$ is unramified has absolute value $1$. So, for almost all $v$, the two eigenvalues $1$ of \eqref{eq:shape} are eigenvalues of $c(U_v)$. The number of eigenvalues that $\pi_i[d_i]$ contributes outside $U$ is $m_id_i$ or $m_i(d_i-1)$, according as $d_i$ is even or odd; it is even, and at least $4$ if $d_i\ge2$. Suppose that $d_i\ge2$ for some $i$. Then the degree of $U$ is $2$ or $4$. If it is $2$, then $c(U_v)$ has the eigenvalues $1,1$ for almost all $v$, and $U=1\isosum1$ by strong multiplicity one.

So $U$ has degree $4$, and exactly one $\pi_i$ has $d_i\ge2$; for it $m_i=2$ and $d_i$ is $2$ or $3$. Write $D=\pi_i$ and $h=(d_i-1)/2$, and let $\alpha$, $\beta$ be the eigenvalues of $c(D_v)$ and $q=q_v$. The eigenvalues of $c(\Pi_{\psi,v})$ outside $c(U_v)$ are $q^{\pm h}\alpha$ and $q^{\pm h}\beta$. As $D$ is self-dual, they are $x^{\pm1}$ and $y^{\pm1}$ with $x=q^h\alpha$ and $y=q^h\beta$. In \eqref{eq:shape} the six eigenvalues other than $1,1$ form three inverse pairs with representatives of product $1$. Two of the pairs are $x^{\pm1}$ and $y^{\pm1}$, so the third is $z^{\pm1}$ with $z=xy$ or $z=x/y$, and the eigenvalues of $c(U_v)$ are $1,1,z,z^{-1}$. The central character of $D$ is unitary, so $|xy|=q^{2h}\ge q$, while $|z|<q^{1/2}$ by \eqref{eq:strict-bound} for the summands of $U$. Hence $z=x/y=\alpha/\beta$. So $U$ has, at almost all places, the Satake classes of $1\isosum\Ad^0(D)$, where $\Ad^0(D)$ is the lift of Gelbart and Jacquet, an isobaric automorphic representation of $\GL_3(\A)$ whose classes have the eigenvalues $\alpha/\beta$, $1$, $\beta/\alpha$ \cite[Theorem~9.3, Section~3.7 and Remark~9.9]{GJ78}. By strong multiplicity one the trivial representation is a summand of $U$.
\end{proof}

The third lemma is the converse of the computation of $\Ad\tau$ at the head of \cref{ss:cyclic-cubic}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:cubic-adjoint}
Let $E$ be a cyclic cubic extension of $F$ with Galois group generated by $\delta$, let $\omega$ be a character of $F^\times\backslash\A^\times$ with kernel the norms from $E$, and let $\mu\ne1$ be a unitary Hecke character of $E$ whose restriction to $\A^\times$ is trivial. Then
\[
\omega\isosum\omega^{-1}\isosum\mathrm{AI}(\mu)\isosum\mathrm{AI}(\mu)^\vee=\Ad\tau
\]
for a cuspidal automorphic representation $\tau$ of $\GL_3(\A)$ induced from a Hecke character of $E$.
\end{lemma}

\begin{proof}
Let $C_E$ and $C_F$ be the idele class groups. The map $x\mapsto x^\delta/x$ on $C_E$ has kernel $C_F$, and its image is the group $C_E^1$ of the elements of norm $1$, as in the proof of \cref{lem:twist-classes}. The quotient $C_E/C_F$ is compact, so this map identifies it with the closed subgroup $C_E^1$ of $C_E$ as a topological group. The character $\mu$ is trivial on $C_F$, so it defines a unitary character of $C_E^1$, which extends to a unitary character $\lambda$ of $C_E$ by Pontryagin duality, as in the construction of \cite[Section~5.3]{Tak26a}. Then $\lambda(x^\delta/x)=\mu(x)$, that is, $\lambda^\delta/\lambda=\mu$. As $\mu\ne1$, we have $\lambda^\delta\ne\lambda$, and the representation $\tau$ induced from $\lambda$ is cuspidal with $\Ad\tau=\omega\isosum\omega^{-1}\isosum\mathrm{AI}(\mu)\isosum\mathrm{AI}(\mu)^\vee$ (\cref{ss:cyclic-cubic}).
\end{proof}

\subsection{The proper Levi subgroups}\label{ss:levi-count}
We use the description of the terms of the discrete part of the twisted trace formula of the split group $\PGSO_8$ given in \cref{ss:cyclic-cubic} (The twisted side). Besides the discrete automorphic representations of $\PGSO_8(\A)$ they are indexed by the triples $(M,\sigma,u)$ of a proper Levi subgroup $M$ whose class is preserved by $\theta$, a discrete automorphic representation $\sigma$ of $M(\A)$ and a regular element $u$ of the twisted Weyl set that fixes $\sigma$. The family of such a term is the image of the family of $\sigma$ under the embedding of the dual Levi subgroup in $\Spin_8(\C)$. There are four classes of such $M$: the maximal torus $T_0$ and the Levi subgroups of types $A_1$, $A_1^3$ and $A_2$. The next lemma says which of them can carry a family of $G_2$ shape without a trivial summand. It makes no hypothesis on the exponents of $\Pi$.

\needspace{5\baselineskip}
\begin{lemma}\label{lem:levi-count}
Let $\Pi$ be an isobaric sum of degree $8$ whose Satake classes have $G_2$ shape at almost all places, and let $(M,\sigma,u)$ be a triple as above such that the image in $\GL_8(\C)$ of the family of $\sigma$, under the embedding of the dual Levi subgroup and $\mathrm{Std}_8$, is the family of $\Pi$. Then the trivial representation of $\GL_1(\A)$ is a summand of $\Pi$, or $M$ is of type $A_2$ or a maximal torus and $\Pi=\Ad\tau$ for a cuspidal automorphic representation $\tau$ of $\GL_3(\A)$ induced from a cyclic cubic extension of $F$.
\end{lemma}

\begin{proof}
Let $\pm e_1,\dots,\pm e_4$ be the weights of $\mathrm{Std}_8$, as in \cref{ss:cyclic-cubic}, and let $\alpha_1=e_1-e_2$, $\alpha_2=e_2-e_3$, $\alpha_3=e_3-e_4$ and $\alpha_4=e_3+e_4$ be the simple roots; $\theta$ fixes $\alpha_2$ and permutes $\alpha_1,\alpha_3,\alpha_4$ cyclically. The $e_i$ are cocharacters of the maximal torus of $\PGSO_8$. Suppose that the trivial representation is not a summand of $\Pi$.

\emph{Type $A_1$.} Let $M$ have the roots $\pm\alpha_2$; it is normalized by $\theta$, so the twisted Weyl set is $W(M)\theta$. The roots orthogonal to $\alpha_2$ are $\pm(e_1-e_4)$, $\pm(e_1+e_4)$ and $\pm(e_2+e_3)$. They are pairwise orthogonal and span $\mathfrak a_M$. The stabilizer of $\{\pm\alpha_2\}$ in the Weyl group of $D_4$, of order $192$, has order $16$, since there are twelve such pairs of roots, and the Weyl group of $M$ has order $2$, so $W(M)$ has order $8$. It contains the reflections in the three roots, so it is the group of the sign changes on these three axes. The three roots are $\alpha_2+\alpha_1+\alpha_3$, $\alpha_2+\alpha_1+\alpha_4$ and $\alpha_2+\alpha_3+\alpha_4$, which $\theta$ permutes cyclically. So $u$ acts on $\mathfrak a_M$ by a cyclic permutation of the three axes with signs, $u^3$ acts by the product $\varepsilon$ of the three signs, and the characteristic polynomial of $u$ is $X^3-\varepsilon$. As $u$ is regular, $\varepsilon=-1$. Now $e_1$ and $e_4$ are orthogonal to $\alpha_2$, so they are central cocharacters of $M$ and lie in $\mathfrak a_M$. The central character of $\sigma$ composed with $e_1$ is a Hecke character $\psi_1$, and $\psi_1^{-1}=\psi_1$, since $u^3$ lies in $W(M)$, fixes $\sigma$ and carries $e_1$ to $-e_1$. The representation $\mathrm{Std}_8$ restricts to the dual Levi subgroup as the sum of the four characters $\pm e_1$, $\pm e_4$ and of two representations of dimension $2$, with weights $e_2,e_3$ and $-e_2,-e_3$. The group $M$ is the quotient of $\GL_2\times\mathbb{G}_m^3$ by a central torus \cite[Section~3.1.1]{GST26}, and a discrete automorphic representation of $\GL_2(\A)$ is cuspidal or a character composed with the determinant. So each of the two representations of dimension $2$ carries the family of an isobaric sum of degree $2$, the family of the triple in $\GL_8$ is that of an isobaric sum of which $\psi_1$ is a summand, and $\psi_1$ is a summand of $\Pi$ by strong multiplicity one. By \cref{lem:quadratic-summand} the trivial representation is a summand of $\Pi$, a contradiction.

\emph{Type $A_1^3$.} Let $M$ have the simple roots $\alpha_1,\alpha_3,\alpha_4$. Its dual is the group of the triples $(g_1,g_2,g_3)$ in $\GL_2(\C)^3$ with one determinant, and $\sigma=\tau_1\otimes\tau_2\otimes\tau_3$ for discrete automorphic representations $\tau_i$ of $\GL_2(\A)$ with one central character \cite[Section~3.1.1]{GST26}. The space $\mathfrak a_M$ is a line. The group $W(M)$ acts on it faithfully, $M$ being the centralizer of its split center, and contains $-1$, the restriction of the reflection in the root $e_1+e_2$, which is orthogonal to the three simple roots; so it has order $2$. The automorphism $\theta$ normalizes $M$, and it acts trivially on the line, since its order is $3$. So the only regular element of the twisted Weyl set is $u=w\theta$, with $w$ the non-trivial element of $W(M)$, and $u^3=w$. As $u$ fixes $\sigma$, so do $u^3=w$ and $\theta=w^{-1}u$. On the dual of $M$ the automorphism $\theta$ preserves the pinning, permutes the three simple roots cyclically and fixes the common determinant, so it is the cyclic permutation of the three factors. Hence the $\tau_i$ have the same family, that of a discrete automorphic representation $D$ of $\GL_2(\A)$. As $\mathrm{Std}_8$ restricts to the dual of $M$ as $\rho_1\oplus\rho_1^\vee\oplus(\rho_2\otimes\rho_3^\vee)$, the class of the triple in $\GL_8$ at $v$ is $c(D_v)\oplus c(D_v)^{-1}\oplus\bigl(c(D_v)\otimes c(D_v)^{-1}\bigr)$, and the last term has the eigenvalues of $1\oplus\Ad^0(c(D_v))$. Here $D$ is cuspidal or has the classes of $\chi|\cdot|^{1/2}\isosum\chi|\cdot|^{-1/2}$ for a character $\chi$, and $\Ad^0(D)$ is an isobaric sum of degree $3$ in both cases, as in the proof of \cref{lem:GL7-transfers}(a). So this is the family of an isobaric sum of which the trivial representation is a summand, and the trivial representation is a summand of $\Pi$, a contradiction.

\emph{Type $A_2$.} We use the coordinates of the proof of \cref{lem:levi-bound}: $\sigma$ is given by $(B,t,\xi)$, with $B$ a discrete automorphic representation of $\GL_3(\A)$ with central character $\omega_B$ and $t$, $\xi$ Hecke characters with $\xi^2=t\,\omega_B$, and the family of the triple in $\GL_8$ is that of $B\isosum B^\vee\isosum t\isosum t^{-1}$. The two elements of the twisted Weyl set act by
\[
(B,t,\xi)\mapsto(Bt\xi^{-1},\xi^{-1},t\xi^{-1})\qquad\text{and}\qquad(B,t,\xi)\mapsto(B^\vee\xi t^{-1},\xi,\xi t^{-1}).
\]
These formulas come from the restrictions of $\mathrm{Std}_8$ and of a half-spin representation to the dual of $M$, whatever the family. If the second element fixes $\sigma$, then $t=\xi$ and $\xi=\xi t^{-1}$, so $t=1$ is a summand of $\Pi$, against our assumption. So $u$ is the first element, and $t=\xi^{-1}$, $\xi=t\xi^{-1}$ and $B\cong B\otimes t\xi^{-1}$. Hence $t^3=1$, $\omega_B=\xi^2t^{-1}=1$ and $B\cong B\otimes t$. Here $t\ne1$, since $t$ is a summand of $\Pi$. So $t$ is a cubic character, and $B$ is not a character composed with the determinant, which is not isomorphic to its twist by $t$. So $B$ is cuspidal \cite{MW89}, and unitary since $\omega_B=1$. Let $E$ be the cyclic cubic extension of $F$ attached to $t$. Then $B=\mathrm{AI}(\mu)$ for a Hecke character $\mu$ of $E$ \cite[Section~2.7]{Hen12}. Its restriction to $\A^\times$ is $\omega_B=1$, as in case (a) of \cref{ss:cyclic-cubic}; so $|\mu|$, a power of the idelic absolute value of $E$ that is trivial on $\A^\times$, is trivial, and $\mu$ is unitary. Finally $\mu\ne1$, since $B$ is cuspidal. By \cref{lem:cubic-adjoint}, $\Pi=t\isosum t^{-1}\isosum\mathrm{AI}(\mu)\isosum\mathrm{AI}(\mu)^\vee$ is $\Ad\tau$ for a cuspidal $\tau$ induced from $E$.

\emph{The maximal torus.} Here $\sigma$ is a character $\chi$ of $T_0(\A)$ with $\chi\circ u=\chi$, and $\Pi$ is the sum of the Hecke characters $\psi_i^{\pm1}$, $1\le i\le4$, where $\psi_i=\chi\circ e_i$, by strong multiplicity one. Let $\Lambda$ be the cocharacter lattice of $T_0$. The homomorphism $\nu\mapsto\chi\circ\nu$ from $\Lambda$ to the group of Hecke characters is trivial on $(1-u)\Lambda$, a sublattice of index $|\det(1-u)|$, since $u$ is regular. The eigenvalues of $u$ on $\mathfrak a_{T_0}$, of dimension $4$, are roots of unity other than $1$, so this index is at most $16$. Hence the $\psi_i$ generate a finite group $X$ of order $N\le16$, and each $\psi_i$ has order at least $3$, by \cref{lem:quadratic-summand}. By class field theory the elements of $X$ are the characters of the Galois group $H$ of a finite abelian extension of $F$. At almost every place $v$ the class $c(\Pi_v)$ has the eigenvalue $1$, so one of the $\psi_i$ is trivial at the Frobenius element of $v$. By Chebotarev's density theorem every element of $H$ is such a Frobenius element. So $H$ is the union of the four subgroups $\ker\psi_i$, each of order at most $N/3$. They share the identity, so three of them do not cover $H$, and the four kernels are distinct. If at most one $\psi_i$ had order $3$, they would cover at most $N/3+3N/4-3$ elements, which is less than $N$ as $N\le16$. So two of the $\psi_i$ have order $3$ and distinct kernels. They generate a group of order $9$, and as $N\le16$ this group is $X$. Then $H$ has four subgroups of order $3$, which are the four kernels, and the $\psi_i^{\pm1}$ are the eight non-trivial elements of $X$, each once. Choose generators $t$ and $\epsilon$ of $X$, let $E$ be the cyclic cubic extension of $F$ attached to $t$, and put $\mu=\epsilon\circ N_{E/F}$. Then $\mu\ne1$, since $\epsilon$ is not a power of $t$, its restriction to $\A^\times$ is $\epsilon^3=1$, and $\mathrm{AI}(\mu)=\epsilon\isosum\epsilon t\isosum\epsilon t^2$, as in case (b) of \cref{ss:cyclic-cubic}. So $\Pi=t\isosum t^{-1}\isosum\mathrm{AI}(\mu)\isosum\mathrm{AI}(\mu)^\vee$, and \cref{lem:cubic-adjoint} applies.
\end{proof}

So, for an isobaric sum $\Pi$ whose Satake classes have $G_2$ shape and of which the trivial representation is not a summand, the terms of the proper Levi subgroups occur only at the families of \cref{ss:cyclic-cubic}, where \cref{lem:levi-bound} bounds them: those of type $A_2$ in case (a) there, and those of the maximal torus in case (b).

\subsection{The terms of the split form}\label{ss:split-terms}
From now on $\pi$ and $\Pi$ are as in \cref{thm:reducible}, and we suppose that the trivial representation of $\GL_1(\A)$ is not a summand of $\Pi$. Let $\zeta$ and $c$ be the images of the infinitesimal character and of the family of $\pi$, and let $S$ be any set as in \cref{ss:identity}. We write $I=I_{\zeta,c}$ and $Z=S^{G_2}_{\zeta,c}$. By \cref{thm:exclusion},
\begin{equation}\label{eq:not-adjoint}
\text{$\Pi$ is not $\Ad\tau$ for any cuspidal automorphic representation $\tau$ of $\GL_3(\A)$.}
\end{equation}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:split-vanishes}
The term $S^{\SL_3}_{\zeta,c}$ vanishes, and no term of $I$ comes from the split form of $\PGSO_8$. So $Z(f^{G_2})=0$ for every test function $f$ on the twisted space of the split form.
\end{proposition}

\begin{proof}
\emph{The term of $\SL_3$.} As in \cref{ss:cyclic-cubic} (The side of $\SL_3$), the stable discrete part of $\SL_3$ at $\zeta$ and $c$ is made of the terms of its proper Levi subgroups and of its residual spectrum, of the terms of the tori of norm-one elements of the cyclic cubic extensions $E'$ of $F$, and of the trace on its cuspidal spectrum. The families of the first have images in $\GL_8$ with the trivial representation as a summand \cite[Section~3.1]{GST26}. A torus that contributes gives a Hecke character $\xi$ of $E'$ with $\Pi=\omega'\isosum\omega'^{-1}\isosum\mathrm{AI}(\xi^{\delta}/\xi)\isosum\mathrm{AI}(\xi^{\delta}/\xi)^\vee$, where $\omega'$ is a cubic character attached to $E'$ and $\delta$ generates its Galois group \cite[Proposition~3.6]{GST26}. As the trivial representation is not a summand of $\Pi$, we have $\xi^\delta\ne\xi$, so the representation of $\GL_3(\A)$ induced from $\xi$ is cuspidal and $\Pi$ is its adjoint lift (\cref{ss:cyclic-cubic}). A cuspidal automorphic representation of $\SL_3(\A)$ at $c$ has its local components in the restrictions of those of a cuspidal $\tau'$ of $\GL_3(\A)$ with $\Ad\tau'=\Pi$ \cite[Sections~6.1 and~6.4]{Gan26}, as in the proof of \cref{lem:average}. Each case contradicts our assumption or \eqref{eq:not-adjoint}.

\emph{The discrete spectrum of the split group.} Let $\Sigma$ be a discrete automorphic representation of the split group $\PGSO_8(\A)$ that contributes to $I$. Its Satake classes are $\theta$-invariant, and its lift to $\GL_8$ \cite[Proposition~3.9]{GST26} is $\Pi$ by strong multiplicity one. As in \cref{ss:cyclic-cubic}, the restriction of $\Sigma$ to $\SO_8$ contains a discrete automorphic representation \cite[proof of Proposition~3.9]{GST26}, and $\Pi=\Pi_\psi$ for its Arthur parameter $\psi=\isosum_i\pi_i[d_i]$ \cite[Theorem~1.5.2 and Corollary~3.4.3]{Art13}. By \cref{lem:exponent-forces} every $d_i$ is $1$. So $\Pi=\isosum_i\pi_i$, where the $\pi_i$ are pairwise distinct self-dual cuspidal representations of orthogonal type with trivial product of central characters, and none of them is a character, by \cref{lem:quadratic-summand}. Thus $\Sigma$ and $\Pi$ are as in \cite[Section~4]{Tak26a}, and we apply the analysis of \cite[Sections~4 and~5]{Tak26a} to the degrees of the $\pi_i$. They form a partition of $8$ into parts at least $2$, other than $(8)$ since $\Pi$ is not cuspidal. The partition $(2,2,4)$ does not occur \cite[Lemma~4.4]{Tak26a}. For $(2,2,2,2)$, $(2,3,3)$ and $(2,6)$, $\Pi$ is the adjoint lift of a representation of $\GL_3(\A)$ induced from a cubic extension of $F$, which is cuspidal \cite[Lemmas~5.1, 5.2 and~5.3, with the sentence after each]{Tak26a}. For $(3,5)$ it is the adjoint lift of its own summand of degree $3$ \cite[Lemma~5.5]{Tak26a}, and for $(4,4)$ it is the adjoint lift of a cuspidal representation of $\GL_3(\A)$ \cite[Lemma~5.10]{Tak26a}. In this last case the two summands are induced from a quadratic extension $E_0$ of $F$, and the lemma gives a projective representation $\rho$ of dimension $3$ of the Galois group of a finite Galois extension of $F$ such that $\Ad\rho$ corresponds to $\Pi$ at almost all places. By a theorem of Tate \cite[Section~6.1, Theorem~4 and its corollary]{Ser77}, the pullback of $\rho$ to $\mathrm{Gal}(\bar F/F)$ has a linear lift, and its restriction to $\mathrm{Gal}(\bar F/E_0)$ is monomial, as in the case $(2,2,2,2)$. The cuspidal representation of $\GL_3(\A_{E_0})$ that it gives is invariant under $\mathrm{Gal}(E_0/F)$, so it descends to a cuspidal representation $\tau$ of $\GL_3(\A)$ \cite[Chapter~3, Theorem~4.2]{AC89}. Then $\Ad\tau=\Pi$, since the two have the same base change to $E_0$ and none of the four summands of degree $2$ of that base change is invariant under $\mathrm{Gal}(E_0/F)$. Each case contradicts \eqref{eq:not-adjoint}.

\emph{The proper Levi subgroups.} A term $(M,\sigma,u)$ of $I$ has the family $c$, whose image in $\GL_8$ is the family of $\Pi$. By \cref{lem:levi-count} it would give $\Pi$ a trivial summand or make it an adjoint lift.

\emph{The term of $G_2$.} The term of $\SO_4$ vanishes by \cref{lem:corrections}. So \eqref{eq:stable-identity} reads $I(f)=Z(f^{G_2})$, and $I(f)=0$ if $f$ is a function on the twisted space of the split form.
\end{proof}

\subsection{The forms that are compact at a real place}\label{ss:compact-removal}
By \cref{lem:corrections}, $Z$ is the sum of the characters $\tr\sigma_S$ of the discrete automorphic representations $\sigma$ of $G_2(\A)$ that are unramified outside $S$ and whose family and infinitesimal character have the images $c$ and $\zeta$, with their multiplicities. By \cref{prop:split-vanishes} it vanishes on the transfers of the functions on the split form. For $\Pi=\Ad\tau$ the other forms do not contribute to $I$, by \cref{lem:compact-forms}, which compares infinitesimal characters at a real place. Here we have no such comparison. Instead we show that $Z$ is determined by its values on the transfers from the split form.

A test function $f=\otimes_{v\in S}f_v$ on the twisted spaces of the groups $G_z$ has, at each real place, a component on each of the two local forms, and the global forms correspond to the choices of a local form at each real place \cite[Lemma~2.15]{GST26}. So $f$ is a function on the split form when each $f_v$, for $v$ real, is supported on the split local form, and by \cref{prop:split-vanishes}
\begin{equation}\label{eq:split-support}
Z(f^{G_2})=0\quad\text{for these $f$, whatever the $f_v$ at the finite places of $S$.}
\end{equation}

Fix the functions $f_v$ at the finite places $v$ of $S$ and transfers $h_v$ of them to $G_2(F_v)$, and let $h_{\mathrm f}$ be the product of the $h_v$. Let $F_\infty$ be the product of the archimedean completions of $F$. We consider the distribution
\[
\Delta(g)=Z(g\otimes h_{\mathrm f})
\]
on $G_2(F_\infty)$. It is a finite combination of characters of irreducible representations. Indeed, $h_{\mathrm f}$ is invariant on both sides under a compact open subgroup. At each archimedean place finitely many irreducible representations have an infinitesimal character with image $\zeta_v$ \cite[Lemma~2.8(1) and proof of Theorem~3.8]{GST26}, and we choose a type of the maximal compact subgroup in each of them. The $\sigma$ with $\tr\sigma_S(g\otimes h_{\mathrm f})\ne0$ for some $g$ are then detected at one Hecke type, so they are finitely many \cite[Lemma~4.1]{Art88}. Moreover $Z$ is stable, so $\Delta$ vanishes on $g=\otimes_{v\mid\infty}g_v$ whenever the stable orbital integrals of one $g_v$ vanish. As in the proof of \cref{lem:finite-expansion}(a), $\Delta$ lies in the tensor product over the archimedean places of the spaces of stable virtual characters of the groups $G_2(F_v)$, and
\[
\Delta=\sum_jk_jP_j
\]
for finitely many distinct products $P_j=\otimes_{v\mid\infty}\Theta_{\phi_{j,v}}$ of the stable characters of \cref{ss:quoted} and scalars $k_j$. Nothing is known about the signs of the $k_j$.

By \eqref{eq:split-support} the transfer of $\Delta$ to the twisted spaces of the split form, in the sense of \cref{ss:quoted}, is zero. By \cref{lem:disjoint}, applied at the archimedean places, the transfers of the $P_j$ to the split form are linearly independent: that of $P_j$ involves only the tuple of the standard parameters $1\oplus(\std\circ\phi_{j,v})$, which determines the $\phi_{j,v}$. So every $k_j$ is zero and $\Delta=0$. In particular $\Delta$ vanishes on the transfers of the functions on the forms that are compact at a real place, and therefore
\begin{equation}\label{eq:all-forms}
Z(f^{G_2})=0\quad\text{for every test function $f=\otimes_{v\in S}f_v$ on the twisted spaces of the groups $G_z$.}
\end{equation}

\begin{proof}[End of the proof of \cref{thm:reducible}]
We apply the global vanishing theorem \cite[Theorem~2.17]{GST26}, as in the proof of \cite[Theorem~3.8]{GST26}, to the distribution $\sum_\sigma m(\sigma)\tr\sigma$ on $G_2(\A)$, the sum over all discrete automorphic representations $\sigma$ of $G_2(\A)$ whose family and infinitesimal character have the images $c$ and $\zeta$, and to the zero distributions on $\SO_4$ and $\SL_3$. Its coefficients are not negative, and it is stable, since on the test functions that are the unit of the spherical Hecke algebra outside a set $S$ as in \cref{ss:identity} it is $Z$ (\cref{lem:corrections}), and every test function is a finite sum of such functions. The group $G_2$ is semisimple and carries the identity auxiliary extension, the condition on infinitesimal characters holds by the choice of $\zeta$, and finitely many $\sigma$ are detected at each Hecke type \cite[Lemma~4.1]{Art88}. A decomposable test function on the adelic twisted spaces is the unit of the spherical Hecke algebra outside a finite set of places, which we enlarge to a set $S$ as in \cref{ss:identity}. The value of the distribution at its transfer is then $Z(f^{G_2})$ for this $S$ and the product $f$ of its components in $S$, since the representations ramified outside $S$ have trace zero, and this value is zero by \eqref{eq:all-forms}, which holds for every such $S$. The theorem gives $m(\sigma)=0$ for all $\sigma$. But $\pi$ is one of them, and $m(\pi)>0$. So the trivial representation is a summand of $\Pi$.
\end{proof}

\subsection{A lift to the split form}\label{ss:split-lift}
In \cref{thm:GST}(a) the form $G_z$ is not specified. The argument of \cref{ss:compact-removal} shows that the split form always carries a weak lift in the sense of \cite[Definition~3.1]{GST26}, by an automorphic representation that need not be discrete.

\needspace{4\baselineskip}
\begin{corollary}\label{cor:split-lift}
Let $\pi$ be a discrete automorphic representation of $G_2(\A)$, and let $\zeta$ and $c$ be the images under $\varsigma$ of the infinitesimal character and of the family of $\pi$. Then there is an automorphic representation $\Sigma$ of the split group $\PGSO_8(\A)$ with family $c$ and infinitesimal character $\zeta$.
\end{corollary}

\begin{proof}
Suppose that there is none. We take the stable identity \eqref{eq:stable-identity} at $\zeta$ and $c$ for test functions $f$ on the twisted space of the split form, and show that every term but that of $G_2$ vanishes, whether or not the trivial representation is a summand of the lift of $\pi$.

On the twisted side, a discrete automorphic representation of the split group $\PGSO_8(\A)$ with family $c$ and infinitesimal character $\zeta$ would be such a $\Sigma$. So would an irreducible constituent of the representation induced from the representation $\sigma$ of a triple $(M,\sigma,u)$ as in \cref{ss:levi-count}: it is automorphic \cite[Proposition~2]{Lan79}, and its family and infinitesimal character are the images of those of $\sigma$. So $I_{\zeta,c}(f)=0$.

On the other side, the terms of $S^{G_2}_{\zeta,c}$, $S^{\SO_4}_{\zeta,c}$ and $S^{\SL_3}_{\zeta,c}$ other than the traces on the discrete spectra of $G_2$, $\SO_4$ and $\SL_3$ come, through the recursive definition of the stable terms, from automorphic representations of the proper Levi subgroups of $G_2$, $\SO_4$ and $\SL_3$, of the endoscopic groups $\SO_4$ and $\PGL_3$ of $G_2$ and of the endoscopic tori of $\SO_4$ and $\SL_3$. Each of these has a weak lift to the split group $\PGSO_8$ with the same images \cite[Proposition~3.7]{GST26}, so these terms vanish. The twisted endoscopic datum $\SO_4$ factors through $G_2$ \cite[Section~3.1]{GST26}, so the discrete spectrum of $\SO_4$ at $\zeta$ and $c$ vanishes in the same way \cite[Proposition~3.7(2)]{GST26}. A residual representation of $\SL_3(\A)$ is a constituent of a representation induced from an automorphic representation of a proper Levi subgroup whose family and infinitesimal character have the same images \cite[Lemma~1 and Proposition~2]{Lan79}, and that representation has such a lift \cite[Proposition~3.7(1)]{GST26}. A cuspidal representation $\sigma'$ of $\SL_3(\A)$ at $\zeta$ and $c$ lies in the restriction of a cuspidal representation $\tau$ of $\GL_3(\A)$, which we may take unitary. By \cite[Theorem~3.8]{GST26} it has a weak lift $\Sigma'$ to some $G_z$; the family of $\Sigma'$ is $c$, which lies over the family of $\Ad\tau$, and its infinitesimal character is $\zeta$, so $G_z$ is split by \cref{lem:adjoint-type}(a), against our assumption.

So $S^{G_2}_{\zeta,c}$ is the sum $\sum_\sigma m(\sigma)\tr\sigma_S$ of \cref{lem:corrections}, and it vanishes on the transfers of the test functions on the split form. These are the two facts that \cref{lem:corrections} and \cref{prop:split-vanishes} give in \cref{ss:compact-removal} and in the end of the proof of \cref{thm:reducible}, and the rest of that argument applies unchanged. It gives $m(\pi)=0$, a contradiction.
\end{proof}
\section{Proof of the transfer for the split group}\label{sec:proof}

\Cref{thm:reducible} leaves the lifts that are cuspidal. There are none. The proof uses \cref{thm:descent} and the case of \cref{thm:exclusion} without a cubic self-twist (\cref{thm:takanashi,ss:noncyclic}).

\needspace{4\baselineskip}
\begin{corollary}\label{cor:noncuspidal-eight}
Let $F$ be a number field and let $\pi$ be a discrete automorphic
representation of the split group $G_2(\A)$. There is no cuspidal
automorphic representation $\Pi$ of $\GL_8(\A)$ such that
$c(\Pi_v)=1\oplus\std(c(\pi_v))$ for almost all finite places $v$ of $F$.
In particular the weak lift of $\pi$ in \cref{thm:GST}(b) is not cuspidal.
\end{corollary}
\begin{proof}
Suppose that such a $\Pi$ exists. At almost all $v$ the eigenvalues of $c(\Pi_v)$
are those of \eqref{eq:shape} for some $a,b\in\C^\times$, hence those of
$\Ad(\operatorname{diag}(ab,b,1))$. As the classes are semisimple,
\cref{thm:descent} gives a cuspidal automorphic representation $\tau$
of $\GL_3(\A)$ with $c(\Pi_v)=\Ad(c(\tau_v))$ for almost all $v$.
By \cite[Corollary~3.11]{GST26} and strong multiplicity one
\cite[Theorem~4.4]{JS81}, $\Pi=\Ad\tau$. The same uniqueness identifies
$\Pi$ with the lift of $\pi$ in \cref{thm:GST}(b). As $\Ad\tau=\Pi$ is cuspidal, no character is a summand of it, so $\tau\otimes\omega\not\cong\tau$ for every character $\omega\ne1$ by the criterion at the head of \cref{sec:exclusion}, and $\pi$ contradicts the case of \cref{thm:exclusion} proved in \cref{ss:noncyclic}.
\end{proof}

We now prove \cref{thm:main}. Let $\pi$ be a discrete automorphic representation of $G_2(\A)$ and $\Pi$ its lift to $\GL_8$ (\cref{thm:GST}). By \cref{cor:noncuspidal-eight}, $\Pi$ is not cuspidal, so the trivial representation of $\GL_1(\A)$ is a summand of $\Pi$ by \cref{thm:reducible}. Removing one copy of it leaves an isobaric automorphic representation $\Pi_7$ of $\GL_7(\A)$ with $\Pi=1\isosum\Pi_7$, and $c(\Pi_{7,v})=\std(c(\pi_v))$ for almost all $v$, since $c(\Pi_v)=1\oplus\std(c(\pi_v))$. This proves \cref{thm:main}.

\needspace{3\baselineskip}
\begin{remark}\label{rem:infinitesimal-seven}
The sum $\Pi_7$ of \cref{thm:main} is a weak lift
of $\pi$ with respect to $\std$ in the sense of
\cite[Definition~3.1]{GST26}. At each archimedean place $v$, the
infinitesimal character of an isobaric sum is the multiset union of
those of its twisted cuspidal summands, by normalized induction
\cite[Section~2.5]{Shi24}. Thus $\Pi=1\isosum\Pi_7$ gives
$\zeta(\Pi_v)=\{0\}\sqcup\zeta(\Pi_{7,v})$, separately for each
embedding at a complex place. By \cite[Corollary~3.10]{GST26} this
is $\{0\}\sqcup\std(\zeta(\pi_v))$. Cancelling one occurrence of
zero gives the required equality.
\end{remark}
\section{The other forms of \texorpdfstring{$G_2$}{G₂}}\label{sec:forms}

We prove \cref{thm:intro-forms,thm:forms}. The group $G_2$ has no outer automorphism, so the forms of $G_2$ over $F$ are inner. They are the automorphism groups of the octonion algebras over $F$. A form $J$ is split at every finite place and split or compact at every real place. If $J$ is not split, it is anisotropic over $F$, and the set of the real places at which it is compact is not empty; we call them the compact places of $J$. For split $J$, \cref{thm:forms} is \cref{thm:main}. From now on $J$ is not split, $G_2$ is the split form, and $\pi'$ is an irreducible summand of $L^2(J(F)\backslash J(\A))$.

The proof has two steps. A comparison of the stable trace formulas of $J$ and of $G_2$ shows that the Satake classes of $\pi'$ are those of a discrete automorphic representation of $G_2(\A)$, or come from the endoscopic group $\SO_4$, or from one of the endoscopic tori of $\SO_4$. This is \cref{prop:trichotomy}, which gives \cref{thm:intro-forms} and takes up \cref{ss:endoscopic,ss:comparison}. Then \cref{ss:other-lifts} gives the transfer to $\GL_7$ in each of the three cases.

Take $S$ as in \cref{thm:intro-forms}. Write $c$ for the family of
Satake classes of $\pi'$ outside $S$, in $G_2(\C)$, and $\zeta$ for
its infinitesimal character. In \cref{prop:trichotomy} and its proof
a family records unramified classes at every $v\notin S$, with
equality at every such place. In (c) we also require $E/F$ to be
unramified outside $S$.
Infinitesimal characters are compared as follows. The group $\SO_4(\C)$ is the centralizer in $G_2(\C)$ of an element of order $2$, and its diagonal torus $\hat T$ is a maximal torus of $G_2(\C)$ and the dual torus of the tori $T_E\times T_E$ below, by the $L$-embeddings fixed in \cref{ss:endoscopic}. At an embedding of $F$ in $\C$, the infinitesimal character of a representation of $J$ or of $G_2$ is an orbit of the Weyl group of $G_2(\C)$ in $X_*(\hat T)\otimes\C$, that of a representation of $\SO_4$ is an orbit of the Weyl group of $\SO_4(\C)$, and that of a character of $T_E\times T_E$ is an element.

\needspace{8\baselineskip}
\begin{proposition}\label{prop:trichotomy}
Let $J$, $\pi'$, $c$ and $\zeta$ be as above. One of the following holds.
\begin{enumerate}
\item There is a discrete automorphic representation of $G_2(\A)$ with family $c$ and infinitesimal character $\zeta$.
\item There is a discrete automorphic representation $\sigma$ of the split group $\SO_4(\A)$ whose family has image $c$ under the inclusion $\SO_4(\C)\subset G_2(\C)$ and whose infinitesimal character, at each embedding of $F$ in $\C$, is contained in $\zeta$.
\item There are a quadratic extension $E$ of $F$, unramified outside $S$, with torus $T_E$ of elements of norm one, and a character of $(T_E\times T_E)(F)\backslash(T_E\times T_E)(\A)$ whose family has image $c$ and whose infinitesimal character, at each embedding of $F$ in $\C$, lies in $\zeta$.
\end{enumerate}
\end{proposition}

The three cases need not exclude each other, and we do not decide whether (b) or (c) holds for some $\pi'$ for which (a) fails. For $F=\Q$, level one and $J$ compact at the real place, Chenevier and Renard describe the discrete spectrum of $J$ by Arthur's conjectures, with the families of (b) among its endoscopic cases \cite[Section~8.4]{CR15}, and Dalal compares the trace formulas of $G_2$ and $J$, with the endoscopic group $\SO_4$, to describe the quaternionic representations of $G_2(\A)$ through those of $J(\A)$ and pairs of modular forms \cite[Proposition~8.1.1 and Corollary~8.2.1]{Dal24}.

\subsection{Endoscopic groups and the fundamental lemma}\label{ss:endoscopic}
The dual group $G_2(\C)$ is simply connected with trivial center, so the centralizer of a semisimple element $s$ is connected, the Galois action in an endoscopic datum with this $s$ is inner, and the datum is elliptic exactly when the centralizer is semisimple of rank $2$. Up to conjugacy such $s$ are the identity, an element of order $3$ with centralizer $\SL_3(\C)$, whose roots are the long roots, and an element of order $2$ with centralizer $\SO_4(\C)=(\SL_2(\C)\times\SL_2(\C))/\mu_2$, the factors belonging to a long and a short root, so the elliptic endoscopic groups of $J$ and of $G_2$ are $G_2$, the split group $\PGL_3$ and the split group $\SO_4$ \cite[Section~3.1.2]{GST26}. The group $\PGL_3$ has no proper elliptic endoscopic group, and those of $\SO_4$ are the tori $T_E\times T_E$ of \cref{prop:trichotomy}(c) \cite[Section~1.2]{Art13}, \cite[Section~3.1.3]{GST26}.

We fix these representatives with their $L$-embeddings. For $G_2$, $\PGL_3$ and $\SO_4$ the dual group is the centralizer of $s$, which is connected, so the $L$-group is a direct product with $W_F$, and the embedding is the inclusion times the identity of $W_F$. For $T_E\times T_E$, whose dual torus is the diagonal torus $\hat T$ of $\SO_4(\C)$, the elements of $\SO_4(\C)$ that invert $\hat T$ form a coset $\hat Tn$, with $n$ as in \cref{lem:GL7-transfers}\textup{(b)}, and the embedding is the one given there.

We use the stabilization of the discrete part of the trace formula \cite[(21.19) and Corollary~29.10]{Art05} for $J$, $G_2$ and $\SO_4$, refined by infinitesimal characters and families as in \cite[Section~2.4]{Shi24}. The refinement is obtained there by an induction over the elliptic endoscopic groups, phrased in terms of the semisimple rank \cite[Sections~1.4 and~2.4, after (2.4.4)]{Shi24}. We induct on the dimension instead, which drops from $14$ to $8$ or $6$ and from $6$ to $2$; indeed, $\PGL_3$ and $\SO_4$ have the same semisimple rank as $G_2$.

The stabilization needed here requires only the standard fundamental lemma. Arthur's stabilization \cite{Art02} depends, at the places outside a finite set, on his Conjecture~5.1, the weighted fundamental lemma, for a set of unramified groups attached to the group in question: at a finite place $v$, the groups obtained from it over $F_v$ by passage to unramified endoscopic groups, to unramified extensions of the base field and to connected centralizers of rational semisimple elements $c$ for which
$\det(1+t-\Ad(c))$ has integral coefficients and its lowest non-zero
coefficient is a unit \cite[Sections~1 and~5]{Art02}, any number of times. We call it the set attached to the group over $F_v$. Chaudouard and Laumon prove the weighted fundamental lemma for Lie algebras
in equal characteristic prime to the order of the Weyl group, when the group
and the elliptic endoscopic group of the Levi subgroup are split
\cite{CL10}, \cite[Sections~1.2 and~1.4, Th\'eor\`eme~19.1.1]{CL12}, and the set attached to $G_2$ contains groups that are not split (compare \cref{ss:sources}). For this set the conjecture reduces to the standard fundamental lemma. The weighted identities enter through the proper elliptic endoscopic data of the proper Levi subgroups: for a Levi subgroup $M$ and the endoscopic datum $M$ of $M$ itself, the identity of the conjecture is the inductive definition of the stable weighted orbital integral, and for $M$ equal to the group the identities are the standard fundamental lemma. So the conjecture follows from the standard fundamental lemma when no proper Levi subgroup has a proper elliptic endoscopic datum, as Arthur observes after stating it \cite[Section~5]{Art02}. For the set attached to $G_2$ this is the next lemma.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:no-weighted}
Let $v$ be a finite place. In every group of the set attached to $G_2$ over $F_v$, every proper Levi subgroup is a torus or a split group $\GL_2$. Such a Levi subgroup has no proper elliptic endoscopic datum.
\end{lemma}

\begin{proof}
Let $X$ be the character lattice of a maximal torus of $G_2$. Each of the three operations keeps the lattices $X$ and $X^\vee$ and selects a set of roots with their coroots: a centralizer keeps some roots, an endoscopic group has as coroots some of the roots of the dual group, and so as roots some of the roots of the group, and an extension of the field changes nothing. So every group in the set has rank $2$, and its roots and coroots are roots and coroots of $G_2$, which are primitive vectors of $X$ and $X^\vee$. Let $M$ be a proper Levi subgroup, over $F_v$, of a group $G_1$ in the set, and suppose $M$ is not a torus. Then $M$ has semisimple rank $1$ and $G_1$ has semisimple rank $2$, so $G_1$ is semisimple. The group $G_1$ is quasi-split, and $M$ corresponds to one of its two simple roots, so the Frobenius element fixes both simple roots. They span $X\otimes\Q$, so the maximal torus is split and $M$ is split. Let $\alpha$ be the root of $M$. Since $\alpha$ is primitive it is part of a basis $\alpha,y$ of $X$. Since $\alpha^\vee$ is primitive and $\langle\alpha,\alpha^\vee\rangle=2$, the integer $\langle y,\alpha^\vee\rangle$ is odd, and after adding a multiple of $\alpha$ to $y$ it is $-1$. This is the root datum of $\GL_2$. A torus has no proper endoscopic datum, and the centralizers of semisimple elements of $\GL_2(\C)$ are Levi subgroups, so $\GL_2$ has no proper elliptic one.
\end{proof}

For the groups of the set we use the standard fundamental lemma with
trivial automorphism and character. For
\cite[Assumption~5.2(1)]{Art02} we also need the standard fundamental
lemma for Lie algebras outside an auxiliary finite set $V_{\rm fund}$
containing $S$. This set may be larger than $S$, and $S$ does not grow
with it: we may enlarge $V_{\rm fund}$ without changing $S$, since
\cite[Corollary~29.10]{Art05} applies to arbitrary adelic Hecke
functions. Outside $V_{\rm fund}$ the lemma for Lie algebras holds by
\cite[Theorem~1]{Ngo10} and
\cite[Sections~1.1 and~1.4, Corollary~9.3]{Wal06}, since the root
data have rank two and the bounds on the residue characteristic are
uniform. For the groups themselves, transfer exists in every residue
characteristic \cite[Section~1.2]{LMW18}, and for unramified data
spherical transfer
is restriction under Satake in every residue characteristic
\cite[Sections~1.3 and~2.8, Theorem~2]{LMW18},
\cite[Section~2.2]{LW17}. For $\SO_4$ a torus datum ramified outside
$S$ gives zero on functions spherical outside $S$
\cite[after (2.4.4)]{Shi24}. Thus we refine the identity \eqref{eq:refined} below using the
full spherical Hecke algebra at every $v\notin S$, including those
in $V_{\rm fund}$. To isolate $c$, for each other contributing image
family we choose
a place where it differs from $c$ and a spherical function taking
values one at $c_v$ and zero at the other class under Satake. The
product of these finitely many operators isolates $c$ on both sides.

\subsection{The comparison}\label{ss:comparison}
For a group $H$ among $J$, $G_2$, $\PGL_3$, $\SO_4$ and $T_E\times T_E$, we write $I^H_{\zeta,c}$ for the part of the discrete part of the trace formula of $H$ that belongs to the infinitesimal characters and families with image $(\zeta,c)$, and $S^H_{\zeta,c}$ for the corresponding stable part. For a fixed Hecke type at the places of $S$ \cite[Definition~1.10]{GST26} and a fixed $\zeta$ only finitely many families $c$ contribute, the operators chosen at the end of \cref{ss:endoscopic} isolate each of them, and the refined stabilization reads
\begin{equation}\label{eq:refined}
I^H_{\zeta,c}(f)=\sum_{H'}\iota(H,H')\,S^{H'}_{\zeta,c}(f^{H'}),
\end{equation}
the sum over the elliptic endoscopic groups $H'$ of $H$, with positive constants $\iota(H,H')$ and $\iota(H,H)=1$ for quasi-split $H$ \cite[(2.4.5)]{Shi24}. Here $f^{H'}$ is a transfer of $f$ to $H'$.

At a compact place $v_0$ of $J$ let $V_\lambda$ be the representation $\pi'_{v_0}$ of the compact group $J(F_{v_0})$, of highest weight $\lambda$, so that $\zeta_{v_0}$ is the Weyl orbit of $\lambda+\rho$, with $\rho$ the half-sum of the positive roots. It is regular. Let $h_{v_0}(g)=\dim(V_\lambda)\tr(eV_\lambda(g^{-1}))$ for an orthogonal projector $e$ of rank one on $V_\lambda$, the Haar measure having mass $1$. This function acts on $V_\lambda$ by $e$ and by zero on the other irreducible representations, and $h_{v_0}=h_{v_0}^\dagger=h_{v_0}*h_{v_0}$, where $h^\dagger(g)=\overline{h(g^{-1})}$. At the other places of $S$ choose $h_v$ so that $h=\otimes_vh_v$, completed by the units of the spherical Hecke algebras outside $S$, acts on $\pi'$ by a non-zero operator. Since $J$ is anisotropic, $I^J_{\zeta,c}$ is the trace on the part of $L^2(J(F)\backslash J(\A))$ that belongs to $(\zeta,c)$, and
\[
I^J_{\zeta,c}(h^\dagger*h)>0 .
\]

\needspace{4\baselineskip}
\begin{lemma}\label{lem:pgl3-term}
The transfer of $h^\dagger*h$ to $\PGL_3$ vanishes. The transfer of $h^\dagger*h$ to $G_2$ is represented by a function $f_0$ whose transfer to $\PGL_3$ vanishes.
\end{lemma}

\begin{proof}
Let $v_0$ be a compact place of $J$. Every maximal torus of $J(F_{v_0})$ is anisotropic, and every maximal torus of $\PGL_3(\mathbb{R})$ has positive split rank, being the quotient by $\mathbb{R}^\times$ of the units of an \'etale cubic algebra. So no strongly regular element of $\PGL_3(\mathbb{R})$ matches an element of $J(F_{v_0})$, and the transfer of $h_{v_0}$ vanishes. On $G_2(F_{v_0})$ we take the average of the pseudo-coefficients \cite{CD90} of the three discrete series representations with infinitesimal character $\lambda+\rho$. The orbital integrals of $h_{v_0}$ are the values of the character of $V_\lambda$ at $g^{-1}$, and the stable orbital integrals of this average at elliptic elements are the same up to a positive constant: the sign of Kottwitz \cite[pp.~289 and 295--296]{Kot83} is $(-1)^{4-0}=1$, where $4$ and $0$ are half the dimensions of the symmetric spaces of $G_2(\mathbb{R})$ and of the compact group $J(F_{v_0})$; compare the averaged function of \cite[(2.4.1) to~(2.4.3)]{KS23}. The orbital integrals of the pseudo-coefficients vanish at the regular semisimple elements that are not elliptic \cite[Theorem~6.4 and~(6.3)]{Art89}. So the average is a transfer of $h_{v_0}$ up to a positive constant, and an element of $G_2(F_{v_0})$ that matches an element of $\PGL_3(\mathbb{R})$ is not elliptic. At the places of $S$ where $J$ is split, $f_0$ has the same components as $h^\dagger*h$.
\end{proof}

\begin{proof}[Proof of \cref{prop:trichotomy}]
Apply \eqref{eq:refined} to $J$ and $h^\dagger*h$. By \cref{lem:pgl3-term} the term of $\PGL_3$ vanishes, so $S^{\SO_4}_{\zeta,c}$ or $S^{G_2}_{\zeta,c}(f_0)$ is not zero. In the second case apply \eqref{eq:refined} to $G_2$ and $f_0$: again the term of $\PGL_3$ vanishes, so $I^{G_2}_{\zeta,c}$ or $S^{\SO_4}_{\zeta,c}$ is not zero. If $S^{\SO_4}_{\zeta,c}$ is not zero, apply \eqref{eq:refined} to $\SO_4$: then $I^{\SO_4}_{\zeta,c}$ is not zero, or $S^{T_E\times T_E}_{\zeta,c}=I^{T_E\times T_E}_{\zeta,c}$ is not zero for some $E$, which is case (c).

It remains to see that a non-zero $I^H_{\zeta,c}$, for $H=G_2$ or $H=\SO_4$, comes from the discrete spectrum. The other terms of the discrete part are attached to a proper Levi subgroup $M$ of $H$, a discrete automorphic representation of $M(\A)$ and an element $s$ of the relative Weyl group of $M$ that fixes this representation and has no non-zero fixed vector on $\mathfrak{a}_M$. At a compact place $v_0$ of $J$ the infinitesimal character of the representation of $M(F_{v_0})$ is then fixed by the product of a representative of $s$ and an element of the Weyl group of $M$, and this product is not the identity, since it acts on $\mathfrak{a}_M$ as $s$. But this infinitesimal character represents $\zeta_{v_0}$, in the orbit of $\lambda+\rho$ under the Weyl group of $G_2$, which contains that of $\SO_4$. It is regular, so its stabilizer is trivial. Hence these terms vanish, and we are in case (a) or (b).

The parts $I^H_{\zeta,c}$ and $S^H_{\zeta,c}$ belong to the pairs of an infinitesimal character and a family of $H$ whose image is $(\zeta,c)$ under the $L$-embedding of \cref{ss:endoscopic} \cite[Section~2.4]{Shi24}. On infinitesimal characters this image is the orbit under the Weyl group of $G_2(\C)$ of the same element of $X_*(\hat T)\otimes\C$ \cite[Section~1.4]{Shi24}; for $T_E\times T_E$ this holds because at an archimedean place the subgroup $\C^\times$ of the Weil group lies in $W_E$, which the embedding of \cref{ss:endoscopic} sends to $1$ in $\SO_4(\C)$. So in each case the representation found has the infinitesimal character stated.
\end{proof}

\subsection{The transfers to \texorpdfstring{$\GL_7$}{GL₇}}\label{ss:other-lifts}
We give in each case of \cref{prop:trichotomy} an isobaric automorphic representation $\Pi_7$ of $\GL_7(\A)$ with $c(\Pi_{7,v})=\std(c_v)$ for almost all $v$. This proves \cref{thm:forms}. Here isobaric sums may have non-zero exponents.

In case (a) this is \cref{thm:main}.

In cases (b) and (c) it is given by \cref{lem:GL7-transfers}, applied to $\sigma$ and to the character of case (c), with the $L$-embedding of \cref{ss:endoscopic}.
\section{The parameter of the transfer}\label{sec:landing}

This section proves \cref{thm:landing}. Until \cref{ss:landing-forms}, $\pi$ is a discrete automorphic representation of $G_2(\A)$, with lift $\Pi=1\isosum\Pi_7$ \pacref{thm:main}, and $\varphi_7$ is the parameter of $\Pi_7$, so that $\varphi_\Pi=1\oplus\varphi_7$ by \eqref{eq:parameter}. We have to conjugate $\varphi_7$ into $\std(G_2(\C))$. There are two routes, according to the automorphic representation $\Sigma$ of a form $G_z$ of $\PGSO_8$ from which $\Pi$ is obtained \pacrefp{thm:GST}{(a)}.

If $G_z$ is not split, or $\Sigma$ is cuspidal, then $\Pi$ is the isobaric sum $\Pi_\psi$ of a discrete Arthur parameter $\psi$ of $\SO_8$ \pacref{lem:SO8-parameter}. Then $\varphi_7$ preserves a quadratic form (\cref{ss:orthogonal}), its image $\Gamma$ acts semisimply, and every element of $\Gamma$ has the eigenvalues of an element of $\std(G_2(\C))$. Chenevier's theorem (\cref{thm:chenevier}) lists the subgroups of $\SO_7(\C)$ with these properties: those that lie in no conjugate of $\std(G_2(\C))$ fall under the three cases (b), (c) and (d) of \cref{thm:chenevier}, in each of which the image preserves a totally isotropic subspace of dimension two or three. The image of $\varphi_7$ can preserve such a subspace, because the exponents of $\Pi$ need not vanish: for the trivial representation of $G_2(\A)$ the characters $\|\cdot\|$, $\|\cdot\|^2$, $\|\cdot\|^3$ in $\varphi_7$ span a totally isotropic subspace of dimension $3$. But in the three cases the exponents vanish, the summands of $\Pi_\psi$ are then pairwise distinct and self-dual, and a representation with such constituents preserves no non-zero totally isotropic subspace (\cref{prop:landing-cuspidal}).

If $G_z$ is split and $\Sigma$ is not cuspidal, the second route does not use the classification in $\SO_7(\C)$. By \cite[Proposition~2]{Lan79}, $\Sigma$ comes from a cuspidal representation of a proper Levi subgroup, whose parameter gives a homomorphism $\Phi$ from $L_F$ to $\Spin_8(\C)$ (\cref{prop:levi-parameter}). By triality the vector representation and a half-spin representation of $\Spin_8(\C)$ both restrict to $1\oplus\varphi_7$ along $\Phi$. So the image of $\Phi$ lies in a group $\Spin_7(\C)$ and fixes a non-isotropic vector of its spin representation, whose stabilizer is a conjugate of $G_2(\C)$ (\cref{prop:landing-induced}).

The forms that are not split are treated in \cref{ss:landing-forms}, through the three cases of \cref{prop:trichotomy}. The uniqueness is \cref{prop:uniqueness}. For the automorphic representations of the split group that are not cuspidal, \cref{ss:levis} writes the homomorphism down from the inducing data, and ends the proof of \cref{thm:landing}.

\subsection{Subgroups of \texorpdfstring{$\SO_7$}{SO₇} whose elements have \texorpdfstring{$G_2$}{G₂} shape}\label{ss:chenevier}
Let $V_7$ be a complex quadratic space of dimension $7$. A \emph{$G_2$-subgroup} of $\SO(V_7)$, or of $\GL_7(\C)$, is a conjugate of $\std(G_2(\C))$, and a representation of dimension $7$ \emph{lies in a $G_2$-subgroup} if its image does. An element $g$ of $\GL_7(\C)$ \emph{has $G_2$ shape} if $1\oplus g$ has $G_2$ shape in $\GL_8(\C)$ in the sense of \eqref{eq:shape}, that is, if its eigenvalues, with multiplicity, are $1,a,a^{-1},b,b^{-1},ab,(ab)^{-1}$ for some $a,b\in\C^\times$; in the terms of \cite[Definition~2.15]{Che19}, its characteristic polynomial is of type $G_2$. Every element of a $G_2$-subgroup has $G_2$ shape. As in \cite[Definition~1.9]{Che19}, the \emph{Witt index} of a subgroup $\Gamma$ of $\SO(V_7)$ is the largest dimension of a totally isotropic subspace of $V_7$ stable under $\Gamma$.

\needspace{4\baselineskip}
\begin{theorem}[Chenevier {\cite[Theorem~4.18, with Propositions~4.7, 4.12 and~4.16(ii) and Remark~4.13]{Che19}}]\label{thm:chenevier}
Let $\Gamma\subset\SO(V_7)$ be a subgroup that acts semisimply on $V_7$ and all of whose elements have $G_2$ shape. Then exactly one of the following holds.
\begin{enumerate}
\item $\Gamma$ lies in a $G_2$-subgroup of $\SO(V_7)$.
\item $\Gamma$ is isomorphic to $\GL_2(\Z/3)$ or to $\SL_2(\Z/3)$. In the first case $V_7\cong c\oplus h\oplus p\oplus p^\vee$, where $c$ is the character of order $2$, $h$ is the irreducible representation of dimension $2$ of the quotient $S_3$, and $p$ is faithful of dimension $2$, with determinant $c$. In the second case $V_7\cong1\oplus\eta\oplus\eta^{-1}\oplus u\oplus u$, where $\eta$ is a character of order $3$ and $u$ is the irreducible representation of dimension $2$ and determinant $1$.
\item $\Gamma\cong\Z/2\times\Z/4$, and $V_7$ is the sum of the seven non-trivial characters of $\Gamma$.
\item $\Gamma$ is the image of a non-abelian subgroup $\Gamma'$, not dihedral of order $8$, of the group of similitudes of a quadratic plane $P$ with similitude factor $\mu=\pm1$, on which $\mu$ is not trivial, and $V_7\cong P\oplus P^\vee\oplus\epsilon\oplus\mu\oplus\epsilon\mu$ with $\epsilon=\det P$.
\end{enumerate}
If the Witt index of $\Gamma$ is at most $1$, then \textup{(a)} holds.
\end{theorem}

This is \cite[Theorem~4.18]{Che19} over $\C$, where semisimplicity on $V_7$ suffices for the assumption (S) of \cite{Che19} by \cite[Proposition~4.16(ii)]{Che19}, with the embeddings in (b) and (d) described by their modules on $V_7$ \cite[Propositions~4.7 and~4.12, Remark~4.13 and Corollary~1.11]{Che19}. In (b), (c) and (d) the Witt index is $2$ or $3$ \cite[p.~127]{Che19}, which gives the last assertion. In these three cases every irreducible constituent of $V_7$ has a determinant of finite order: in (b) and (c) the group is finite, and in (d) the characters $\epsilon$ and $\mu$ have order at most $2$ and $\det P^\vee=\epsilon$.

The proof of \cref{thm:chenevier} for a group of Witt index $0$ passes through \cite[Lemma~4.36]{Che19}. In that proof, on the kernel of the quadratic character there, $V_7=1\oplus U\oplus U'$ with $U$ and $U'$ irreducible of dimension three and not isomorphic, and $U'$ is dual to $U$, which is drawn there from \cite[Lemma~4.31]{Che19}, a statement on constituents of non-trivial determinant. For constituents of trivial determinant we use \cref{lem:dual-constituents} in its place, applied to this kernel, whose action on $V_7$ is semisimple and whose elements still have $G_2$ shape. The lemma gives the duality for either determinant.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:dual-constituents}
Let $\Gamma_0\subset\SO(V_7)$ be a subgroup that acts semisimply on $V_7$ and all of whose elements have $G_2$ shape. Suppose that $V_7=1\oplus U\oplus U'$ as a representation of $\Gamma_0$, with $U$ and $U'$ irreducible of dimension three and not isomorphic. Then $U'$ is dual to $U$.
\end{lemma}

\begin{proof}
If $U$ and $U'$ are not dual to each other, both are self-dual, with the same determinant $d$, of order dividing two. Then $\Lambda^2U\simeq U\otimes d$, and likewise for $U'$. Neither mixed summand of $\Lambda^3(U\oplus U')$ has invariants, since $U'\simeq U\otimes d$ would give $d=d^4=1$ and hence $U'\simeq U$, and $\Lambda^2(U\oplus U')$ has none either. So $\Lambda^3V_7$ has at most two independent invariants, whereas $V_7\oplus\Sym^2V_7$ has four, one from the fixed line and one from the symmetric square of each of the three summands. This contradicts \cite[Proposition~4.16(ii) and (4.3)]{Che19}.
\end{proof}

The following lemma passes from eigenvalues in $\std$ to conjugacy classes of $G_2(\C)$. It is used in \cref{cor:landing-split}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:G2-classes}
Two semisimple elements of $G_2(\C)$ with the same characteristic polynomial in $\std$ are conjugate in $G_2(\C)$.
\end{lemma}

\begin{proof}
Semisimple elements of $G_2(\C)$ are conjugate to elements $t,t'$ of a maximal torus $T$, and they are conjugate in $G_2(\C)$ exactly when $t'$ lies in the orbit of $t$ under the Weyl group $W$. The characters of the finite-dimensional representations restrict to $T$ as the $W$-invariant regular functions, which separate the $W$-orbits since $W$ is finite, and for $G_2$ they are polynomials in the characters of its two fundamental representations, $\std$ and the adjoint representation $\Ad$. Since $\Lambda^2\std\cong\std\oplus\Ad$, the characteristic polynomial of $\std(t)$ determines the traces of $t$ in $\std$ and in $\Ad$.
\end{proof}

\subsection{An invariant quadratic form}\label{ss:orthogonal}
Let $\psi=\isosum_i\pi_i[d_i]$ be a discrete Arthur parameter of $\SO_8$, as in \acref{ss:lift}: the $\pi_i$ are self-dual unitary cuspidal automorphic representations, of orthogonal type if $d_i$ is odd and of symplectic type if $d_i$ is even, and $\Pi_\psi$ is the isobaric sum of the representations $\pi_i|\det|^{(d_i+1-2j)/2}$ for $1\le j\le d_i$. We keep from that section the triality automorphism $\theta$ of $\Spin_8(\C)$, the inclusion $\varsigma\colon G_2(\C)\to\Spin_8(\C)$ of its group of fixed points, and the vector representation $\mathrm{Std}_8$ of $\Spin_8(\C)$, with $\mathrm{Std}_8\circ\varsigma=1\oplus\std$.

\needspace{6\baselineskip}
\begin{lemma}\label{lem:type}
Let $\mu$ be a self-dual unitary cuspidal automorphic representation of $\GL_m(\A)$. If $L(s,\mu,\Sym^2)$ has a pole at $s=1$, then $\varphi_\mu$ preserves a non-degenerate symmetric bilinear form.
\end{lemma}

\begin{proof}
By \cite[\texttt{Param.Bijection}]{gln} and \cref{lem:all-sums}(c), $\varphi_\mu$ is irreducible and self-dual, so it preserves a non-degenerate bilinear form, unique up to a scalar, which is symmetric or alternating. If it were alternating, $\varphi_\mu(L_F)$ would fix a non-zero vector of $\Lambda^2$ of the dual of its space, and $L^S(s,\mu,\Lambda^2)$ would have a pole at $s=1$ by \cref{lem:pole-order}(b), for a finite set $S$ of places that contains the archimedean ones, those at which $\mu$ is ramified, and the set $S_0$ of \cref{lem:pole-order}\textup{(b)}. The local factors at the places of $S$ have no zeros, so $L(s,\mu,\Lambda^2)$ would have a pole at $s=1$ as well. But exactly one of $L(s,\mu,\Sym^2)$ and $L(s,\mu,\Lambda^2)$ has a pole at $s=1$ \cite[Section~1.5, before Theorem~1.5.3]{Art13}, and the first one does by hypothesis.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:orthogonal}
Let $\psi$ be a discrete Arthur parameter of $\SO_8$. The parameter of $\Pi_\psi$ preserves a non-degenerate symmetric bilinear form and has determinant $1$.
\end{lemma}

\begin{proof}
By \eqref{eq:parameter} the parameter is the sum of the irreducible representations $X_{ij}=\varphi_{\pi_i}\otimes\|\cdot\|^{a_{ij}}$ with $a_{ij}=(d_i+1-2j)/2$. The dual of $X_{ij}$ is $\varphi_{\pi_i}\otimes\|\cdot\|^{-a_{ij}}$, which also occurs, with the same multiplicity. If $X_{ij}$ is self-dual, then $a_{ij}=0$, as the absolute value of its determinant shows, so $d_i$ is odd, $\pi_i$ is of orthogonal type, and $X_{ij}=\varphi_{\pi_i}$ preserves a symmetric form by \cref{lem:type}. We put on the isotypic component of each self-dual constituent the tensor product of this form and a symmetric form on the multiplicity space, and on the sum of the isotypic components of $X$ and $X^\vee$, for a constituent $X$ that is not self-dual, the hyperbolic form. The determinant is the parameter of $\prod_i\omega_{\pi_i}^{d_i}$, since $\sum_ja_{ij}=0$.
\end{proof}

\subsection{The cuspidal case}\label{ss:landing-cuspidal}
Let $G_z$ and $\Sigma$ be as in \acrefp{thm:GST}{(a)}.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:landing-cuspidal}
Suppose that $G_z$ is not split, or that $\Sigma$ is cuspidal. Then $\varphi_7$ is conjugate to $\std\circ\varphi$ for a continuous homomorphism $\varphi\colon L_F\to G_2(\C)$.
\end{proposition}

\begin{proof}
By \acref{lem:SO8-parameter}, $\Pi=\Pi_\psi$ for a discrete Arthur parameter $\psi$ of $\SO_8$.

By \cref{lem:orthogonal}, $\varphi_\Pi=1\oplus\varphi_7$ preserves a non-degenerate symmetric form $Q$ and has determinant $1$. The space of vectors fixed by $L_F$ is orthogonal to the other isotypic components and $Q$ is non-degenerate on it. So it contains a fixed vector $f$ with $Q(f,f)\ne0$, and $f^\perp\cong\varphi_7$. Hence $\varphi_7$ is conjugate to a homomorphism into $\SO(V_7)$, with $V_7=\C^7$. Let $\Gamma$ be its image. It acts semisimply on $V_7$, since $\varphi_7$ is semisimple. The representations $\Lambda^3\varphi_7$ and $\varphi_7\oplus\Sym^2\varphi_7$ are semisimple and have the same Frobenius eigenvalues at almost all places, since $\Lambda^3\std\cong\std\oplus\Sym^2\std$ for $G_2(\C)$ by \eqref{eq:L3E}. By \cref{lem:all-sums}(b) they are isomorphic. So $\Lambda^3V_7\cong V_7\oplus\Sym^2V_7$ as representations of $\Gamma$, and every element of $\Gamma$ has $G_2$ shape \cite[Proposition~4.4, (iv)$\Rightarrow$(i)]{Che19}.

By \cref{thm:chenevier} it suffices to show that $\Gamma$ is not as in (b), (c) or (d), where its Witt index would be $2$ or $3$. In these cases every irreducible constituent of $\varphi_7$ has a determinant of finite order, as noted after \cref{thm:chenevier}. This determinant is the parameter of the central character of the corresponding summand $\tau|\det|^s$ of $\Pi_7$, with $\tau$ unitary cuspidal, so $s=0$. Hence $\Pi$ is a unitary sum. By strong multiplicity one no summand $\pi_i|\det|^{(d_i-1)/2}$ of $\Pi_\psi$ has $d_i\ge2$. So every $d_i$ is $1$, and $\Pi=\isosum_i\pi_i$ with the $\pi_i$ pairwise distinct and self-dual. Then the irreducible constituents of $\varphi_7$ are pairwise non-isomorphic and self-dual. Distinct constituents are orthogonal for $Q$, so $Q$ is non-degenerate on each of them, and on every invariant subspace, which is a sum of constituents. The Witt index of $\Gamma$ is $0$, so none of (b), (c) and (d) holds, and (a) does.
\end{proof}

\subsection{The case in which \texorpdfstring{$\Sigma$}{Σ} is not cuspidal}\label{ss:levi-parameter}
Let $G_z$ be split and let $\Sigma$ be not cuspidal. Then $\Sigma$ is a constituent of a representation induced from a cuspidal representation of a proper Levi subgroup of $\PGSO_8$ \cite[Proposition~2]{Lan79}. We first attach to that cuspidal representation a homomorphism from $L_F$ to the dual Levi subgroup, by passing to a product of general linear groups.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:levi-parameter}
Let $M$ be a proper Levi subgroup of the split group $\PGSO_8$ over $F$, with dual Levi subgroup $\hat M\subset\Spin_8(\C)$, and let $\sigma'$ be a cuspidal automorphic representation of $M(\A)$. There is a continuous homomorphism $\Phi_M\colon L_F\to\hat M$ such that $R\circ\Phi_M$ is semisimple for every algebraic representation $R$ of $\hat M$ and such that, for almost all $v$, the semisimple part of $\Phi_M(\mathrm{Frob}_v)$ is conjugate in $\hat M$ to $c(\sigma'_v)$.
\end{proposition}

\begin{proof}
We may take $\hat M$ standard, attached to a proper subset $\Delta_M$ of the simple roots $\alpha_1,\dots,\alpha_4$ of $D_4$. Each connected component of $\Delta_M$ is a path, with $n_i-1$ nodes for the $i$-th component. Since $\Spin_8(\C)$ is simply connected, the derived group of $\hat M$ is $\prod_i\SL_{n_i}(\C)$, the fundamental weights $\varpi_1,\dots,\varpi_4$ are a basis of the character lattice of the maximal torus, and the $\varpi_l$ with $\alpha_l\notin\Delta_M$ are a basis of the group of characters of $\hat M$. Let $\mathrm{st}_i$ be the irreducible representation of $\hat M$ whose highest weight is the fundamental weight of an end node of the $i$-th component. It is the standard representation on the factor $\SL_{n_i}(\C)$ and trivial on the other factors. The homomorphism
\[
r=\bigl((\mathrm{st}_i)_i,(\varpi_l)_{\alpha_l\notin\Delta_M}\bigr)\colon\hat M\longrightarrow\hat M_1=\prod_i\GL_{n_i}(\C)\times(\C^\times)^{4-|\Delta_M|}
\]
is injective: an element of its kernel is killed by all characters of $\hat M$, so it lies in the derived group, on which $r$ is the product of the standard representations. The image contains the derived group of $\hat M_1$, so it is normal and the quotient is a torus.

Let $M_1=\prod_i\GL_{n_i}\times\mathbb{G}_m^{4-|\Delta_M|}$ over $F$, with dual group $\hat M_1$. The characters of $\hat M_1$ trivial on $r(\hat M)$ are the cocharacters of a central split torus $Z_1$ of $M_1$, and $M_1/Z_1$ has the root datum dual to that of $\hat M$. So $M_1/Z_1\cong M$, and $r$ is dual to the quotient map. Thus $M_1$ is a $z$-extension of $M$: its derived group is simply connected and the kernel $Z_1$ of $M_1\to M$ is a central split torus. Since $Z_1$ is a split torus, $M_1\to M$ is surjective on the points over $F$, over each $F_v$ and over $\A$, by Hilbert's Theorem~90, and on the integral points at almost all places. So $\sigma'$ pulls back to a cuspidal automorphic representation $\otimes_i\tau_i\otimes\bigotimes_l\chi_l$ of $M_1(\A)$, trivial on $Z_1(\A)$, with Satake classes $r(c(\sigma'_v))$ for almost all $v$.

Let $\Phi_1=((\varphi_{\tau_i})_i,(\varphi_{\chi_l})_l)\colon L_F\to\hat M_1$, with the parameters of \eqref{eq:parameter}. Let $\kappa=\prod_i\det_i^{a_i}\prod_lt_l^{b_l}$ be a character of $\hat M_1$ trivial on $r(\hat M)$. Then $\kappa\circ\Phi_1$ is the parameter of the Hecke character $\prod_i\omega_{\tau_i}^{a_i}\prod_l\chi_l^{b_l}$, by \cite[\texttt{Param.Characters}]{gln} and the paragraph after \cref{lem:all-sums}. This Hecke character is the restriction of the central character of the pull-back to the image of the cocharacter of $Z_1$ that corresponds to $\kappa$, so it is trivial. Hence $\Phi_1$ has image in $r(\hat M)$, and $\Phi_M=r^{-1}\circ\Phi_1$. Its Frobenius classes are as stated, because $\hat M_1$ is generated by $r(\hat M)$ and its center, so that conjugacy in $\hat M_1$ of elements of $r(\hat M)$ is conjugacy in $r(\hat M)$. The Zariski closure of the image of $\Phi_1$ is reductive by \cref{lem:semisimple}, which gives the semisimplicity.
\end{proof}

We carry $\Phi_M$ to $\Spin_8(\C)$. There triality gives two representations of dimension $8$ with the same restriction to $L_F$, and with them the group $G_2(\C)$.

\needspace{6\baselineskip}
\label{ss:landing-induced}%
\begin{proposition}\label{prop:landing-induced}
Suppose that $G_z$ is split and that $\Sigma$ is not cuspidal. Then $\varphi_7$ is conjugate to $\std\circ\varphi$ for a continuous homomorphism $\varphi\colon L_F\to G_2(\C)$.
\end{proposition}

\begin{proof}
As above, let $\Sigma$ be a constituent of the representation induced from a cuspidal automorphic representation $\sigma'$ of $M(\A)$, for a proper parabolic subgroup of $G_z=\PGSO_8$ with Levi subgroup $M$. For almost all $v$, $\Sigma_v$ is the unramified constituent of the induced representation \cite[Lemma~1]{Lan79}, so $c(\Sigma_v)$ is the image of $c(\sigma'_v)$ in $\Spin_8(\C)$. Let $\Phi$ be the composite of the homomorphism $\Phi_M$ of \cref{prop:levi-parameter} with the inclusion of $\hat M$ in $\Spin_8(\C)$. For almost all $v$ the semisimple part of $\Phi(\mathrm{Frob}_v)$ is conjugate to $c(\Sigma_v)=\varsigma(c(\pi_v))$.

Let $W$ be one of the half-spin representations of $\Spin_8(\C)$. The automorphism $\theta$ exchanges the three representations of dimension $8$ and fixes $\varsigma(G_2(\C))$, so $\mathrm{Std}_8$ and $W$ have the same restriction to $\varsigma(G_2(\C))$, which is $1\oplus\std$. Hence $\mathrm{Std}_8\circ\Phi$ and $W\circ\Phi$ are semisimple representations of $L_F$ with the Frobenius eigenvalues of $\Pi$ at almost all places, and both are isomorphic to $1\oplus\varphi_7$ by \cref{lem:all-sums}(b). The vectors of the space of $\mathrm{Std}_8$ fixed by $\Phi(L_F)$ form a subspace on which the quadratic form of $\mathrm{Std}_8$ is non-degenerate, because this subspace is orthogonal to the other isotypic components. Let $f$ be a fixed vector that is not isotropic. Its stabilizer in $\Spin_8(\C)$ is the spin group of $V_7=f^\perp$, on which $W$ is the spin representation, and $V_7\circ\Phi\cong\varphi_7$. The representation $W$ preserves the quadratic form of $\mathrm{Std}_8$ carried over by $\theta$, and $W\circ\Phi\cong1\oplus\varphi_7$ is semisimple and contains the trivial representation. So, by the argument just used for $f$, the group $\Phi(L_F)$ fixes a vector $w$ of $W$ that is not isotropic. The invariant quadratic forms on $W$ are proportional, since $W$ is irreducible under $\Spin(V_7)$, and a subgroup of $\Spin(V_7)$ acting semisimply on $W$ and fixing such a vector lies in a $G_2$-subgroup of $\Spin(V_7)$ \cite[Theorem~3.4, (e)$\Rightarrow$(d), and Proposition~2.7]{Che19}. So $\Phi(L_F)$ lies in a $G_2$-subgroup of $\Spin(V_7)$, whose image in $\SO(V_7)$ is a $G_2$-subgroup.
\end{proof}

The two propositions give the homomorphism for every discrete automorphic representation of the split group.
Recall that a continuous homomorphism $\varphi\colon L_F\to G_2(\C)$ is \emph{semisimple} if the Zariski closure of its image is reductive, that is, if $\std\circ\varphi$ is semisimple (\cref{lem:std-semisimple}).

\needspace{4\baselineskip}
\label{ss:proof-landing}%
\begin{corollary}\label{cor:landing-split}
Let $\pi$ be a discrete automorphic representation of $G_2(\A)$. There is a semisimple continuous homomorphism $\varphi\colon L_F\to G_2(\C)$ such that $\std\circ\varphi$ is conjugate to $\varphi_7$ and, for almost all $v$, the semisimple part of $\varphi(\mathrm{Frob}_v)$ is conjugate to $c(\pi_v)$ in $G_2(\C)$.
\end{corollary}

\begin{proof}
By \cref{prop:landing-cuspidal,prop:landing-induced} there is $g\in\GL_7(\C)$ such that $g\varphi_7g^{-1}$ has image in $\std(G_2(\C))$. The representation $\std$ is an isomorphism of $G_2(\C)$ onto a closed subgroup, and $\varphi$ is the composite of $g\varphi_7g^{-1}$ with its inverse. The Zariski closure of the image of $\varphi$ is reductive by \cref{lem:std-semisimple}, since $\std\circ\varphi\cong\varphi_7$ is semisimple. For almost all $v$, the semisimple part of $\std(\varphi(\mathrm{Frob}_v))$ has the eigenvalues of $c(\Pi_{7,v})=\std(c(\pi_v))$, so the semisimple part of $\varphi(\mathrm{Frob}_v)$ is conjugate to $c(\pi_v)$ in $G_2(\C)$ by \cref{lem:G2-classes}.
\end{proof}

\subsection{The forms that are not split}\label{ss:landing-forms}
Let $J$ be a form of $G_2$ over $F$ that is not split. Since $J$ is anisotropic \pacref{sec:forms}, every automorphic representation of $J(\A)$ is an irreducible summand of $L^2(J(F)\backslash J(\A))$. Let $\pi'$ be an automorphic representation of $J(\A)$ and $\Pi_7$ the isobaric automorphic representation of $\GL_7(\A)$ of \acref{thm:forms}. We find $\varphi$ as in \cref{thm:landing}, with $\std\circ\varphi$ isomorphic to the parameter of $\Pi_7$, in each case of \acref{prop:trichotomy}, from the data given for that case in \acref{ss:other-lifts}.

In case (a) there is a discrete automorphic representation $\pi$ of $G_2(\A)$ with $c(\pi_v)=c(\pi'_v)$ for almost all $v$, and its transfer to $\GL_7$ is $\Pi_7$. The homomorphism of \cref{cor:landing-split} for $\pi$ has the properties stated.

For case (b) we use the group $\GL_2(\C)^{(2)}$ and the homomorphism $p\colon\GL_2(\C)^{(2)}\to\SO_4(\C)$ of the proof of \acref{lem:GL7-transfers}. If $A'=gAg^{-1}$ and $B'=hBh^{-1}$ with $g,h\in\GL_2(\C)$, then $p(A',B')$ is conjugate to $p(A,B)$ in $\SO_4(\C)$, by the class of $(g/\sqrt{\det g},h/\sqrt{\det h})$. So $p$ is defined on pairs of conjugacy classes with equal determinants.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:pairs}
Let $\Pi_1$ and $\Pi_2$ be isobaric sums of degree $2$ such that $\det c(\Pi_{1,v})=\det c(\Pi_{2,v})$ for almost all $v$. Then $\det\varphi_{\Pi_1}=\det\varphi_{\Pi_2}$, the map $\rho=p\circ(\varphi_{\Pi_1},\varphi_{\Pi_2})$ is a continuous homomorphism from $L_F$ to $\SO_4(\C)$ whose image has reductive Zariski closure, and for almost all $v$ the semisimple part of $\rho(\mathrm{Frob}_v)$ lies in the class $p(c(\Pi_{1,v}),c(\Pi_{2,v}))$.
\end{lemma}

\begin{proof}
The characters $\det\varphi_{\Pi_1}$ and $\det\varphi_{\Pi_2}$ of $L_F$ have the same value at $\mathrm{Frob}_v$ for almost all $v$. By \cref{lem:all-sums}(b) each is the parameter of a Hecke character, and the two Hecke characters agree at almost all places, so they are equal and $\det\varphi_{\Pi_1}=\det\varphi_{\Pi_2}$. Hence $(\varphi_{\Pi_1},\varphi_{\Pi_2})$ has values in $\GL_2(\C)^{(2)}$ and $\rho$ is a continuous homomorphism. The representation $\varphi_{\Pi_1}\oplus\varphi_{\Pi_2}$ is semisimple, so the Zariski closure of the image of $(\varphi_{\Pi_1},\varphi_{\Pi_2})$ is reductive, and its image under $p$ is a reductive group in which $\rho(L_F)$ is dense. A homomorphism of algebraic groups preserves semisimple parts, and the semisimple part of $\varphi_{\Pi_i}(\mathrm{Frob}_v)$ is conjugate to $c(\Pi_{i,v})$ for almost all $v$. The last assertion follows from the remark before the lemma.
\end{proof}

In case (b), let $\tau_1$ and $\tau_2$ be the discrete automorphic representations of $\GL_2(\A)$ of the proof of \acref{lem:GL7-transfers}, applied to $\sigma$, and let $\Pi_i$ be the isobaric sum of degree $2$ with the Satake classes of $\tau_i$. It is $\tau_i$ if $\tau_i$ is cuspidal, and $\chi|\cdot|^{1/2}\isosum\chi|\cdot|^{-1/2}$ if $\tau_i=\chi\circ\det$. For almost all $v$ the classes $c(\Pi_{1,v})$ and $c(\Pi_{2,v})$ have the same determinant, the value of the common central character at a uniformizer, and $c(\sigma_v)=p(c(\Pi_{1,v}),c(\Pi_{2,v}))$. Let $\rho$ be the homomorphism of \cref{lem:pairs} and $\varphi$ its composite with the inclusion of $\SO_4(\C)$ in $G_2(\C)$. For almost all $v$ the semisimple part of $\varphi(\mathrm{Frob}_v)$ lies in the image of $c(\sigma_v)$, which is $c(\pi'_v)$. The representation $\std\circ\varphi$ is semisimple, and at almost all places its Frobenius eigenvalues are those of $\std(c(\pi'_v))=c(\Pi_{7,v})$. By \cref{lem:all-sums}(b) it is the parameter of $\Pi_7$.

In case (c) we obtain $\varphi$ from the characters $\nu$ and $\nu'$ of the proof of \acref{lem:GL7-transfers}: through the Weil group they give two characters of the subgroup $L_E$ of index two in $L_F$, these define $\varphi$ on $L_E$ with values in $\hat T$, and $\varphi$ takes the value $n$ at an element outside $L_E$.
For $z\in L_E$ put $\chi_1(z)=\nu(r_E^{-1}([q(z)]))$ and $\chi_2(z)=\nu'(r_E^{-1}([q(z)]))$, and fix $u\in L_F$ outside $L_E$. By the item on the Weil group in \cref{ss:release}, $\chi_1$ and $\chi_2$ are continuous characters of $L_E$, and on the local image at a finite place $w$ of $E$ they are $\nu_w$ and $\nu'_w$ composed with local reciprocity; so for almost all $w$ they are trivial on inertia at $w$ and take the values $c(\nu_w)$ and $c(\nu'_w)$ at the Frobenius elements of $L_E$ at $w$. By \cref{lem:release}\textup{(c)} for $F$, conjugation by $q(u)$ corresponds under $r_E$ to the conjugation $z\mapsto\bar z$ of $C_E$, and $r_E^{-1}([q(u)^2])$ is the class of an idele of $F$, since the transfer of $[q(u)]$ from $W_F^{\mathrm{ab}}$ to $W_E^{\mathrm{ab}}$ is $[q(u)^2]$. As $\nu(\bar z)=\nu(z)^{-1}$ and $\nu$ is trivial on the ideles of $F$, and likewise for $\nu'$, conjugation by $u$ inverts $\chi_1$ and $\chi_2$, and $\chi_1(u^2)=\chi_2(u^2)=1$. Define $\varphi$ on $L_E$ with values in $\hat T$ by the coordinates $(x,y)=(\chi_1,\chi_2)$ of the proof of \acref{lem:GL7-transfers}, and put $\varphi(uz)=n\varphi(z)$ for $z\in L_E$, with $n$ as in \acref{ss:endoscopic}. This is a continuous homomorphism, since $L_E$ is open of index two, $n$ inverts $\hat T$ and $n^2=1$.

The identity component of the Zariski closure of the image of $\varphi$ is a subtorus of $\hat T$, so $\std\circ\varphi$ is semisimple, and by \cref{lem:all-sums}(b) it is the parameter of $\Pi_7$ once it has the Frobenius eigenvalues of $\Pi_7$ at almost all places $v$. Inertia at a place $v$ unramified in $E$ lies in $L_E$, where $\varphi$ is trivial on it for almost all $v$. If $v$ splits in $E$, a Frobenius element at $v$ lies in $L_E$ and is one at a place $w$ above $v$ (\cref{ss:release}); with $a=c(\nu_w)$ and $b=c(\nu'_w)$, the eigenvalues of $\std\circ\varphi$ there are $1$, $a^{\pm1}$, $b^{\pm1}$ and $(a/b)^{\pm1}$, which are those of $c(\Pi_{7,v})$, since $c(\nu_{\bar w})=a^{-1}$ and $c(\nu'_{\bar w})=b^{-1}$. If $v$ is inert, a Frobenius element at $v$ lies outside $L_E$ and $\varphi$ maps it to $tn$ with $t\in\hat T$. Then $(tn)^2=1$, and $tn$ exchanges opposite weight spaces and acts by $-1$ on the weight space of weight zero, so its eigenvalues are the pair $1,-1$ three times, and $-1$. These are those of $c(\Pi_{7,v})$: each pair is $1,-1$, since each inducing character is trivial on the ideles of $F$ and a uniformizer of $F_v$ is also one in the unramified quadratic extension, and $\eta$ is $-1$ at a uniformizer. Finally, all elements of $\hat T$ are semisimple and $(tn)^2=1$ for $t\in\hat T$, so \cref{lem:G2-classes} gives the required classes at almost all places.

\needspace{6\baselineskip}
\subsection{Uniqueness of the homomorphism}\label{ss:uniqueness}
The uniqueness rests on a theorem of Griess \cite[Theorem~1]{Gri95}: if $\Omega\subset\std(G_2(\C))$ is a subset and $g\in\GL_7(\C)$ satisfies $g\Omega g^{-1}\subset\std(G_2(\C))$, then $g=\std(h)c$ with $h\in G_2(\C)$ and $c$ commuting with every element of $\Omega$. Part (a) of the next proposition is stated for an arbitrary group, and over $\bar{\Q}_\ell$, because it is used in this form in \cite{Jas26d}.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:uniqueness}
\begin{enumerate}
\item Let $\Gamma$ be a group and let $\varphi,\varphi'\colon\Gamma\to G_2(\C)$ be homomorphisms such that the representations $\std\circ\varphi$ and $\std\circ\varphi'$ are isomorphic. Then there is $h\in G_2(\C)$ with $\varphi'(x)=h\varphi(x)h^{-1}$ for all $x\in\Gamma$. The same holds with $\bar{\Q}_\ell$ in place of $\C$, for every prime $\ell$.
\item Let $\varphi,\varphi'\colon L_F\to G_2(\C)$ be semisimple continuous homomorphisms, and suppose that the semisimple parts of $\varphi(\mathrm{Frob}_v)$ and $\varphi'(\mathrm{Frob}_v)$ are conjugate in $G_2(\C)$ for almost all $v$. Then $\varphi$ and $\varphi'$ are conjugate in $G_2(\C)$. In particular, the homomorphism of \cref{thm:landing} is unique up to conjugacy among the semisimple homomorphisms, for every form $J$ and every automorphic representation $\pi$ of $J(\A)$, and two automorphic representations of forms of $G_2$ with the same Satake classes at almost all places have conjugate homomorphisms.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) We apply the theorem of Griess stated above to $\Omega=\std(\varphi(\Gamma))$ and to an intertwining operator $g$ from $\std\circ\varphi$ to $\std\circ\varphi'$. Since $\std$ is faithful, we obtain $\varphi'(x)=h\varphi(x)h^{-1}$ for all $x\in\Gamma$. Since $G_2$ and $\std$ are defined over $\Q$, a field isomorphism $\C\to\bar{\Q}_\ell$ carries $G_2(\C)$ and $\std$ to $G_2(\bar{\Q}_\ell)$ and $\std$, and transport along it gives the assertion over $\bar{\Q}_\ell$.

(b) The representations $\std\circ\varphi$ and $\std\circ\varphi'$ are semisimple, because the Zariski closures of the images are reductive. They have the same eigenvalues at the Frobenius elements of almost all places, so they are isomorphic by \cref{lem:all-sums}(b), and (a) applies. The homomorphism of \cref{thm:landing} is determined in this way by the Satake classes of $\pi$ at almost all places.
\end{proof}

\needspace{4\baselineskip}
\begin{remark}\label{rem:closure-condition}
In \cref{prop:uniqueness}(b) the condition that $\varphi$ and $\varphi'$ are semisimple cannot be dropped. In the decomposition of $L_F$ as the product of $\mathbb{R}$ and a compact group in the item on the group of \cref{ss:release}, let $Y\ne0$ be a nilpotent element of the Lie algebra of $G_2(\C)$. The homomorphism that is $x\mapsto\exp(xY)$ on $\mathbb{R}$ and trivial on the compact group is continuous and its values are unipotent. So the semisimple part of each of its values is trivial, and at almost all places $v$ this is the class $c(\pi_v)$ of every constituent $\pi$ of the representation induced from the trivial character of $T(\A)$, for a maximal split torus $T$ of $G_2$, as it is for the trivial homomorphism. But the two homomorphisms are not conjugate.
\end{remark}

\subsection{The representations that are not cuspidal, and the proof of \texorpdfstring{\cref{thm:landing}}{the theorem on the parameter}}\label{ss:levis}
The automorphic representations that are not cuspidal occur only on the split group $G_2$ \pacref{sec:forms}. For them \cite{gln} gives the homomorphism directly, from $\GL_1$ and $\GL_2$.

Let $T$ be a maximal split torus of $G_2$ and $B\supset T$ a Borel subgroup, with simple roots $\alpha$ (short) and $\beta$ (long), so that $\langle\alpha,\beta^\vee\rangle=-1$ and $\langle\beta,\alpha^\vee\rangle=-3$. The character lattice of $T$ is $\Z\alpha\oplus\Z\beta$ and its cocharacter lattice is $\Z\alpha^\vee\oplus\Z\beta^\vee$. The proper standard parabolic subgroups are $B$ and $P_\gamma=M_\gamma U_\gamma$ for $\gamma\in\{\alpha,\beta\}$, where $M_\gamma$ is generated by $T$ and the root groups of $\pm\gamma$. The dual group is $\hat G=G_2(\C)$, with maximal torus $\hat T$ whose characters are the cocharacters of $T$, and $\hat M_\gamma$ is generated by $\hat T$ and the root groups of $\pm\gamma^\vee$. The root $\alpha^\vee$ of $\hat G$ is long and $\beta^\vee$ is short. All inductions are normalized, and $I_P(\sigma)$ is the representation of $G_2(\A)$ induced from a representation $\sigma$ of the Levi subgroup of $P$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:two-gl2}
Let $(e_1,e_2)=(2\alpha+\beta,\alpha+\beta)$ for $\gamma=\alpha$, and $(e_1,e_2)=(\alpha+\beta,\alpha)$ for $\gamma=\beta$. Then $(e_1,e_2)$ is a basis of the characters of $T$, with $e_1-e_2=\gamma$, and the dual basis $(e_1^*,e_2^*)$ of the cocharacters satisfies $e_1^*-e_2^*=\gamma^\vee$. There are an isomorphism $j_\gamma\colon M_\gamma\to\GL_2$ of groups over $F$ with $j_\gamma(t)=\operatorname{diag}(e_1(t),e_2(t))$ on $T$, and an isomorphism $\hat\jmath_\gamma\colon\GL_2(\C)\to\hat M_\gamma$ with $\hat\jmath_\gamma(\operatorname{diag}(x_1,x_2))=e_1(x_1)e_2(x_2)$, where $e_1,e_2$ are read as cocharacters of $\hat T$. Moreover
\[
\std\circ\hat\jmath_\alpha\cong\std_2\oplus\std_2^\vee\oplus\det\oplus\det{}^{-1}\oplus1,\qquad
\std\circ\hat\jmath_\beta\cong\std_2\oplus\std_2^\vee\oplus(\Sym^2\std_2\otimes\det{}^{-1}),
\]
with $\std_2$ the standard representation of $\GL_2(\C)$.
\end{lemma}

\begin{proof}
The dual bases are $(\alpha^\vee+\beta^\vee,\beta^\vee)$ and $(\alpha^\vee+2\beta^\vee,\alpha^\vee+\beta^\vee)$. So the root datum of $M_\gamma$ is that of $\GL_2$, with $e_i$ the $i$-th coordinate, and the same holds for the dual data, which gives the isomorphisms \cite[Expos\'e~XXIII, Corollaire~5.1]{SGA3}. The non-zero weights of $\std$ are the short roots $\pm\beta^\vee$, $\pm(\alpha^\vee+\beta^\vee)$, $\pm(\alpha^\vee+2\beta^\vee)$ of $\hat G$. In the coordinates of $M_\alpha$ they are $\pm e_2^*$, $\pm e_1^*$, $\pm(e_1^*+e_2^*)$, and in those of $M_\beta$ they are $\pm(e_1^*-e_2^*)$, $\pm e_2^*$, $\pm e_1^*$.
\end{proof}

An automorphic representation of $G_2(\A)$ that is not cuspidal is a constituent of $I_P(\sigma)$ for a proper standard parabolic subgroup $P=MU$ and a cuspidal automorphic representation $\sigma$ of $M(\A)$, whose central character need not be unitary, and every constituent of such a representation is automorphic \cite[Proposition~2]{Lan79}. If $\pi$ is a constituent of $I_P(\sigma)$, then for almost all $v$ the component $\pi_v$ is the unramified constituent of $I_P(\sigma_v)$ \cite[Lemma~1]{Lan79}, so $c(\pi_v)$ is the image of the class of $\sigma_v$ under the inclusion of the dual Levi subgroup in $\hat G$. There are two cases, to which we refer as cases (a) and (b) of the inducing data.
\begin{enumerate}
\item If $M=M_\gamma$, then $\tau=\sigma\circ j_\gamma^{-1}$ is a cuspidal automorphic representation of $\GL_2(\A)$, and $c(\pi_v)$ is the class of $\hat\jmath_\gamma(c(\tau_v))$ for almost all $v$.
\item If $M=T$, then $\sigma(t)=\eta_1(e_1(t))\eta_2(e_2(t))$ with characters $\eta_i$ of $F^\times\backslash\A^\times$, in the coordinates of $M_\alpha$, and $c(\pi_v)$ is the class of $e_1(a_{1,v})e_2(a_{2,v})$ for almost all $v$, where $a_{i,v}$ is the value of $\eta_{i,v}$ at a uniformizer of $F_v$.
\end{enumerate}
A cuspidal automorphic representation $\tau$ of $\GL_2(\A)$ is $\tau^0\otimes|\det|^s$ with $\tau^0$ unitary and $s$ real, and its parameter is $\varphi_\tau=\varphi_{\tau^0}\otimes\|\cdot\|^s$ by \eqref{eq:parameter}. The parameter $\varphi_\eta$ of a character $\eta$ of $F^\times\backslash\A^\times$ is given by \cite[\texttt{Param.Characters}]{gln} and \cref{lem:all-sums}(c).

The next theorem obtains the parameter of a representation $\pi$ of the split group that is not cuspidal, residual or not, from its inducing data, without \cref{thm:main}. Its uniqueness is \cref{prop:uniqueness}(b), and \cref{lem:all-sums}(b) gives the isobaric sum with parameter $\std\circ\varphi$. For a residual $\pi$ this construction and that of \cref{cor:landing-split} give conjugate homomorphisms, by the uniqueness; this is the last step of the proof of \cref{thm:landing} below. In the statement, $\Ad^0\varphi_\tau=\Sym^2\varphi_\tau\otimes(\det\varphi_\tau)^{-1}$ is the adjoint representation of dimension three.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:noncuspidal}
Let $\pi$ be an automorphic representation of $G_2(\A)$ that is not cuspidal. Then there is a semisimple continuous homomorphism $\varphi_\pi\colon L_F\to G_2(\C)$, with image in a proper Levi subgroup, such that $\pi$ has the classes of $\varphi_\pi$. If $\pi$ is a constituent of $I_{P_\gamma}(\sigma)$ with $\sigma$ cuspidal as in case \textup{(a)} of the inducing data, and $\tau=\sigma\circ j_\gamma^{-1}$, then for the chosen $(P_\gamma,\sigma)$ one may take $\varphi_\pi=\hat\jmath_\gamma\circ\varphi_\tau$, and
\begin{align*}
\std\circ\varphi_\pi&\cong\varphi_\tau\oplus\varphi_\tau^\vee\oplus\det\varphi_\tau\oplus(\det\varphi_\tau)^{-1}\oplus1&&(\gamma=\alpha),\\
\std\circ\varphi_\pi&\cong\varphi_\tau\oplus\varphi_\tau^\vee\oplus\Ad^0\varphi_\tau&&(\gamma=\beta).
\end{align*}
If $\pi$ is a constituent of $I_B(\sigma)$ with $\sigma$ as in case \textup{(b)} of the inducing data, then for the chosen $\sigma$ one may take $\varphi_\pi=e_1(\varphi_{\eta_1})e_2(\varphi_{\eta_2})$. Another choice of the pair $(P,\sigma)$ gives a homomorphism conjugate to $\varphi_\pi$ under $G_2(\C)$.
\end{theorem}

The isobaric sums with parameter $\std\circ\varphi_\pi$ are the sums $\Pi_7$ given after \cref{thm:landing} in the introduction, for $\gamma=\alpha$, for $\gamma=\beta$ and for $P=B$. Their Satake classes are $\std(c(\pi_v))$ at almost all places by cases \textup{(a)} and \textup{(b)} of the inducing data and \cref{lem:two-gl2}, without \cite{gln}. In particular, for a residual $\pi$ the lift $\Pi$ of \cref{thm:GST}(b) is $1\isosum\Pi_7$ by \cite[Theorem~4.4]{JS81}.

\begin{proof}
Let $\pi$ be a constituent of $I_P(\sigma)$ with $P$ standard and proper. Let $P=P_\gamma$. The representation $\varphi_\tau$ is irreducible, so the Zariski closure of its image is reductive, and for almost all $v$ it is unramified at $v$ and $\varphi_\tau(\mathrm{Frob}_v)$ is semisimple and conjugate to $c(\tau_v)$, by \cite[\texttt{Param.Bijection}]{gln} and the definition of $\|\cdot\|$. So $\hat\jmath_\gamma\circ\varphi_\tau$ is semisimple and its value at $\mathrm{Frob}_v$ is conjugate to $\hat\jmath_\gamma(c(\tau_v))$, which is in the class $c(\pi_v)$ by case (a) of the inducing data. The formulas for $\std\circ\varphi_\pi$ are those of \cref{lem:two-gl2}. For $P=B$ the homomorphism $e_1(\varphi_{\eta_1})e_2(\varphi_{\eta_2})$ has values in $\hat T$, and its value at $\mathrm{Frob}_v$ is $e_1(a_{1,v})e_2(a_{2,v})$ for almost all $v$ by \cite[\texttt{Param.Characters}]{gln} and \cref{lem:all-sums}(c).

Let $\varphi$ and $\varphi'$ be the homomorphisms given by two choices of $(P,\sigma)$. Both are semisimple, and $\pi$ has the classes of both, so $\varphi'$ is conjugate to $\varphi$ under $G_2(\C)$ by \cref{prop:uniqueness}(b).
\end{proof}

\begin{proof}[Proof of \cref{thm:landing}]\label{ss:proof-landing-all}
Let $\pi$ be an automorphic representation of a form $J$ of $G_2$. If $J$ is not split, $\varphi$ is found in \cref{ss:landing-forms}, and if $J$ is split and $\pi$ is discrete, in \cref{cor:landing-split}; in both cases $\std\circ\varphi$ is conjugate to the parameter of $\Pi_7$. If $J$ is split and $\pi$ is not cuspidal, \cref{thm:noncuspidal} gives a semisimple $\varphi_\pi$ with image in a proper Levi subgroup. The uniqueness is \cref{prop:uniqueness}(b) in all cases. So for a discrete $\pi$ of the split group that is not cuspidal, the homomorphism of \cref{cor:landing-split} is conjugate to $\varphi_\pi$, and its image lies in a proper Levi subgroup.
\end{proof}
\section{Reductive subgroups of \texorpdfstring{$\GL_8$}{GL₈} of \texorpdfstring{$G_2$}{G₂} shape}\label{sec:shape}

This section proves \cref{thm:shape}. Its proof uses no other section of the paper. Part (a) serves the proof of (b): the first isomorphism counts the invariant alternating $3$-forms on $V$, and the second gives $\dim(\Lambda^4V)^\Gamma=2\dim(\Sym^2V)^\Gamma-2$ (\cref{prop:identities}). When $\Gamma$ acts irreducibly, the second makes the invariant bilinear form symmetric and leaves no invariant $4$-form, so that an invariant $3$-form is the structure tensor of a Lie algebra isomorphic to $\fsl_3$ (\cref{prop:irreducible}). When $V$ is reducible, the proof identifies $V$ with $\fsl_3$ directly in two cases where $\Gamma$ is finite, and in the others finds, among the invariant alternating $3$-forms that (a) counts, one that is semistable under the identity component of the centralizer of $\Gamma$ in $\SL(V)$, and shows that such a form is conjugate to $(X,Y,Z)\mapsto\tr(X[Y,Z])$ on $\fsl_3$ (\cref{prop:semistable}). The proof of (b), in \cref{ss:proof-shape}, goes through the dimensions of the irreducible constituents of $V$, and the table there lists the cases. In most cases the count of invariant $3$-forms is enough (\cref{cor:cone}). It does not decide when the dimensions are $(2,2,4)$ and when exactly two constituents have dimension $1$. These cases carry the difficulty, and in them the structure of $\Gamma$ is used, through the lemmas of \cref{ss:four-lemmas}.

With \cite{gln} the theorem gives the same alternative for parameters. The correspondence of \cite{gln}, recalled in \cref{ss:release}, attaches to a unitary sum $\Pi$ of degree $8$ a continuous unitary representation $\varphi_\Pi$ of dimension $8$ of a locally compact group $L_F$, its parameter. Suppose that the Satake classes of $\Pi$ have $G_2$ shape at almost all places, and let $H$ be the Zariski closure of the image of $\varphi_\Pi$, which is reductive (\cref{lem:closure-basic}(a)). The elements of $G_2$ shape form a Zariski closed set, cut out by differences of characters of representations (\cref{lem:shape-closed} below), and this set contains $H$ by \cref{lem:closure-basic}(c). So by \cref{thm:shape}(b) either $H$ fixes a non-zero vector, which means that the trivial representation is a summand of $\Pi$ (\cref{lem:closure-basic}(b)), or $\varphi_\Pi$ is conjugate to $\Ad\circ\bar\varphi$ for a homomorphism $\bar\varphi\colon L_F\to\PGL_3(\C)$, which is continuous because $\Ad$ is an isomorphism of $\PGL_3(\C)$ onto a closed subgroup of $\GL_8(\C)$. The summands of $V$ are here the parameters of the summands of $\Pi$; for $\Pi=\Ad\tau$ with $\tau$ induced from a cyclic cubic extension of $F$, they include the cubic character of the extension and its inverse.

The names given in this section to the subgroups of $\Gamma$ and to the constituents of $V$ are used in it only. In it $V=\C^8$, a \emph{subgroup} of $\GL(V)$ is a Zariski closed subgroup, and a subgroup \emph{has $G_2$ shape} if each of its elements does. Let $f_0$ be the alternating $3$-form $f_0(X,Y,Z)=\tr(X[Y,Z])$ on $\fsl_3$, and let $\upsilon$ be the automorphism $X\mapsto-{}^t\!X$ of $\fsl_3$. A \emph{character} of a group is a homomorphism to $\C^\times$, and the characters \emph{in} a representation are its irreducible constituents of dimension $1$, counted with multiplicity; the character of a representation keeps its usual sense, the trace. For a character $\chi$ of a group and a representation $W$ we write $\chi W$ for $\chi\otimes W$ and $[\chi:W]$ for the multiplicity of $\chi$ in $W$.

\needspace{8\baselineskip}
\subsection{Elements of \texorpdfstring{$G_2$}{G₂} shape}\label{ss:elements}
\begin{lemma}\label{lem:elements}
Let $g\in\GL(V)$ have $G_2$ shape.
\begin{enumerate}
\item The determinant of $g$ is $1$, the eigenvalues of $g$ are stable under inversion, with multiplicities, and the powers of $g$ and its semisimple part have $G_2$ shape.
\item If $-1$ is an eigenvalue of $g$, then $\tr g=0$.
\item If $1$ is an eigenvalue of $g$ of multiplicity at least $6$, then all eigenvalues of $g$ are $1$.
\item If $z$ and $w$ are complex numbers with $z^2\ne1$ and $w^2\ne1$, and the numbers $z,z^{-1},w,w^{-1}$ are among the eigenvalues of $g$, with multiplicity, then the other four eigenvalues are $1,1,u,u^{-1}$ with $u=zw$ or $u=zw^{-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write the eigenvalues as in \eqref{eq:shape}. They form the two numbers $1$ and three pairs $\{r,r^{-1}\}$, with $r=a$, $b$ and $(ab)^{-1}$, three numbers of product $1$. This gives (a). In (b), one of these three numbers is $-1$. Then the other two are $r$ and $-r^{-1}$, and the sum of the eight eigenvalues is $2-2+(r+r^{-1})-(r+r^{-1})=0$. In (c), at least four of the six numbers $a^{\pm1},b^{\pm1},(ab)^{\pm1}$ are $1$, so two of the pairs are $\{1,1\}$ and then so is the third. In (d), the numbers $z^{\pm1}$ and $w^{\pm1}$ are not $1$ and are not their own inverses, so they make up two of the three pairs, $\{z,z^{-1}\}$ and $\{w,w^{-1}\}$. The third pair is then $\{u,u^{-1}\}$ with $u=(z^{\pm1}w^{\pm1})^{-1}$ for some choice of signs.
\end{proof}

The next lemma serves the application of \cref{thm:shape} to parameters described at the head of this section.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:shape-closed}
Let $T_8$ be the diagonal torus of $\GL_8(\C)$ and $T_2\subset T_8$ the two-dimensional torus of the elements with diagonal entries \eqref{eq:shape}. The elements of $G_2$ shape form a Zariski closed subset of $\GL_8(\C)$. It is the set of common zeros of the functions $\tr A-\tr B$, for the pairs of algebraic representations $A$, $B$ of $\GL_8(\C)$ with isomorphic restrictions to $T_2$.
\end{lemma}

\begin{proof}
The quotient map from $T_8$ to its quotient by the symmetric group is finite, so the image $Y$ of $T_2$ is closed, and an element of $\GL_8(\C)$ has $G_2$ shape exactly when its characteristic polynomial lies in $Y$. So the set of elements of $G_2$ shape is the set of common zeros of the regular class functions on $\GL_8(\C)$ whose restriction to $T_2$ vanishes. The ring of regular class functions is spanned by the characters of the algebraic representations, and restriction to $T_2$ is defined over $\Q$ with respect to the bases of characters. So the space of class functions vanishing on $T_2$ is spanned by differences $\tr A-\tr B$, where $A$ and $B$ are algebraic representations of $\GL_8(\C)$ with isomorphic restrictions to $T_2$.
\end{proof}

\needspace{6\baselineskip}
\subsection{The identities and the count of invariant forms}\label{ss:identities}
The isomorphisms \eqref{eq:I1I2} of the next proposition are \cref{thm:shape}(a). The proof of part (b) uses them through the counts \eqref{eq:counts} of invariants.

\begin{proposition}\label{prop:identities}
Let $\Gamma\subset\GL(V)$ be a reductive subgroup of $G_2$ shape. Then $V\cong V^*$, and
\begin{equation}\label{eq:I1I2}
\Lambda^3V\oplus V\cong V\otimes V,\qquad\Lambda^4V\oplus1\oplus1\cong\Sym^2V\oplus\Sym^2V
\end{equation}
as representations of $\Gamma$. Consequently
\begin{equation}\label{eq:counts}
\dim(\Lambda^3V)^\Gamma=\dim\operatorname{End}_\Gamma(V)-\dim V^\Gamma,\qquad\dim(\Lambda^4V)^\Gamma=2\dim(\Sym^2V)^\Gamma-2 .
\end{equation}
Moreover the representation $\std$ of $G_2$, of dimension $7$, satisfies \eqref{eq:L3E}.
\end{proposition}

\begin{proof}
Representations of a reductive group with the same character are isomorphic, and the character of a Schur functor of $V$ at $g$ is a symmetric polynomial in the eigenvalues of $g$. By \cref{lem:elements}(a) we have $V\cong V^*$, and it suffices to prove \eqref{eq:I1I2} as identities between polynomials in $a^{\pm1}$ and $b^{\pm1}$, for the eigenvalues \eqref{eq:shape}. These are the weights of $1\oplus\std$ on a maximal torus of $G_2$. Now $\Lambda^3(1\oplus\std)=\Lambda^3\std\oplus\Lambda^2\std$ and $(1\oplus\std)^{\otimes2}=1\oplus2\,\std\oplus\Sym^2\std\oplus\Lambda^2\std$, while $\Lambda^4(1\oplus\std)=\Lambda^4\std\oplus\Lambda^3\std=2\Lambda^3\std$, because $\std$ is self-dual of determinant one, and $\Sym^2(1\oplus\std)=1\oplus\std\oplus\Sym^2\std$. So each of the two identities is equivalent to the identity \eqref{eq:L3E} of representations of $G_2$, which follows from \cite[Propositions~2.16 and~4.4, (i)$\Rightarrow$(iv)]{Che19}
applied to $\std(G_2(\C))\subset\SO_7(\C)$. Indeed all its elements
have characteristic polynomials of type $G_2$, and equality of classes
in the Grothendieck group gives an isomorphism by complete reducibility. The formulas \eqref{eq:counts} follow by taking invariants, since $V\otimes V\cong\operatorname{End}(V)$.
\end{proof}

\subsection{The irreducible case}\label{ss:irreducible}

\begin{proposition}\label{prop:irreducible}
Let $\Gamma\subset\GL(V)$ be a reductive subgroup of $G_2$ shape acting irreducibly on $V$. Then $\Gamma$ preserves a non-degenerate symmetric bilinear form on $V$, and it is conjugate in $\GL(V)$ to a subgroup of $\Ad(\PGL_3(\C))$.
\end{proposition}

\begin{proof}
We follow \cite[Lemma~9.8]{Tak26a}. Since $V\cong V^*$ is irreducible, there is a non-degenerate invariant bilinear form $B$ on $V$, unique up to a scalar, and it is symmetric or alternating. By \eqref{eq:counts}, $0\le\dim(\Lambda^4V)^\Gamma=2\dim(\Sym^2V)^\Gamma-2$. Hence $B$ is symmetric, $(\Lambda^4V^*)^\Gamma=0$, and $\dim(\Lambda^3V^*)^\Gamma=1$. Let $f$ be a non-zero invariant alternating $3$-form, and define $[x,y]\in V$ by $B([x,y],z)=f(x,y,z)$. This bracket is alternating and commutes with $\Gamma$, and $B([x,y],z)=B(x,[y,z])$. The expression
\[
B([x,y],[z,w])+B([y,z],[x,w])+B([z,x],[y,w])=B\bigl([[x,y],z]+[[y,z],x]+[[z,x],y],\,w\bigr)
\]
is alternating in $x,y,z$ by its form, and it changes sign when $z$ and $w$ are exchanged, by the symmetry of $B$. It is an invariant alternating $4$-form, and it vanishes. Thus $V$ is a Lie algebra on which $\Gamma$ acts by automorphisms. Its derived algebra and its radical are stable under $\Gamma$. The first is not zero, so it is $V$, and the second is then not $V$, so it is zero. A semisimple Lie algebra of dimension $8$ is isomorphic to $\fsl_3$. An isomorphism of $V$ with $\fsl_3$ takes $\Gamma$ into the automorphism group $\Ad(\PGL_3(\C))\rtimes\langle\upsilon\rangle$. The elements of the coset of $\upsilon$ have determinant $-1$, since $\upsilon$ is $-1$ on the five-dimensional space of symmetric matrices of trace zero and $1$ on the antisymmetric ones. By \cref{lem:elements}(a) they do not occur.
\end{proof}

\subsection{Semistable invariant \texorpdfstring{$3$}{3}-forms}\label{ss:semistable}
Recall that a vector in a representation of a reductive group is \emph{semistable} if the closure of its orbit does not contain $0$.

\begin{proposition}\label{prop:semistable}
Let $\Gamma\subset\GL(V)$ be a reductive subgroup of $G_2$ shape, and let $Z$ be the identity component of the centralizer of $\Gamma$ in $\SL(V)$. If some $\Gamma$-invariant alternating $3$-form on $V$ is semistable for $Z$, then $\Gamma$ is conjugate in $\GL(V)$ to a subgroup of $\Ad(\PGL_3(\C))$.
\end{proposition}

\begin{proof}
Identify $V$ with $\fsl_3$. The Killing form of $\fsl_3$ is $6\tr(XY)$, so the Cartan $3$-form of $\fsl_3$ is $6f_0$, and its stabilizer in $\GL(V)$ is $\operatorname{Aut}(\fsl_3)\times\mu_3$ \cite[Theorem~2.2(1)]{Le13}, where $\mu_3$ is the group of scalar cube roots of unity. As $\operatorname{Aut}(\fsl_3)=\Ad(\PGL_3(\C))\rtimes\langle\upsilon\rangle$, the stabilizer of $f_0$ is $\mu_3\times(\Ad(\PGL_3(\C))\rtimes\langle\upsilon\rangle)$, of dimension $8$, so the orbit of $f_0$ is open in $\Lambda^3V^*$, since $64-8=56$. The elements of $G_2$ shape in this stabilizer lie in $\Ad(\PGL_3(\C))$. Indeed, an element $c\,\Ad(g)\,\upsilon$ has determinant $-c^2\ne1$. If $c\,\Ad(g)$ with $c\in\mu_3$, $c\ne1$, had $G_2$ shape, its multiset of eigenvalues $c\mathcal{X}$ and the multiset $\mathcal{X}$ of eigenvalues of $\Ad(g)$ would both be stable under inversion, so $c\mathcal{X}=c^{-1}\mathcal{X}$ and $\mathcal{X}=c\mathcal{X}$, and $\mathcal{X}$ would be a union of cosets of $\mu_3$, which is impossible for a multiset of eight elements.

The representation of $\GL(V)$ on $\Lambda^3V^*$ is a regular prehomogeneous vector space with a relative invariant $\Delta$ of degree $16$ \cite[Section~5, Proposition~10]{SK77}. Its singular set, the complement of the open orbit $\GL(V)\cdot f_0$, is the hypersurface $\Delta=0$ \cite[Section~4, proof of Proposition~25 and Remark~26]{SK77}, and every relative invariant is a multiple of a power of $\Delta$ \cite[Section~4, Proposition~12]{SK77}. A homogeneous invariant of $\SL(V)$ is a relative invariant of $\GL(V)$, since the scalars act on it through a power, so the ring of invariants of $\SL(V)$ on $\Lambda^3V^*$ is $\C[\Delta]$. Since a form is semistable for $\SL(V)$ exactly when an invariant of positive degree does not vanish on it, every form semistable for $\SL(V)$ lies in $\GL(V)\cdot f_0$.

Now let $f$ be $\Gamma$-invariant and semistable for $Z$. By a theorem of Bate \cite[Theorem~4.4]{Bat09}, whose relation in characteristic zero to results of Luna and Kempf is discussed in \cite[Remarks~4.5(ii)]{Bat09}, applied to the reductive subgroup $\Gamma$ of $\SL(V)$ and the point $f$ fixed by $\Gamma$, if $0$ were in the closure of $\SL(V)\cdot f$ it would be in the closure of $Z\cdot f$. So $f$ is semistable for $\SL(V)$, and $f=g\cdot f_0$ with $g\in\GL(V)$. Then $g^{-1}\Gamma g$ fixes $f_0$, and by the first paragraph it lies in $\Ad(\PGL_3(\C))$.
\end{proof}

When the irreducible constituents of $V$ are pairwise non-isomorphic, the condition of \cref{prop:semistable} can be read off the dimensions. Let $V=V_1\oplus\dots\oplus V_k$ with $V_i$ irreducible of dimension $d_i$ and $V_i\not\cong V_j$ for $i\ne j$. For a vector $b=(b_1,\dots,b_k)$ of non-negative integers with sum $3$ let
\[
F_b=\bigl(\Lambda^{b_1}V_1\otimes\dots\otimes\Lambda^{b_k}V_k\bigr)^\Gamma .
\]
We call $b$ a \emph{block} if $F_b\ne0$. Since $\Lambda^3V$ is the direct sum of the spaces $\bigotimes_i\Lambda^{b_i}V_i$, the space $(\Lambda^3V)^\Gamma$ is the direct sum of the $F_b$, and the same holds for $V^*$, with the same blocks.

\needspace{4\baselineskip}
\begin{corollary}\label{cor:cone}
In this situation, if $(d_1,\dots,d_k)$ is a combination with non-negative real coefficients of blocks, then $\Gamma$ is conjugate to a subgroup of $\Ad(\PGL_3(\C))$.
\end{corollary}

\begin{proof}
By Schur's lemma the centralizer of $\Gamma$ in $\GL(V)$ is the torus of the elements $c=(c_1,\dots,c_k)$ acting on $V_i$ by the scalar $c_i$, and $Z$ is the identity component of the subgroup where $\prod_ic_i^{d_i}=1$. Let $f$ be an invariant $3$-form on $V$ whose component in the summand of each block is not zero. If $f$ is not semistable for $Z$, the Hilbert--Mumford criterion gives a one-parameter subgroup $s\mapsto(s^{m_1},\dots,s^{m_k})$ of $Z$ under which $f$ tends to $0$ as $s\to0$. It multiplies the component of the block $b$ by $s^{-\sum_im_ib_i}$, so $\sum_im_ib_i<0$ for every block, while $\sum_im_id_i=0$. This contradicts the hypothesis. So $f$ is semistable for $Z$, and \cref{prop:semistable} applies.
\end{proof}

For instance, when $V$ has two constituents, of dimensions $2$ and $6$, and the vectors $(1,2)$ and $(0,3)$ are blocks, the corollary applies, since $(2,6)=2\,(1,2)+\tfrac23(0,3)$.

\subsection{Normal subgroups and constituents of small dimension}\label{ss:four-lemmas}
This subsection collects the lemmas on the structure of $\Gamma$ that \cref{ss:proof-shape} uses in the cases where the count of invariant $3$-forms does not decide: an average over a normal subgroup, two lemmas on characters of order $2$ and on constituents of dimension $2$, a bound for invariant trilinear forms, Clifford's theory for a character of order $2$ or $3$, and a case in which $\Gamma$ is the alternating group on four letters.

In the rest of this section $\Gamma\subset\GL(V)$ is a reductive subgroup of $G_2$ shape with $V^\Gamma=0$. A closed normal subgroup of $\Gamma$ is reductive, since its unipotent radical is normal in $\Gamma$.

\needspace{8\baselineskip}
\begin{lemma}\label{lem:projection}
Let $K$ be a closed normal subgroup of $\Gamma$, let $W$ be a subrepresentation of $V$, and let $h\in \Gamma$. If $\tr_W(hk)$ is a positive real number for every $k\in K$, then $W^K\ne0$. If the function $k\mapsto\tr_W(hk)$ on $K$ is constant and $W^K=0$, the constant is $0$.
\end{lemma}

\begin{proof}
The group $K$ is reductive, so it has a maximal compact subgroup $K_c$ that is Zariski dense in it, also when $K$ is not connected \cite[Section~2.4(2) and Theorem~2.4]{Ber15}. For the Haar measure of mass one on $K_c$, the operator $e=\int_{K_c}\rho_W(k)\,dk$ is the projector of $W$ onto $W^{K_c}=W^K$ along the other isotypic components. The space $W^K$ is stable under $h$, because $K$ is normal in $\Gamma$, and
\[
\int_{K_c}\tr_W(hk)\,dk=\tr_W(\rho_W(h)e)=\tr_{W^K}(h).
\]
If the integrand is positive on $K_c$, the left side is positive and $W^K\ne0$. If it is equal to a constant $c$ and $W^K=0$, then $c=0$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:quadratic}
\begin{enumerate}
\item Let $\epsilon$ be a non-trivial character of $\Gamma$ with values in $\{\pm1\}$ such that every $h\in\Gamma$ with $\epsilon(h)=-1$ has the eigenvalue $-1$ on $V$. Then $V\cong\epsilon V$. This applies to the determinant of an orthogonal constituent of $V$ of odd dimension or of dimension $2$, if this determinant is not trivial.
\item No character of order $2$ occurs in $V$, and the number of characters in $V$ is even.
\item An irreducible constituent $U$ of $V$ of odd dimension is not isomorphic to $\epsilon U$ for any character $\epsilon$ of $\Gamma$ of order $2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:elements}(b), the character of $V$ vanishes where $\epsilon=-1$, so $V$ and $\epsilon V$ have the same character. An orthogonal transformation of determinant $-1$ of a space of odd dimension, or of a space of dimension $2$, has the eigenvalue $-1$.

(b) If a character $\epsilon$ of order $2$ occurred in $V$, the hypothesis of (a) would hold for it, and the trivial character would occur in $\epsilon V\cong V$, against $V^\Gamma=0$. Since $V\cong V^*$, the characters in $V$ come in pairs $\chi,\chi^{-1}$ with $\chi\ne\chi^{-1}$.

(c) The determinants of $U$ and of $\epsilon U$ differ by $\epsilon$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:plane}
Let $D$ be a self-dual constituent of $V$ of dimension $2$.
\begin{enumerate}
\item If $D$ is symplectic, the image of $\Gamma$ in $\GL(D)$ contains $-1$.
\item If $D$ is orthogonal, then $\delta=\det D$ is a character of order $2$, $V\cong\delta V$, and the restriction of $D$ to the kernel $N$ of $\delta$ is the sum of two distinct characters, inverse to each other.
\item Suppose that $-1$ is in the image of $\Gamma$ in $\GL(D)$, and let $K$ be the kernel of $\Gamma\to\GL(D)$. Then $V=D\oplus W$ with
\[
\sum_{U}\sigma_U\dim U=2,
\]
where $U$ runs over the irreducible constituents of $W$ with multiplicity, and $\sigma_U\in\{0,1,-1\}$ is $0$ unless $K$ acts trivially on $U$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The image $J$ is an irreducible reductive subgroup of $\SL_2(\C)$. If its identity component is not trivial, it is $\SL_2(\C)$ or a maximal torus, and in the second case an element which exchanges the two weight lines has square $-1$. If $J$ is finite of even order, its element of order $2$ is $-1$. A finite group of odd order has no self-dual irreducible representation other than the trivial one, since for a self-dual irreducible character the sum of its values at the squares of the elements is the order of the group up to sign, and squaring is a bijection.

(b) The image of $\Gamma$ lies in the orthogonal group of $D$ and not in its identity component, which is a torus. So $\delta\ne1$, and \cref{lem:quadratic}(a) applies. The group $N$ acts through the torus, by two characters inverse to each other. If they were equal, $N$ would act by scalars, and an eigenline of an element outside $N$ would be stable under $\Gamma$.

(c) Let $g\in \Gamma$ act by $-1$ on $D$. For $k\in K$ the element $gk$ has the eigenvalue $-1$, so $\tr_V(gk)=0$ by \cref{lem:elements}(b), and $\tr_W(gk)=2$. With the projector $e$ of the proof of \cref{lem:projection} we get $\tr_W(ge)=2$. The space of $K$-invariants of a constituent $U$ is stable under $\Gamma$, so it is $0$ or $U$. In the second case $g$ is central in the image of $\Gamma$ in $\GL(U)$ and its square acts trivially, so $g$ acts on $U$ by a sign $\sigma_U$.
\end{proof}

\begin{lemma}\label{lem:pencil}
Let $K$ be a group and let $D$, $D'$, $L$ be irreducible representations of $K$ of dimension $2$. Then the space of $K$-invariant trilinear forms on $D\times D'\times L$ has dimension at most $1$.
\end{lemma}

\begin{proof}
An invariant form $t$ gives an equivariant map $m_t\colon D\to\operatorname{Hom}(D',L^*)$, and $d\mapsto\det m_t(d)$ is an equivariant quadratic map from $D$ to the line $\det D'^*\otimes\det L^*$. The space of such maps has dimension at most $1$, by Schur's lemma applied to the associated bilinear maps. If there were two independent invariant forms $t_1,t_2$, the determinant of $m_{xt_1+yt_2}$ would be a quadratic form in $(x,y)$ times a fixed map, so it would vanish for some $(x,y)\ne0$. For the form $t=xt_1+yt_2\ne0$ the map $m_t$ is injective, and its image is a plane of homomorphisms of rank at most $1$. The non-zero homomorphisms of such a plane have a common kernel or a common image. This line in $D'$ or in $L^*$ is stable under $K$, a contradiction.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}[compare Clifford \cite{Cli37}]\label{lem:clifford}
Let $G$ be a group, let $\omega$ be a character of $G$ of prime order $\ell$, with kernel $K$, and let $U$ be an irreducible representation of $G$ of finite dimension over $\C$ such that $U\cong\omega U$. Then $\ell$ divides $\dim U$, and the restriction of $U$ to $K$ is the direct sum of $\ell$ subrepresentations $U_1,\dots,U_\ell$ of dimension $\dim U/\ell$ that are irreducible, pairwise non-isomorphic, and permuted cyclically by every element of $G$ outside $K$.
\end{lemma}

\begin{proof}
An isomorphism of $U$ with $\omega U$ is a linear automorphism $\vartheta$ of $U$ with $\vartheta g=\omega(g)\,g\vartheta$ for $g\in G$. Its power $\vartheta^\ell$ commutes with $G$, so it is a scalar by Schur's lemma, and we normalize $\vartheta$ so that $\vartheta^\ell=1$. Then $U$ is the direct sum of the eigenspaces $U_\zeta$ of $\vartheta$, for $\zeta^\ell=1$. They are stable under $K$, and $gU_\zeta=U_{\omega(g)\zeta}$ for $g\in G$. As $\omega(g)$ runs through all $\ell$-th roots of unity, the $\ell$ spaces $U_\zeta$ have the same dimension, which is $\dim U/\ell$, and an element $g$ outside $K$ permutes them cyclically, since $\omega(g)$ is then a primitive $\ell$-th root of unity.

If $U'$ is a subspace of $U_1$ stable under $K$, the space $gU'$ depends only on the class of $g$ modulo $K$, and the sum of the $\ell$ spaces $gU'$ is stable under $G$ and meets $U_1$ in $U'$. So $U'$ is $0$ or $U_1$, and $U_1$ is irreducible under $K$. So are the other spaces $U_\zeta$, its translates.

The group $G/K$, cyclic of order $\ell$, acts on $\operatorname{End}_K(U)$ by conjugation, and $\operatorname{End}_K(U)$ is the sum of the eigenspaces of this action, which belong to the characters $\omega^j$, $0\le j<\ell$. If $gTg^{-1}=\omega(g)^jT$ for all $g$, then $T\vartheta^j$ commutes with $G$, so $T$ is a multiple of $\vartheta^{-j}$. Hence $\dim\operatorname{End}_K(U)=\ell$, and the $\ell$ irreducible representations $U_\zeta$ of $K$ are pairwise non-isomorphic.
\end{proof}

\begin{lemma}\label{lem:A4}
Suppose that $V=\chi\oplus\chi^{-1}\oplus A\oplus B$ with a character $\chi$ of $\Gamma$ of order $3$ and self-dual irreducible representations $A$ and $B$ of dimension $3$ such that $A\cong\chi A$ and $B\cong\chi B$. Then $\Gamma$ is isomorphic to the alternating group on four letters, $A$ and $B$ are both its irreducible representation of dimension $3$, and $\Gamma$ is conjugate in $\GL(V)$ to a subgroup of $\Ad(\PGL_3(\C))$.
\end{lemma}

\begin{proof}
Let $K=\ker\chi$. By \cref{lem:clifford}, the restriction of $A$ to $K$ is a sum of three distinct characters, permuted cyclically by $\Gamma/K$, which has order $3$. Their inverses are these characters again, because $A$ is self-dual, and an involution of a set of three elements that commutes with a cyclic permutation is trivial. It follows that the three characters have order $2$, and the same holds for $B$. Since $K$ acts trivially on $\chi^{\pm1}$ and $V$ is faithful, $K$ is a finite group of exponent $2$. Its non-trivial elements have trace $0$ on $V$ by \cref{lem:elements}(b), so $\dim V^K=8/|K|$. But $V^K=\chi\oplus\chi^{-1}$. The group $K$ has order $4$, and $\Gamma$ has order $12$ and permutes the three non-trivial characters of $K$ transitively. Thus $\Gamma$ is the alternating group on four letters, $A$ and $B$ are both its irreducible representation of dimension $3$, induced from a non-trivial character of $K$, and
\[
V\cong\chi\oplus\chi^{-1}\oplus A\oplus A\cong(A\otimes A^*)/\C
\]
as representations of $\Gamma$. An isomorphism of $V$ with $\fsl(A)$ conjugates $\Gamma$ to the image under $\Ad$ of its image in $\PGL(A)$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:shape}}{the theorem}}\label{ss:proof-shape}
Part (a) is \cref{prop:identities}. For part (b), let $\Gamma$ be as in \cref{ss:four-lemmas}. By \eqref{eq:counts},
\begin{equation}\label{eq:count3}
\dim(\Lambda^3V)^\Gamma=\dim\operatorname{End}_\Gamma(V).
\end{equation}
By \cref{lem:quadratic}(b) the number of characters in $V$ is $0$, $2$, $4$, $6$ or $8$. We treat these cases in turn, and within each the dimensions of the other constituents. When no character occurs in $V$, these dimensions form one of the partitions $(8)$, $(2,6)$, $(3,5)$, $(4,4)$, $(2,3,3)$, $(2,2,4)$, $(2,2,2,2)$. The table lists the cases and their outcomes; the case $(2,2,4)$ and the cases with two characters are those singled out at the beginning of the section. We use repeatedly that $\Lambda^2U\cong U^*\otimes\det U$ for a representation $U$ of dimension $3$, that $\Lambda^3U\cong U^*\otimes\det U$ for $U$ of dimension $4$, and that these are irreducible when $U$ is.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Characters&Other constituents&Outcome\\
\midrule
$0$&$(8)$&\cref{prop:irreducible}\\
&$(2,6)$, $(3,5)$, $(2,3,3)$, $(2,2,2,2)$&\cref{cor:cone}\\
&$(4,4)$, self-dual and not isomorphic&\cref{cor:cone}\\
&$(4,4)$, otherwise&does not occur\\
&$(2,2,4)$&does not occur\\
$2$&$(2,4)$, $(2,2,2)$, $(6)$&does not occur\\
&$(3,3)$, dual and not self-dual&\cref{cor:cone}\\
&$(3,3)$, self-dual&\cref{lem:A4}\\
$4$, $6$&&does not occur\\
$8$&&$\Gamma\cong(\Z/3)^2$\\
\bottomrule
\end{tabular}
\end{center}

\subsubsection*{Dimensions $(2,6)$} Let $V=D\oplus W$. Both constituents are self-dual. By \eqref{eq:count3}, and since $\Lambda^2D\otimes W$ has no invariant,
\[
\dim(\Lambda^3W)^\Gamma+\dim\operatorname{Hom}_\Gamma(D,\Lambda^2W)=2 .
\]
We show that each term is at most $1$. By \cref{lem:plane}(c) the image of $\Gamma$ in $\GL(D)$ does not contain $-1$, as $\pm6\ne2$. By \cref{lem:plane}(a) and (b), $D$ is orthogonal, $W\cong\delta W$, and $D$ restricts to $N=\ker\delta$ as $\lambda\oplus\lambda^{-1}$ with $\lambda\ne\lambda^{-1}$. By \cref{lem:clifford}, applied to $\delta$ and $W$, the restriction of $W$ to $N$ is the sum of two subrepresentations $R$ and $R'$ of dimension $3$, irreducible, not isomorphic, and exchanged by every element $\gamma\in\Gamma$ outside $N$. Restriction to the line of $\lambda$ embeds $\operatorname{Hom}_\Gamma(D,\Lambda^2W)$ in $\operatorname{Hom}_N(\lambda,\Lambda^2W)$. Now $\Lambda^2W=\Lambda^2R\oplus\Lambda^2R'\oplus R\otimes R'$ under $N$, the first two terms are irreducible of dimension $3$, and $\lambda$ occurs at most once in $R\otimes R'$. This bounds the second term. A $\Gamma$-invariant in $\Lambda^3W=\det R\oplus\det R'\oplus(\Lambda^2R\otimes R')\oplus(R\otimes\Lambda^2R')$ is determined by its components in $\det R$ and in $\Lambda^2R\otimes R'$, because $\gamma$ exchanges the first two summands and the last two. The first component is not zero only if $\det R=1$, and the second only if $R'\cong R\otimes(\det R)^{-1}$, in which case it lies in a line. Both cannot happen, as $R'\not\cong R$. This bounds the first term.

The vectors $(0,3)$ and $(1,2)$ are blocks. Since $(2,6)=2\,(1,2)+\tfrac23(0,3)$, \cref{cor:cone} applies.

\subsubsection*{Dimensions $(3,5)$} Let $V=U\oplus W$. Both are self-dual of odd dimension, hence orthogonal, and $\det U=\det W$ because $\det V=1$. If this character $\epsilon$ were not trivial, \cref{lem:quadratic}(a) would give $V\cong\epsilon V$ and so $U\cong\epsilon U$, against \cref{lem:quadratic}(c). So $\Lambda^3U$ is trivial and $(3,0)$ is a block. The space $\Lambda^2U\otimes W\cong U\otimes W$ has no invariant, and neither has $\Lambda^3W\cong\Lambda^2W$, as $W$ is orthogonal and irreducible. By \eqref{eq:count3}, $(1,2)$ is a block. Since $(3,5)=\tfrac16(3,0)+\tfrac52(1,2)$, \cref{cor:cone} applies.

\subsubsection*{Dimensions $(4,4)$} Let $V=W_1\oplus W_2$. In $\Lambda^3V$ the summands $\Lambda^3W_i$ have no invariant, and each of $\Lambda^2W_1\otimes W_2$ and $W_1\otimes\Lambda^2W_2$ has at most one when the $W_i$ are self-dual: for $\{i,j\}=\{1,2\}$ an invariant of $\Lambda^2W_i\otimes W_j$ is a $\Gamma$-map from $W_j^*\cong W_j$ to $\Lambda^2W_i$, and the irreducible $W_j$, of dimension $4$, occurs at most once in $\Lambda^2W_i$, since $\dim\Lambda^2W_i=6<8$. If $W_1\cong W_2$, they are self-dual and there are four invariants by \eqref{eq:count3}, which is impossible. If $W_1\not\cong W_2$ and both are self-dual, there are two by \eqref{eq:count3}, so $(2,1)$ and $(1,2)$ are blocks, and $(4,4)=\tfrac43(2,1)+\tfrac43(1,2)$.

There remains $V=W\oplus W^*$ with $W\not\cong W^*$, which we show to be impossible. Here $(\Sym^2V)^\Gamma$ is spanned by the pairing $B$ between $W$ and $W^*$, so $(\Lambda^4V^*)^\Gamma=0$ and $\dim(\Lambda^3V^*)^\Gamma=2$ by \eqref{eq:counts}. The invariant $3$-forms are the sum of $\operatorname{Hom}_\Gamma(\Lambda^2W,W)$ and $\operatorname{Hom}_\Gamma(\Lambda^2W^*,W^*)$, which have the same dimension, namely $1$. Let $f$ be an invariant $3$-form whose component $b\colon\Lambda^2W\to W$ is not zero. As in the proof of \cref{prop:irreducible}, $B([x,y],z)=f(x,y,z)$ defines a Lie bracket on $V$. For $w,w'\in W$ the element $[w,w']$ is orthogonal to $W$, so it lies in $W$, and it is $b(w,w')$. Thus $W$ is a Lie algebra of dimension $4$ on which $\Gamma$ acts irreducibly by automorphisms, with non-zero bracket. It is perfect. But a perfect Lie algebra of dimension $4$ would have a Levi factor $\fsl_2$ and a radical of dimension $1$, and its derived algebra would be $\fsl_2$.

\subsubsection*{Dimensions $(2,3,3)$} Let $V=D\oplus A\oplus B$. The constituent $D$ is self-dual, and by \cref{lem:plane}(c) the image of $\Gamma$ in $\GL(D)$ does not contain $-1$, since $0,\pm3,\pm6\ne2$. Thus $D$ is orthogonal, and $V\cong\delta V$ with $\delta=\det D$. By \cref{lem:quadratic}(c), $B\cong\delta A$. Since $\det A\det B=\delta\ne1$, the spaces $A$ and $B$ are not dual to each other, so both are self-dual and orthogonal. If $\det A\ne1$, \cref{lem:quadratic}(a) gives $V\cong(\det A)V$, so $(\det A)A\cong B=\delta A$ and $\det A=\delta$ by \cref{lem:quadratic}(c). One of $A$, $B$ has trivial determinant, and we name it $A$. In the order $D,A,B$ we find that $(0,3,0)$ is a block, that $(0,1,2)$ is a block because $\Lambda^2B\cong\delta B\cong A$, and that the spaces for $(0,0,3)$, $(0,2,1)$, $(2,1,0)$, $(2,0,1)$, $(1,2,0)$ and $(1,0,2)$ have no invariant: they are $\delta$, $A\otimes B$, $\delta A$, $\delta B$, $D\otimes A$ and $D\otimes A$. By \eqref{eq:count3}, $(1,1,1)$ is a block. The three constituents are pairwise non-isomorphic, and
\[
(2,3,3)=2\,(1,1,1)+\tfrac16(0,3,0)+\tfrac12(0,1,2).
\]

\subsubsection*{Dimensions $(2,2,4)$} We show that this case does not occur. Let $V=D\oplus D'\oplus W$. Both $D\oplus D'$ and $W$ are self-dual. In $\Lambda^3V$ the summands $\Lambda^3W$ and $\Lambda^3(D\oplus D')$ have no invariant, $W\otimes\Lambda^2(D\oplus D')$ has one exactly when $D\otimes D'\cong W$, and the invariants of $\Lambda^2W\otimes(D\oplus D')$ are $\operatorname{Hom}_\Gamma(D\oplus D',\Lambda^2W)$.

Suppose first that $D\otimes D'\cong W$. Then $D$ is isomorphic neither to $D'$ nor to $D'^*$, so both $D$ and $D'$ are self-dual, and \eqref{eq:count3} asks for three invariants. From $\det V=1$ we get $(\det D\det D')^3=1$, so $\det D\det D'=1$ and $\det D=\det D'$. If $D$ and $D'$ are orthogonal, then $D\cong\delta D$ and $D'\cong\delta D'$ for this common determinant $\delta\ne1$, and the tensor product of the two isomorphisms is an endomorphism of $D\otimes D'$ that commutes with $\Gamma$ and is not a scalar. If they are symplectic, $\Lambda^2W=\Sym^2D\oplus\Sym^2D'$. A symplectic representation of dimension $2$ cannot occur in $\Sym^2D$ or in $\Sym^2D'$: it would occur once, and the invariant symmetric form of that space would be non-degenerate on it. So there is only one invariant, a contradiction.

Suppose now that $D\otimes D'\not\cong W$.

\emph{The constituents of dimension $2$.} If $D\cong D'$, then $\dim\operatorname{Hom}_\Gamma(D\oplus D',\Lambda^2W)$ is even, while it is five by \eqref{eq:count3}. So $D\not\cong D'$, three invariants are needed, and $\Lambda^2W$, of dimension $6$, is a sum of three constituents, each isomorphic to $D$ or to $D'$. Since $\Lambda^2W$ is self-dual, $D$ and $D'$ are not dual to each other, so both are self-dual. The space $W$ is orthogonal, since the trivial character does not occur in $\Lambda^2W$, and $\delta=\det W$ is not trivial, since otherwise $\Lambda^2W$ would be the sum of two invariant subspaces of dimension $3$. Name the two constituents so that $D'$ occurs an odd number of times in $\Lambda^2W$. Taking determinants, $\det D'=\det\Lambda^2W=\delta^3=\delta$, and then $\det D=1$ because $\det V=1$. So $D$ is symplectic and $D'$ is orthogonal.

\emph{The kernel.} By \cref{lem:plane}(b) for $D'$, $V\cong\delta V$, and so $D\cong\delta D$ by determinants. By \cref{lem:clifford}, the restriction of $D$ to $N=\ker\delta$ is the sum of two characters, so $N$ acts on $D$ through a maximal torus of $\SL(D)$. By \cref{lem:plane}(a) and (c), applied to $D$, we have $2\sigma_{D'}+4\sigma_W=2$, so the kernel $K$ of $\Gamma\to\GL(D)$ acts trivially on $D'$. Then it acts trivially on $\Lambda^2W$, so it acts on $W$ by $\pm1$. Hence $K$ is central of order at most $2$, and $K\subset N$.

\emph{The abelian subgroup.} The group $N/K$ is a closed subgroup of a torus of dimension $1$. If it is finite, it is cyclic, and $N$ is abelian. If not, the identity component $N^0$ maps onto $N/K$, it is abelian because its commutators lie in the finite group $K$, and $N=N^0K$ is abelian. In both cases $\Gamma$ has an abelian subgroup of index $2$, and its irreducible representations have dimension at most $2$. This contradicts the existence of $W$.

\subsubsection*{Dimensions $(2,2,2,2)$} Let $V=D_1\oplus\dots\oplus D_4$. The summands $\Lambda^2D_i\otimes D_j$ of $\Lambda^3V$ have no invariant, and each $D_i\otimes D_j\otimes D_k$ has at most one, by \cref{lem:pencil}, and $\dim(\Lambda^3V)^\Gamma\le4$. By \eqref{eq:count3} the $D_i$ are pairwise non-isomorphic and the four vectors with three coordinates $1$ are blocks. Their sum is $(3,3,3,3)$, and \cref{cor:cone} applies.

\subsubsection*{Two characters} Let $V=\chi\oplus\chi^{-1}\oplus W$, with $W$ self-dual of dimension $6$, in which no character occurs, and $\chi^2\ne1$. Let $K=\ker\chi$. The space $W^K$ is a representation of the diagonalizable group $\Gamma/K$, so it is zero. If $\chi(h)=-1$ for some $h$, then $\tr_W(hk)=2$ for all $k\in K$, by \cref{lem:elements}(b), which contradicts \cref{lem:projection}. So the image of $\chi$ is a closed subgroup of $\C^\times$ not containing $-1$: it is finite of odd order $n\ge3$. What decides the case is how far $W$ is isomorphic to its twist $\chi W$, as measured by the number $\mu_\chi$ below: it is $0$ when no constituent of $W$ is the twist by $\chi$ of a constituent of $W$, and it takes its largest value, $\dim\operatorname{End}_\Gamma(W)$, exactly when $W\cong\chi W$. Let
\begin{gather*}
\mu=\dim\operatorname{End}_\Gamma(W),\qquad \mu_\chi=\dim\operatorname{Hom}_\Gamma(\chi W,W),\\
p_i=[\chi^i:\Lambda^2W]\quad(i=0,1,2),\qquad c_i=[\chi^i:\Lambda^3W]\quad(i=0,1),
\end{gather*}
so that the index is the power of $\chi$ whose multiplicity is counted, and let $\eta=1$ if $n=3$ and $\eta=0$ otherwise. Then
\begin{equation}\label{eq:two-lines}
c_0=\mu+2-2p_1,\qquad c_1=\mu-2p_0,\qquad \mu-\mu_\chi=p_0-p_2+\eta-1 .
\end{equation}
Indeed $\Lambda^3V=\Lambda^3W\oplus(\chi\oplus\chi^{-1})\Lambda^2W\oplus W$, and comparing the multiplicities of $1$ and of $\chi$ on the two sides of the first identity of \eqref{eq:I1I2} gives $c_0+2p_1=\mu+2$ and $c_1+p_0+p_2+1=\mu_\chi+\eta$. In the same way $\Lambda^4V=\Lambda^4W\oplus(\chi\oplus\chi^{-1})\Lambda^3W\oplus\Lambda^2W$ with $\Lambda^4W\cong\Lambda^2W$, as $\det W=1$, and the second formula of \eqref{eq:counts} reads $2p_0+2c_1=2(1+\mu-p_0)-2$. Since $\mu_\chi\le \mu$ by the Cauchy--Schwarz inequality for multiplicities, \eqref{eq:two-lines} gives
\begin{equation}\label{eq:two-lines-bounds}
p_0\le\tfrac{\mu}{2},\qquad\tfrac{\mu}{2}\le \mu_\chi\le \mu .
\end{equation}
Comparing determinants, an irreducible representation $U$ of dimension $d$ with $\chi^kU\cong U$ has $\chi^{kd}=1$. No irreducible representation of dimension $2$ or $4$ is isomorphic to its twist by $\chi$, and one of dimension $3$ can be only if $n=3$. We go through the possible dimensions of the constituents of $W$.

\emph{Dimensions $(2,4)$.} Here $\mu_\chi=0$ and $\mu=2$, against \eqref{eq:two-lines-bounds}.

\emph{Dimensions $(2,2,2)$.} If two of the three constituents are isomorphic, then all three are self-dual, because $W$ is. A twist by $\chi$ of a self-dual representation of dimension $2$ is not self-dual, as $\chi^4\ne1$. Then $\mu_\chi=0$, against \eqref{eq:two-lines-bounds}. If the three constituents are pairwise non-isomorphic, then $\mu=3$ and $\mu_\chi\ge2$. So two of them are twists by $\chi$ of other ones among them, and since the twists $\chi^kD$, $0\le k<n$, of an irreducible representation $D$ of dimension $2$ are pairwise non-isomorphic, the three constituents are $\chi^{-1}D'$, $D'$, $\chi D'$. Duality permutes them and reverses the direction of the twist, so we may take $D'$ self-dual. From $\det W=1$ we get $(\det D')^3=1$, so $\det D'=1$. Then $\Lambda^2D'$ is trivial and $\chi D'$ is dual to $\chi^{-1}D'$, so $p_0\ge2$, against $p_0\le\tfrac32$.

\emph{Dimension $(6)$.} Here $\mu=1$, so $p_0=0$, and \eqref{eq:two-lines} gives $\mu_\chi=2+p_2-\eta\le1$. Hence $n=3$, $\mu_\chi=1$, $p_2=0$, and $p_1=p_2=0$ because $\chi^2=\chi^{-1}$ and $\Lambda^2W$ is self-dual. It follows that $c_0=3$ and $W\cong\chi W$. By \cref{lem:clifford}, the restriction of $W$ to $K$ is the sum of three irreducible representations of dimension $2$, pairwise non-isomorphic. By \cref{lem:pencil}, $\Lambda^3W$ has at most one invariant under $K$, against $c_0=3$.

\emph{Dimensions $(3,3)$.} Let $W=A\oplus B$. Suppose first $n>3$. Since $\det(\chi^kA)=\chi^{3k}\det A$ and the odd number $n$ divides neither $3$ nor $6$, $A$ is isomorphic neither to $\chi A$ nor to $\chi^2A$, and the same holds for $B$. So $\mu_\chi=0$ if $A\cong B$ and $\mu_\chi\le1$ otherwise. The first contradicts \eqref{eq:two-lines-bounds}. In the second case $\mu=2$, $p_0\le1$ and $\eta=0$, so $\mu-\mu_\chi=p_0-p_2-1\le0$, a contradiction. Hence $n=3$ and $\mu-\mu_\chi=p_0-p_2$.

Suppose that $B\cong A^*\not\cong A$. Then $\mu=2$, and $p_0=1$ since $\Lambda^2A$ and $\Lambda^2A^*$ are irreducible. If $A\not\cong\chi A$, then $p_1=0$ and $c_0=4$. But $\Lambda^3W=\det A\oplus\det A^*\oplus(\Lambda^2A\otimes A^*)\oplus(A\otimes\Lambda^2A^*)$, and if the first and the third summand have an invariant then $\det A=1$ and $A^*\cong A$. This gives $c_0\le3$, a contradiction. Hence $A\cong\chi A$, and likewise for $A^*$. Then $p_1=1$ and $c_0=2$. In the order $\chi,\chi^{-1},A,A^*$, the vectors $(1,0,1,1)$ and $(0,1,1,1)$ are blocks. The blocks inside $\Lambda^3W$ are exchanged in pairs by duality, which exchanges the last two coordinates, and $c_0=2$, so there is one pair of them, with sum $(0,0,3,3)$. The four constituents are pairwise non-isomorphic and
\[
(1,1,3,3)=(1,0,1,1)+(0,1,1,1)+\tfrac13(0,0,3,3),
\]
so \cref{cor:cone} applies.

Otherwise $A$ and $B$ are self-dual. If $\chi A\cong B$, then also $\chi^{-1}A\cong B$ by duality, so $\chi^2A\cong A$ and $B\cong A$. So a twist by $\chi$ does not exchange $A$ and $B$ unless they are isomorphic. If $A\not\cong B$, then $p_0=0$ and $\mu_\chi=\mu+p_2\ge \mu$, so $\mu_\chi=\mu$ and $W\cong\chi W$. If $A\cong B$, then $\mu_\chi>0$. In both cases $A\cong\chi A$ and $B\cong\chi B$, and \cref{lem:A4} applies: $\Gamma$ is the alternating group on four letters and is conjugate to a subgroup of $\Ad(\PGL_3(\C))$.

\subsubsection*{Four characters} We show that this case does not occur. Let the characters be $\chi^{\pm1}$ and $\nu^{\pm1}$, let $W$ be the complement of their sum, of dimension $4$, in which no character occurs, and let $K=\ker\chi\cap\ker\nu$. As before $W^K=0$. If $\chi(h)=-1$, then $\tr_W(hk)=2-\nu(h)-\nu(h)^{-1}$ for all $k\in K$, by \cref{lem:elements}(b), and this is $0$ by \cref{lem:projection}. So
\begin{equation}\label{eq:four-lines}
\chi(h)=-1\ \Longrightarrow\ \nu(h)=1,\qquad\nu(h)=-1\ \Longrightarrow\ \chi(h)=1 .
\end{equation}
We claim that there is $h\in \Gamma$ such that $z=\chi(h)$ and $w=\nu(h)$ are roots of unity of odd order different from $1$. If neither $\chi$ nor $\nu$ takes the value $-1$, their images are finite of odd order, and $h$ can be taken outside the two proper subgroups $\ker\chi$ and $\ker\nu$. If $\chi$ takes the value $-1$, then by \eqref{eq:four-lines} $\nu$ is trivial on a coset of $\ker\chi$, so on $\ker\chi$, and it does not take the value $-1$. So $\nu$ factors through $\chi$ and has finite odd order. The image of $\chi$ is then finite, since $\C^\times$ has no non-trivial finite quotient, and cyclic of order $2^rm$ with $m$ odd. Here $m>1$, because the image of $\nu$ is a quotient of the image of $\chi$, of odd order, and is not trivial. If $h_0$ maps to a generator of the image of $\chi$, then $h=h_0^{2^r}$ has the required property: $\chi(h)$ has order $m$, and $\nu(h)\ne1$ because $\nu(h_0)$ generates the image of $\nu$, which has odd order. This proves the claim. For this $h$ and for $k\in K$, the element $hk$ acts on the four characters by $z^{\pm1}$ and $w^{\pm1}$. By \cref{lem:elements}(d), $\tr_W(hk)=2+u+u^{-1}$ with $u\in\{zw,zw^{-1}\}$, a root of unity of odd order. These numbers are positive, and \cref{lem:projection} gives $W^K\ne0$, a contradiction.

\subsubsection*{Six characters} This case does not occur either. The common kernel $K$ of the six characters has six eigenvalues $1$ at each of its elements, so its elements are unipotent by \cref{lem:elements}(c), and $K$ is trivial because it is reductive. Then $\Gamma$ is diagonalizable, and the complement of the sum of the six characters, of dimension $2$, is not irreducible.

\subsubsection*{Eight characters} Then $\Gamma$ is diagonalizable, and $V$ is the sum of characters $\chi_i^{\pm1}$, $1\le i\le4$, none of which has order $1$ or $2$. Every element of $\Gamma$ has the eigenvalue $1$, so $\Gamma$ is the union of the four subgroups $\ker\chi_i$. A kernel of infinite index meets each connected component of $\Gamma$ in a proper closed subset, so the kernels of finite index already cover $\Gamma$, and they contain $\Gamma^0$. In the finite group $\Gamma/\Gamma^0$ we have at most four subgroups of index at least $3$. If all indices were at least $4$, they could not cover the group, since they share the identity. So one of them, say $\ker\chi_1$, has index $3$. Each of the others contains at most $\tfrac23\cdot\tfrac13$ of the group outside $\ker\chi_1$, and $\tfrac23$ of the group has to be covered. There is equality throughout: the four characters have order $3$, their kernels are distinct, and two of the kernels $\ker\chi_i$, $i\ge2$, meet inside $\ker\chi_1$. Since $V$ is faithful, $\Gamma$ is a finite group of exponent $3$, that is, a vector space over the field with three elements, and the four kernels are hyperplanes, of which any two meet in the same subspace of codimension $2$. By faithfulness this subspace is zero, so $\Gamma\cong(\Z/3)^2$, and $V$ is the sum of its eight non-trivial characters. The image in $\PGL_3(\C)$ of the Heisenberg group of order $27$, generated by a cyclic permutation matrix $P$ and the diagonal matrix $Q$ with entries the cube roots of unity, is isomorphic to $(\Z/3)^2$, and it acts on the basis $P^iQ^j$, $(i,j)\ne(0,0)$, of $\fsl_3$ through its eight non-trivial characters. So $V\cong\fsl_3$ as representations of $\Gamma$, and $\Gamma$ is conjugate into $\Ad(\PGL_3(\C))$.

This completes the proof of \cref{thm:shape}. \qed

\appendix
\section{A section transverse to the discriminant}\label{sec:complements}

The existence of the section used in \cite[Lemma~16.25]{HD26} to pass from the global weighted identity to the local one at a place $v$ is stated there, with a proof that outlines how the Bertini--Poonen sieve of \cite[Section~16.6.3]{HD26} applies. We write the sieve out, with the exact number of excluded jets at each point, when the residue field has more than $N_G$ elements; this suffices for \cref{ss:sources}, where the twisted weighted fundamental lemma is needed only outside a finite set of places, which may be enlarged. The section is one of a bundle of invariant polynomials, with prescribed jets on a divisor $Z$ and transverse to the reduced discriminant away from $Z$, and the sieve rests on a theorem of Poonen \cite[Theorem~8.1]{Poo03}; from \cite{HD26} the proof takes the bound for the number of excluded jets \cite[pp.~169--170]{HD26} and, in part (c), \cite[Theorem~13.24]{HD26}.

We keep the notation of \cite[Section~16.6]{HD26}, which we recall; the letters of this appendix are independent of the rest of the paper. Let $X_0$ be a smooth projective geometrically connected curve over a finite field $k_v=\mathbb{F}_q$ and $v$ a point of $X_0$. Let $G$ be a quasi-split reductive group over $X_0$, with $N_G$ positive roots, such that the characteristic of $k_v$ does not divide the order of its Weyl group, let $M$ be a Levi subgroup of $G$, and let $M'$ be the group of an elliptic endoscopic datum of $M$. Let $D'$ be an effective divisor of positive degree on $X_0$, and $\mathfrak{c}_{M',mD'}$ the vector bundle on $X_0$ of the invariant polynomials on the Lie algebra of $M'$, twisted by $mD'$, with the reduced divisor $\Delta\subset\mathfrak{c}_{M',mD'}$ defined by the discriminant of $G$. Let $Z$ be an effective divisor on $X_0$ that contains $v$ and the support of $D'$, on which a jet of a section of $\mathfrak{c}_{M',mD'}$ is prescribed as in \cite[Section~16.6.2]{HD26}: at $v$ the jet fixes the valuation of the discriminant, and at the other points of $Z$ it is $G$-regular. We call a section $a$ \emph{transverse at} a closed point $x$ if $a^*\Delta$ has multiplicity at most $1$ at $x$.

\needspace{5\baselineskip}
\begin{lemma}\label{lem:sieve}
Let $V_m\subset H^0(X_0,\mathfrak{c}_{M',mD'})$ be the affine space of the sections with the prescribed jets on $Z$, and suppose that $q>N_G$.
\begin{enumerate}
\item For $m$ large there is an $a\in V_m$ that is transverse at every closed point $x\notin|Z|$.
\item The split Cartan subalgebra over $k_v$ contains a $G$-regular element $t_\infty$, as is used in \cite[Section~16.6.2]{HD26}. The same holds in \cite[Section~17.6]{HD26}, where the two groups of the pair have the same root hyperplanes \cite[Proposition~17.5]{HD26}.
\item In the setting of \cite[Sections~16.6.1 and~16.6.2]{HD26}, or of \cite[Section~17.6]{HD26} for each of its two groups with $M'=M$, let $a$ be as in \textup{(a)}, and let $t_\infty$ be the element of \textup{(b)} used to prescribe the value $a(\infty)=\chi_{M'}(t_\infty)$. Then the point $(a,t_\infty)$ of the cameral base of $M'$ \cite[Definitions~3.1 and~3.27]{HD26} maps into the good locus of the cameral base of $G$ \cite[Definition~13.6]{HD26} once $m$ is large.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A section lying in $\Delta$ is transverse at no point. Put $r=\operatorname{rk}\mathfrak{c}_{M'}$ and $q_x=|k(x)|$, and let $c_x$ be the number of jets modulo $\mathfrak{m}_x^2$, that is, of sections of $\mathfrak{c}_{M'}$ over $\operatorname{Spec}\mathcal{O}_x/\mathfrak{m}_x^2$, on which a local equation of $\Delta$ vanishes. These are exactly the jets to avoid, since the multiplicity of $a^*\Delta$ at $x$ is at most $1$ exactly when a local equation of $\Delta$ does not vanish on the jet of $a$ modulo $\mathfrak{m}_x^2$. For a set $U$ of closed points write $P_R(U)$ for the product of the factors $1-c_xq_x^{-2r}$ over the $x\in U$ with $q_x<R$, and $P(U)$ for the product over all $x\in U$, and put $U_0=X_0\smallsetminus|Z|$. For fixed $R$ and $m$ large, the restriction to the union of $Z$ and of the first-order neighborhoods $\operatorname{Spec}\mathcal{O}_x/\mathfrak{m}_x^2$ of the $x\in U_0$ with $q_x<R$ is surjective, so the proportion of the sections in $V_m$ that are transverse at all these $x$ is $P_R(U_0)$.
Prescribing the jets on $Z$ keeps the fraction $q^{-r\deg Z}$ of all sections for $m$ large, a factor that does not depend on $m$.

For the other points, write $\mathfrak{c}_{M',mD'}=\bigoplus_e\mathcal{E}_e(emD')$, the sum over the degrees $e$ of the invariants. For each $e$ choose sections of $\mathcal{E}_e(N_eD')$ that form a basis of the fiber at each point of $\operatorname{supp}D'$; they exist for $N_e$ large, by the vanishing of $H^1$ after these values are imposed. They give injections $\mathcal{O}((em-N_e)D')^{\operatorname{rk}\mathcal{E}_e}\hookrightarrow\mathcal{E}_e(emD')$ whose cokernels $\mathcal{Q}_e$ are torsion sheaves supported away from $\operatorname{supp}D'$, the same for every $m$. Fix $m_0$ with $(em_0-N_e)\deg D'>2g-2$ for every $e$, where $g$ is the genus of $X_0$, so that $H^1(X_0,\mathcal{O}((em-N_e)D'))$ vanishes for $m\ge m_0$, and lift each of the finitely many elements of $\bigoplus_eH^0(X_0,\mathcal{Q}_e)$ to a section of $\bigoplus_e\mathcal{E}_e(em_0D')$. For every $m\ge m_0$ the space $H^0(X_0,\mathfrak{c}_{M',mD'})$ is then the disjoint union of the translates of $\prod_eL((em-N_e)D')^{\operatorname{rk}\mathcal{E}_e}$ by these same lifts, where $L(D)=H^0(X_0,\mathcal{O}(D))$. Let $U\subset U_0$ be a non-empty open set on which the chosen sections give frames and $\Delta$ is cut out by one equation $f$. In these coordinates a translate is the set of $s+y$ with $s$ a fixed tuple of functions regular on $U$ and $y$ in that product, so $f(s+y)$ is a polynomial in $y$ that does not depend on $m$. It is squarefree over the function field, and it has the same counts $c_x$, since translation permutes the jets. As all the degrees $(em-N_e)\deg D'$ tend to infinity, Poonen's theorem \cite[Theorem~8.1]{Poo03}, for the ring of functions regular on $U$ with $X_0\smallsetminus U$ as its finite set of places, gives on each translate the limiting proportion $P(U)$ for the sections transverse at every $x\in U$.

Take $R$ larger than $q_x$ for every $x\in U_0\smallsetminus U$. A section in $V_m$ that is transverse at every $x\in U_0$ with $q_x<R$ but not at every $x\in U_0$ is transverse at every $x\in U$ with $q_x<R$ but not at every $x\in U$. On each translate the sections transverse at every $x\in U$ with $q_x<R$ have the proportion $P_R(U)$ once $m$ is large, by the surjectivity onto the jets at these finitely many points, and they include those transverse at every $x\in U$. As $H^0(X_0,\mathfrak{c}_{M',mD'})$ is the disjoint union of a fixed finite number of translates of the same size, the proportion among all sections of those transverse at every $x\in U$ with $q_x<R$ but not at every $x\in U$ tends to $P_R(U)-P(U)$. By the factor $q^{-r\deg Z}$ above, the upper limit of the proportion of these sections in $V_m$ is at most
\[
q^{r\deg Z}\bigl(P_R(U)-P(U)\bigr).
\]
This bound tends to $0$ as $R\to\infty$, since $c_x=O(q_x^{2r-2})$ \cite[pp.~169--170]{HD26} and $\sum_xq_x^{-2}<\infty$. For $m$ large the proportion of the sections in $V_m$ that are transverse at every $x\in U_0$ is $P_R(U_0)$ minus the proportion of those just bounded, so, as $P_R(U_0)\to P(U_0)$, it tends to $P(U_0)$.

Every factor of $P(U_0)$ is positive. Indeed, the $k(x)$-form of the Cartan subalgebra defined by the Frobenius at $x$ has $q_x^r$ points, at most $q_x^{r-1}$ on each of the $N_G$ root hyperplanes, since the residue characteristic does not divide the order of the Weyl group \cite[Definition~2.1]{HD26} and so the differential of no root vanishes on the Cartan subalgebra. As $q_x\ge q>N_G$, some point lies on no root hyperplane, and no jet based at its image is counted in $c_x$. Since $\sum_xc_xq_x^{-2r}<\infty$, the product $P(U_0)$ is then positive, so for $m$ large some $a\in V_m$ is transverse at every $x\in U_0$.

(b) The same count over $k_v$ gives a point of the split Cartan subalgebra on no root hyperplane, and it applies to both groups of a pair with the same root hyperplanes.

(c) In both settings the prescribed value at $\infty\in|Z|$ is $a(\infty)=\chi_{M'}(t_\infty)$, where $\chi_{M'}$ is the Chevalley map. Since the jet at $v$ fixes the valuation of the discriminant there and the prescribed values at the points of $Z$ other than $v$ are $G$-regular, the assertion follows from \cite[Theorem~13.24]{HD26} with $H=M'$ and exceptional set $\{v\}$. That theorem is stated for groups of good characteristic in the sense of \cite[Definition~2.1]{HD26}, which asks besides that the maximal torus of $G$ have monodromy of order prime to the characteristic; the group $G$ constructed in \cite[Section~16.6.1]{HD26} has this property, and so has each of the two groups of \cite[Section~17.6]{HD26}, which are obtained by the same twisting \cite[Lemma~16.24]{HD26} from a datum in good characteristic \cite[Definition~17.4]{HD26}.
\end{proof}
\section{A weak transfer for the definite forms of \texorpdfstring{$\SO_8$}{SO₈}}\label{sec:taibi}

Let $N_z$ be the norm form of an octonion algebra over $F$ that is definite at some real place. This appendix proves that every discrete automorphic representation of the group $\SO(N_z)$ has, at almost all places, the Satake classes of a discrete Arthur parameter of $\SO_8$ (\cref{lem:taibi}); this is what \cref{lem:SO8-parameter} uses. For inner forms of classical groups, \cite[Theorem~2.5.2 and Corollary~2.5.3]{Shi24} give a weak transfer whose parameter is a conjugate self-dual formal sum $\isosum_i\mu_i\boxtimes\nu_{n_i}$, not necessarily discrete; what the proof of \cref{prop:landing-cuspidal} needs, through \cref{lem:SO8-parameter}, is that for $\SO(N_z)$ it is a discrete Arthur parameter of $\SO_8$, and this comes from the infinitesimal characters at the real places where $N_z$ is definite.

The multiplicity formula of Ta\"ibi \cite[Theorem~4.0.1]{Tai19} for such groups is stated over a totally real field \cite[Section~3.1]{Tai19} and prescribes the outer automorphism orbit of the infinitesimal character at every archimedean place. Here $F$ may have complex places, and we prescribe only the norm $t$ of the imaginary part of the infinitesimal character and its orbits at the real places where $N_z$ is definite. With this one change we follow \cite[Section~4]{Tai19} up to the identity $(\ast)$ below and the discreteness of the parameters that occur in it; the multiplicity formula itself is not needed. In this appendix $G=\SO(N_z)$, and the discrete Arthur parameters of $\SO_8$ are those of \cref{ss:lift}.

\needspace{4\baselineskip}
\begin{lemma}[A weak transfer for the definite forms]\label{lem:taibi}
For every discrete automorphic representation $\sigma$ of $G(\A)$ there is a discrete Arthur parameter $\psi$ of $\SO_8$ such that, for almost all $v$, the class $c(\Pi_{\psi,v})$ is the image of $c(\sigma_v)$ in $\GL_8(\C)$.
\end{lemma}

The notation of the proof is the following. We write $S_0$ for the set of the real places of $F$ at which $N_z$ is definite; it is not empty. For an infinitesimal character $\nu=(\nu_v)_{v\mid\infty}$ we put
\[
t(\nu)=\Bigl(\sum_{v\mid\infty}\|\mathrm{Im}\,\nu_v\|_v^2\Bigr)^{1/2},
\]
with the norms $\|\cdot\|_v$ of \cite[Section~4]{Tai19}, which are invariant under the Weyl group and the outer automorphism; this is a Hermitian norm as in \cite[Section~3.1]{Art13}, by which the terms of the trace formula are indexed. For a real number $t\ge0$ let $\mathcal{A}^2_t(G)$ be the sum of the irreducible subrepresentations $\sigma$ of the space $\mathcal{A}^2(G)$ of square-integrable automorphic forms on $G(\A)$ with $t(\nu_\sigma)=t$, where $\nu_\sigma=(\nu_{\sigma_v})_{v\mid\infty}$ is the infinitesimal character of $\sigma$. For $v\in S_0$ let $\tilde\nu_v$ be the orbit under $\mathrm{Out}(G_{F_v})$ of an algebraic regular infinitesimal character of $G(F_v)$, and let $\mathcal{A}^2_t(G,\tilde\nu_{S_0})$ be the sum of the $\sigma$ in $\mathcal{A}^2_t(G)$ with $\nu_{\sigma_v}\in\tilde\nu_v$ for all $v\in S_0$. At each place $v$ we write $\delta_v$ for the outer automorphism of $G_{F_v}$ induced by a reflection defined over $F$, as in \cite[Section~3.4]{Tai19}; it has order two and is not the triality automorphism $\theta$ of the other sections. At the archimedean places we take maximal compact subgroups stable under $\delta_v$. The test functions are the $f=\prod_vf_v$, smooth of compact support on $G(\A)$, that are bi-finite under these maximal compact subgroups and whose orbital integrals at every place $v$ are invariant under $\delta_v$.

\begin{proof}
\emph{The group.} The form $N_z$ is a $3$-fold Pfister form, so its discriminant is trivial and $G$ is the pure inner twist of the split group $\SO_8$ given by the class of $N_z$. An isotropic Pfister form is hyperbolic, and $N_z$ is isotropic at every place outside $S_0$, so the twist is trivial there, while $G(F_v)$ is compact for $v\in S_0$. Since $S_0$ is not empty, $N_z$ is anisotropic over $F$, so $G$ has no proper parabolic subgroup over $F$ and only the term of $G$ occurs in \cite[(3.1.1)]{Art13}. As the twist is given, we do not need the classification of such twists in \cite[Proposition~3.1.2]{Tai19}, which assumes $F$ totally real.

\emph{The stabilization at a family.} Fix $t$ and group the terms by the family $c$ of their images in $\GL_8(\C)$ at almost all places. Write $\mathcal{A}^2_{t,c}(G)$ for the corresponding part of the discrete spectrum. We apply the stabilization and the stable expansion as in \cite[proof of Theorem~4.0.1, (10)]{Tai19}, using \cite[(3.2.3), Lemma~3.3.1, (3.3.10), Proposition~3.4.1 and Theorem~4.1.2]{Art13}.
The stabilization \cite[(3.2.3)]{Art13} is that of the trace formula of $G$; \cite[Section~3.2, p.~135]{Art13} states it
for every connected group, from the weighted fundamental lemma. Among the endoscopic groups of $G$ there are quasi-split
groups that are not split, which \cite[Th\'eor\`eme~19.1.1]{CL12} does not cover; so, on the account of
\cref{ss:sources}, it rests on \cite{HD26} and \cref{lem:sieve}, as does the classification of \cite{Art13}, from which
the stable multiplicity formula \cite[Theorem~4.1.2]{Art13} for the endoscopic groups is taken. For test functions that are bi-invariant under a fixed compact open subgroup at the finite places and have fixed types at the archimedean places, only finitely many families contribute, by \cite[Lemma~4.1]{Art88} and \cite[Lemma~3.3.1]{Art13}. For each $c$ there are only finitely many endoscopic parameters in the expansion, since $c$ determines the isobaric sum by \cite[Theorem~1.3.2]{Art13}, and the isobaric sum determines the formal sum by successively removing the longest strings of exponents.

\emph{The projection at $S_0$.} At each $v\in S_0$ apply an element $X$ of the center of the enveloping algebra that is invariant under the outer automorphism. As in the refinement of (10) in \cite[Section~4]{Tai19}, transfer carries $X*f_v$ to $\xi_v^*(X)*f'_v$ for the endoscopic embedding $\xi$, and on the stable character of $\psi'_v$ this multiplies the value by $\nu_{\xi(\psi'_v)}(X)$, by twisted transfer \cite[(2.2.3)]{Art13}. These operators preserve the types, $t$ and $c$. The invariant polynomials separate the finitely many orbits, so interpolation gives
\[
 \tr\bigl(f\,\big|\,\mathcal A^2_{t,c}(G,\tilde\nu_{S_0})\bigr)
 =\sum_{\mathfrak e}\iota(\mathfrak e)
   \sum_{\psi'}a_{\psi'}\Lambda_{\psi'}(f').\tag{$\ast$}
\]
Here $\mathcal{A}^2_{t,c}(G,\tilde\nu_{S_0})=\mathcal{A}^2_{t,c}(G)\cap\mathcal{A}^2_t(G,\tilde\nu_{S_0})$, $\mathfrak e$ runs over the elliptic endoscopic data, $f'$ is a transfer of $f$, and $a_{\psi'}$ and $\Lambda_{\psi'}$ are the coefficient and the stable character in \cite[(4.1.11)]{Art13}. The image $\psi=\xi(\psi')$ has norm $t$, family $c$ and the prescribed orbits at $S_0$; nothing is prescribed at the other archimedean places.

\emph{The parameters at a place of $S_0$.} Let $\psi=\xi(\psi')$ occur in $(\ast)$. At $v\in S_0$ the standard weights are $\pm\lambda_i$ for integers $\lambda_i$ of distinct absolute values. Thus the infinitesimal weights of each cuspidal factor $\pi_{j,v}$ of a block $\pi_j[d_j]$ are all in one coset of $\Z$, since the weights added by $[d_j]$ differ by integers. This unitary generic representation is tempered. Indeed genericity leaves only characters and discrete series of $\GL_2(\mathbb R)$ as inducing blocks, possibly in complementary pairs \cite[Theorem~B, Section~4.1 and Theorem~4.2.1]{GoSa13}, and such a pair would give two weights differing by $2s$ with $0<s<1/2$ \cite[Lemma~4.4.1]{GoSa13}. So $\psi_v$ is bounded on $W_{\mathbb R}$ and, by regularity, it is an Adams--Johnson parameter \cite[Section~3.2.2]{Tai19}.

As in \cite[Section~4]{Tai19}, already one such $v$ forces $\psi$ to be discrete. Otherwise its formal sum has a repeated block or a pair of mutually dual blocks \cite[Section~1.4]{Art13}. After localization the standard representation would contain a repeated irreducible constituent or a non-self-dual pair. The latter permits reciprocal scalings, and a repeated self-dual constituent has an orthogonal or symplectic multiplicity group of positive dimension. In either case the centralizer of $\psi_v$ in $\SO_8(\C)$ has positive dimension, whereas for an Adams--Johnson parameter this centralizer is finite. Indeed, it lies in the centralizer of the discrete series parameter with the same infinitesimal character \cite[Section~3.2.2]{Tai19}, which is the $2$-torsion of a torus \cite[Section~3.2.1]{Tai19}. Thus $\psi$, and with it $\psi'$, is discrete.

\emph{The end of the proof.} Let $\sigma$ be a discrete automorphic representation of $G(\A)$. Take $t$, $c$ and $\tilde\nu_{S_0}$ from $\sigma$, using compactness at $S_0$ for algebraic regularity. Choose $h=\otimes h_v$ with $\sigma(h)\ne0$, bi-finite at the archimedean places and equal to the unit of the spherical Hecke algebra of a $\delta_v$-stable hyperspecial subgroup outside a finite set $S$ of places that contains the archimedean ones. Write $h_v^\dagger(g)=\overline{h_v(g^{-1})}$. Take $f_v=h_v^\dagger*h_v+(h_v^\dagger*h_v)\circ\delta_v$ for $v\in S$ and $f_v=h_v$, which is invariant under $\delta_v$, elsewhere. The trace of $f$ on each unitary summand is a sum of traces of operators $\sigma''(h)^*\sigma''(h)$, for the composites $\sigma''$ of the summand with the automorphisms $\delta_v$ at places of $S$, so it is non-negative, and it is positive on $\sigma$. So the left-hand side of $(\ast)$ is positive, some $\psi'$ therefore contributes, and its image $\psi$, which is discrete, has the required family.
\end{proof}
\needspace{12\baselineskip}
\section{Lines in the Lean library}\label{sec:lean-lines}

Line numbers are those of \texttt{Challenge.lean} at commit \texttt{9924a353b} of \cite{gln}. The declarations cited in \cref{ss:release} are at the following lines, grouped under the items of the list.\par
\begingroup\small\newcommand{\conrow}[2]{\noindent\hspace*{0.08\textwidth}\makebox[0.42\textwidth][l]{\texttt{#1}}#2\par}\smallskip
\conrow{\textrm{Declaration}}{Lines}
\providecommand{\congroup}[1]{\par\needspace{3\baselineskip}\smallskip\noindent\hspace*{0.04\textwidth}\emph{#1}\par}%
\congroup{The two descriptions}
\conrow{Param.OneGroup}{23510--23512}
\conrow{LanglandsGroupDefinitionsAgree}{23516, 37650}
\providecommand{\conrow}[2]{\noindent\hspace*{0.08\textwidth}\makebox[0.42\textwidth][l]{\texttt{#1}}#2\par}%
\providecommand{\congroup}[1]{\par\needspace{3\baselineskip}\smallskip\noindent\hspace*{0.04\textwidth}\emph{#1}\par}%
\congroup{The group}
\conrow{Langlands}{20135--20150}
\conrow{Shape.Shape}{20906--20914}
\conrow{}{\texttt{split} and \texttt{components} at 20907--20908}
\conrow{LocalLanglandsTheory.Datum}{9804--9829}
\conrow{Param.Identifies}{23384--23393}
\conrow{Grp}{22988}
\congroup{Frobenius elements}
\conrow{Datum.loc, Datum.Weil}{9848--9851}
\conrow{Deg}{9801--9802}
\conrow{WeilDeligneTheory.T.Weil}{2349--2365}
\conrow{Param.LocalMaps}{23078--23080}
\conrow{Datum.P}{9812}
\conrow{Datum.w\_mul, Datum.w\_gal}{9815--9816}
\conrow{Datum.s}{9818}
\conrow{WeilDeligneTheory.T.Weil.dense}{2356}
\congroup{The unitary correspondence}
\conrow{Param.Bijection}{23082--23089}
\conrow{IsAttachedParameter}{9956}
\conrow{Datum.Laws}{9876--9888}
\conrow{Datum.Laws.unique}{9879--9880}
\conrow{Datum.Unr}{9863}
\congroup{The Weil group}
\conrow{Weil2.Candidate}{21396--21403; $\mathrm{artin}_E$ at 21403}
\conrow{Abelianises}{21421--21426; conjugation at 21426}
\conrow{ArtinLaw}{21429--21430}
\conrow{Weil2.Candidate.IsWeil}{21432--21440}
\conrow{}{transfer at 21437--21439, intersection at 21440}
\conrow{Matches}{21456--21457}
\conrow{Weil2.Candidate.IsQuotient}{21459--21465}
\conrow{Free.law}{21555--21556}
\conrow{Weil2.Shape.quotient}{21564--21565}
\conrow{LanglandsGroupOverWeilGroup}{32209--32212}
\conrow{IsFinMap.artin}{32095}
\conrow{IsTied.fin}{32113}
\conrow{weilReciprocityMap}{1336--1337}
\conrow{WeilDeligneTheory.T.Rec}{2380--2389; \texttt{val} at 2384}
\conrow{Param.Characters}{23109--23113; local images at 23111}
\congroup{The isobaric sums that are not unitary}
\conrow{AllSums.Bijection}{32586--32597}
\conrow{AllSums.Operations}{32599--32601}
\conrow{AllSums.Characters}{32611--32615}
\smallskip\endgroup
\needspace{10\baselineskip}
\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}\addcontentsline{toc}{section}{Use of AI}
The AI models Claude Fable~5.2 (Anthropic) and GPT-6.3 Astra (OpenAI) were used throughout the research, checking and writing of this work. The author takes full responsibility for its content.

\subsection*{Data availability}
No data or programs are used in this paper. The computations behind \cite{Jas26a} are in the record cited there.

\subsection*{Versions}
A first version, a single paper \cite{Jas26v1} that this paper, \cite{Jas26a} and \cite{Jas26d} replace, was posted on December 30, 2026.

\bibliographystyle{amsalpha}
\bibliography{refs}

\end{document}